\documentclass[11pt]{article}
\usepackage{defs}
\RequirePackage{amsmath,amsthm,amsfonts,amssymb}
\RequirePackage{hyperref}
\newcommand{\RepoURL}{https://github.com/jet-complexity/ai-complexity-notes}
\newcommand{\RepoLink}{\href{\RepoURL}{\texttt{https://github.com/jet-complexity/ai-complexity-notes}}}
\newcommand{\AINotice}{%
  \begin{graybox}\small
  \textbf{Please read with care: this paper was generated by~AI.}
  Its proofs were checked only by~AI~agents, so~they may contain errors.
  If~you find one, please open an~issue at~\href{\RepoURL/issues}{our repository}.
  \end{graybox}}
\newcommand{\cc}[1]{\ensuremath{\mathsf{#1}}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\round}{round}
\newcommand{\SYM}{\problemabbr{SYM}}
\newcommand{\FUN}{\problemabbr{FUN}}
\newcommand{\ACC}{\cc{ACC}^0}
\newcommand{\ENP}{\cc{E}^{\cc{NP}}}
\newcommand{\NTIME}{\cc{NTIME}}

\title{Number-on-the-Forehead Lower Bounds in~\texorpdfstring{$\ENP$}{E\textasciicircum NP} for Polynomially Many Players}
\author{%
  Grigorii Braulov\footnotemark[1]~\footnotemark[2] \and
  Nikolai Chukhin\footnotemark[1] \and
  Alexander S. Kulikov\footnotemark[1] \and
  Maksim Levitskii\footnotemark[1]~\footnotemark[2] \and
  Georgie Levtsov\footnotemark[1]~\footnotemark[2] \and
  Ivan Mihajlin\footnotemark[1] \and
  Alexander V. Smal\footnotemark[1]}
\date{\normalsize\RepoLink\\[0.8em]\large December 25, 2026}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{Algorithms and Complexity Theory Lab, JetBrains Research.}
\footnotetext[2]{Neapolis University Pafos.}
\endgroup
\AINotice

\begin{abstract}
In~the $k$-player number-on-the-forehead (NOF) communication model (Chandra, Furst, and Lipton, 1983), an~$N$-bit input is~partitioned into $k$~blocks, and each player sees every bit outside their own block while writing bits to~a~shared blackboard.
Classical discrepancy methods (Babai, Nisan, and Szegedy, 1992) prove $\Omega(N/4^k)$ lower bounds for explicit functions, which become trivial at~$k=\frac{1}{2}\log_2 N$, whereas reaching polynomially many players directly yields lower bounds for oblivious branching programs and symmetric-gate circuits $\SYM\circ\FUN_{k-1}$.

We~construct a~single total language $L\in\ENP$ with exponentially small uniform correlation against $k$-player NOF protocols for polynomially many players $k=\lfloor N^\delta\rfloor$ at~every fixed $0<\delta<1/\log_2 20\approx 0.2314$ simultaneously.
For each such $\delta$, there is~a~constant $\eta>0$ such that at~all sufficiently large lengths, randomized protocols communicating at~most $N^\eta$ bits (with input-independent coins and transcript-determined output) have correlation at~most $2^{-N^\eta}$ under every balanced partition.
The same language forces every deterministic oblivious branching program of~polynomial width to~have length $\Omega(N^{1+\delta})$ for every fixed $0<\delta<1/\log_2 40$.

We~also present an~oracle-free companion construction achieving a~different tradeoff: a~single total advice-free, oracle-free language $L'\in\NTIME[2^{2^{O(\sqrt{\log_2 N})}}]$ such that, at~infinitely many lengths~$N$, simultaneously for all $2\le k\le K(N)=2^{(\lceil\log_2\log_2 N\rceil)^2}$ and all balanced $k$-block partitions, unrestricted randomized $k$-player NOF protocols of~worst-case cost at~most $K(N)$ bits (allowing output by~a~designated player and both public and private input-independent coins) have uniform correlation at~most $2^{-K(N)}$.

\end{abstract}

\newpage
\tableofcontents

\section{Number-on-the-Forehead Communication with Polynomially Many Players}
\label{sec:nof-intro}

In~the $k$-player number-on-the-forehead (NOF) communication problem, an~$N$-bit input $x\in\bits^N$ is~partitioned into $k$~blocks, and player~$i\in[k]$ receives every bit of~$x$ outside block~$i$.
The players communicate by~writing bits onto a~shared blackboard according to~a~predetermined protocol tree, where each message depends on~the speaker's view and the preceding transcript, until the transcript determines a~Boolean output.
More generally, one may allow arbitrary binary affine views of~$x$ of~bounded rank, adaptive protocols that also query simultaneous modular sums of~products across views, or~input-independent randomization.
Understanding the communication cost required to~compute or~correlate with a~Boolean function $f\colon\bits^N\to\bits$ in~this model is~a~central question in~communication complexity, with direct consequences for time--space trade-offs in~oblivious branching programs and for shallow circuits topped by~a~symmetric gate.

\paragraph{Number-on-the-forehead protocols and the logarithmic barrier.}
Chandra, Furst, and Lipton~\cite{ChandraFurstLipton83} introduced the NOF model and connected its complexity to~Ramsey-theoretic questions.
Babai, Nisan, and Szegedy~\cite{BabaiNisanSzegedy92} used repeated applications of~Cauchy--Schwarz to~prove an~$\Omega(N/4^k)$ lower bound on~the randomized NOF communication complexity of~explicit functions such as~Generalized Inner Product.
Because the factor $4^{-k}$ decays exponentially in~the number of~players, discrepancy-based lower bounds vanish once $k$ reaches $\frac{1}{2}\log_2 N$; overcoming this obstacle for explicit functions is~widely known as~the \emph{$\log N$ barrier} (see, for instance, Hamoudi~\cite{Hamoudi18}).
Beyond $\log_2 N$ players, Podolskii and Sherstov~\cite{PodolskiiSherstov20} established superconstant lower bounds of~order $\Omega(\log N)$ for explicit functions, independent of~$k$.
For languages of~high uniform complexity such as~$\ENP$, however, direct diagonalization over protocols is~still obstructed: each player's query is~an~arbitrary Boolean function of~$N-H$ input bits, so~the number of~protocol trees is~doubly exponential in~$N-H$ and cannot be~enumerated in~singly exponential time.

\paragraph{Connections to~circuits and branching programs.}
Strong NOF lower bounds imply lower bounds for two classical nonuniform models.
First, Babai, Nisan, and Szegedy~\cite{BabaiNisanSzegedy92} observed that a~deterministic oblivious branching program of~length $T$ and width $W$ can be~cut into $k$ consecutive segments and simulated by~$k$ players who announce the boundary states in~turn, using $k\lceil\log_2 W\rceil+1$ bits of~communication.
Breaking past $\log_2 N$ players therefore pushes oblivious branching-program lower bounds from length $N\polylog(N)$ to~polynomial superlinear length $N^{1+\delta}$.
Second, Yao~\cite{Yao90} and Beigel and Tarui~\cite{BeigelTarui94} proved that every $\ACC$ circuit collapses to~a~quasipolynomial-size $\SYM\circ\FUN_{\polylog(N)}$ circuit, where a~single arbitrary symmetric gate sits over Boolean functions of~polylogarithmically many input variables; H{\aa}stad and Goldmann~\cite{HastadGoldmann91} showed that NOF lower bounds for $k$ players imply size lower bounds for $\SYM\circ\FUN_{k-1}$ circuits.
Although Williams~\cite{Williams14ACC} separated $\cc{NEXP}$ (and $\ENP$) from $\ACC$ via satisfiability algorithms, that separation does not yield NOF communication lower bounds.

\paragraph{Multi-factor table summation and rectangular matrix multiplication.}
Our approach to~$\ENP$ lower bounds follows the algorithmic-method paradigm: to~diagonalize against $k$-factor products of~low-rank views, a~deterministic verifier must evaluate all $2^{kL}$ values of~a~$k$-factor sum of~products
\[ F(x)=\sum_{\lambda\in\bits^b}\prod_{i=1}^k X_i(x,\lambda) \]
in~time $2^{kL}\poly(kL,w)$, where $x=(x_1,\ldots,x_k)\in(\bits^L)^k$ and each factor table $X_i(x,\lambda)$ omits nearly all of~word~$x_i$.
In~two factors ($k=2$), this is~rectangular matrix multiplication of~a~$2^L\times 2^b$ matrix by~a~$2^b\times 2^L$ matrix.
Coppersmith~\cite{Coppersmith82} showed that multiplying $N\times N^\theta$ by~$N^\theta\times N$ matrices uses $O(N^2\log^2 N)$ arithmetic operations for $\theta<0.172$, and Williams~\cite{Williams14APSP} gave an~explicit multitape-machine implementation of~Coppersmith's bilinear scheme with polynomial bit overhead.
Recently, Uzna{\'n}ski~\cite{Uznanski26} proved that the rectangular matrix multiplication exponent satisfies $\omega(1,\theta,1)=2$ all the way up~to~$\theta\le 1/2$ by~analyzing polynomial-product splittings via shared-leg entropy inequalities and Strassen's spectral theorem.
However, an~asymptotic arithmetic-rank bound with $N^{o(1)}$ overhead does not suffice for our verifier, which requires exact integer or~modular arithmetic, composite moduli, and a~strictly polynomial overhead $\poly_\theta(1+\log_2 N,w)$ per output entry so~that $k$-way recursive calls do~not accumulate a~superpolynomial blowup in~the table volume.

\subsection*{Our Results}

We~first state the communication bound for polynomially many players.
The language is~the same for every player count and every partition.

\begin{graybox}
\begin{theorem}[Communication lower bounds for polynomially many players; informal version of~\Cref{thm:nof-main}]
\label{thm:headline-informal}
There is~a~language $L\in\ENP$ such that for every fixed $0<\delta<1/\log_2 20$ there is~a~constant $\eta>0$ with the following property.
For all sufficiently large~$N$, let $k=\lfloor N^\delta\rfloor$ and partition the input into $k$ blocks of~at~least $\lfloor N/(32k)\rfloor$ bits each.
Every randomized number-on-the-forehead protocol of~worst-case cost at~most $N^\eta$ bits has absolute correlation at~most $2^{-N^\eta}$ with~$L_N$ on~uniform inputs.
The coins are independent of~the input and the transcript determines the output.
\end{theorem}
\end{graybox}

In~particular, error at~most $1/3$ on~every input requires more than $N^\eta$ bits.
To~see the dependence on~the number of~players, fix $\gamma>\log_2 10$ with $(1+\gamma)\delta<1$.
\Cref{thm:nof-main} allows cost $B=2^{-242}N/k^{1+\gamma}$ and gives correlation at~most $2^{-B}$, so~any $0<\eta<1-(1+\gamma)\delta$ works.
It~also covers adaptive protocols that use at~most~$k$ binary affine views of~rank at~most~$7N/8$ along each path.
The views may depend on~the path.

If~one asks instead to~eliminate the $\cc{NP}$ oracle completely and lower the uniform complexity well inside $\cc{NSUBEXP}$, a~two-scale construction yields superpolylogarithmically many players at~infinitely many lengths.

\begin{theorem}[Oracle-free NOF lower bounds for superpolylogarithmically many players; informal version of~\Cref{thm:oracle-free-nof}]
\label{thm:intro-oracle-free}
Set $K(N)=2^{(\lceil\log_2\log_2 N\rceil)^2}$.
There is~a~total advice-free, oracle-free language
\[ L'\in\NTIME\left[2^{2^{O(\sqrt{\log_2 N})}}\right] \]
and an~infinite set of~input lengths~$I$ such that for every $N\in I$, simultaneously for every $2\le k\le K(N)$ and every partition of~$[N]$ into $k$ blocks of~size at~least $\lfloor N/k\rfloor$, every unrestricted randomized $k$-player number-on-the-forehead protocol of~worst-case cost at~most $K(N)$ bits has absolute uniform correlation at~most $2^{-K(N)}$ with~$L'_N$.
The coins are independent of~the input (public or~private), and the output may be~given either by~the transcript or~by~a~designated player using its local view.
\end{theorem}

\Cref{thm:intro-oracle-free} achieves a~distinct tradeoff from~\Cref{thm:headline-informal}: it~removes the $\cc{NP}$ oracle altogether and lowers the running time from $\ENP$ to~$2^{N^{o(1)}}$, while settling for superpolylogarithmic rather than polynomial player counts ($K(N)=2^{\Theta((\log\log N)^2)}$ still lies far past the classical $\frac{1}{2}\log_2 N$ barrier) and infinitely-often rather than all-length hardness.
Unlike the other results in~this manuscript, \Cref{sec:oracle-free-nof} was incorporated before completing independent AI~audits; its proof should therefore be~read with extra caution.

Returning to~the $\ENP$ language~$L$ of~\Cref{thm:headline-informal}, a~block of~$\lfloor 7N/8\rfloor$ consecutive queries in~an~oblivious branching program forms a~binary affine view of~rank at~most~$7N/8$, even when each query is~a~parity.
The simulation communicates the current state at~each block boundary.

\begin{theorem}[Length lower bounds for oblivious branching programs; informal version of~\Cref{thm:bp-sym}]
\label{thm:intro-oblivious}
For the same language~$L$, every fixed $0<\delta<1/\log_2 40$ and every fixed $c>0$, there is~a~constant $\eta>0$ such that the following holds for all sufficiently large~$N$.
Every deterministic oblivious branching program of~width at~most $N^c$ and length at~most $\lfloor N^\delta\rfloor\lfloor 7N/8\rfloor$ has absolute correlation at~most $2^{-N^\eta}$ with~$L_N$ on~uniform inputs.
Each layer may query one prescribed bit or~parity.
\end{theorem}

While \Cref{thm:intro-oblivious} allows arbitrary polynomial width when each layer's query is~fixed in~advance, the companion manuscript~\cite{acn2026formulas} handles non-oblivious branching programs (where each state chooses its own queried bit) and proves a~superpolynomial length lower bound at~width $N^{1-\varepsilon}$ for every fixed $0<\varepsilon<1$.
Here the simulation costs $O(k\log N)$ bits, so~we~choose $\gamma>\log_2 10$ with $(2+\gamma)\delta<1$.
This explains the change from $\log_2 20$ to~$\log_2 40$ in~the denominator.
\Cref{thm:bp-sym} gives the full width tradeoff and a~bound for symmetric gates.
For $k$ in~\eqref{eq:nof-k-range} and $b=\lfloor 2^{-230}N/k^{1+\gamma}\rfloor$, a~symmetric gate on~$S$ functions of~at~most $k-1$ variables each has correlation at~most $2^{-b/32}$ whenever $\log_2(S+1)\le b/64$.
\Cref{thm:master-correlation} also gives bounds for few players and simultaneous modular sums.
For higher ranks up~to~$N-\lfloor N/(32k)\rfloor$, \Cref{thm:unrestricted-views} uses a~separate language for each fixed rational $0<\delta<1/\log_2 40$.

Our two algorithmic theorems stand on~their own and form the backbone of~\Cref{thm:headline-informal}.
First, we~establish a~finite, deterministic, polynomial-bit-overhead algorithm for multiplying a~single rectangular matrix pair below inner exponent~$1/2$.

\begin{theorem}[Rectangular matrix multiplication with polynomial bit overhead; informal version of~\Cref{thm:single-rectangular}]
\label{thm:rect-intro}
For every fixed real $0<\theta<1/2$, there is~a~uniform deterministic RAM algorithm that multiplies one $N\times m$ matrix by~one $m\times N$ matrix, for $1\le m\le N^\theta$, in~time
\[ N^2\poly_\theta(1+\log_2 N,w), \]
where the entries are signed integers of~at~most $w$ bits or~residues modulo a~supplied positive integer of~at~most $w$ bits (possibly composite).
\end{theorem}

Second, we~use~\Cref{thm:rect-intro} inside a~square-selector recursion to~evaluate complete $k$-factor tables of~sums of~products at~every dimension-ratio exponent strictly above $\log_2 10\approx 3.3219$.

\begin{theorem}[Exact summation of~multi-factor tables; informal version of~\Cref{thm:table-sum}]
\label{thm:table-intro}
For every fixed real $\gamma>\log_2 10\approx 3.3219$, there is~a~uniform deterministic RAM algorithm that, given integers $k\ge 2$ and $L,b,w\ge 1$ satisfying
\[ L\ge 2^{160}k^\gamma b, \]
and tables $X_i(x,\lambda)$ for $i\in[k]$ and $\lambda\in\bits^b$ whose entries are $w$-bit signed integers or~residues modulo a~supplied positive $w$-bit integer, computes the complete table
\[ F(x)=\sum_{\lambda\in\bits^b}\prod_{i=1}^k X_i(x,\lambda)\qquad\left(x=(x_1,\ldots,x_k)\in(\bits^L)^k\right) \]
in~time $2^{kL}\poly_\gamma(kL,w)$, where each table $X_i(\cdot,\lambda)$ depends on~all words $x_j$ ($j\ne i$) and on~at~most $L/(8k)$ supplied bit positions of~$x_i$ (which may vary with both~$i$ and~$\lambda$).
\end{theorem}

The condition $L\ge 2^{160}k^\gamma b$ explains the player threshold: with $L$ of~order $N/k$, we~can afford $b$ of~order $N/k^{1+\gamma}$, which for $k=\lfloor N^\delta\rfloor$ remains polynomially large whenever $(1+\gamma)\delta<1$ (giving every $\delta<1/\log_2 20$ as~$\gamma\to\log_2 10$).
In~addition to~powering \Cref{thm:headline-informal,thm:intro-oracle-free,thm:intro-oblivious}, this multi-factor table-summation algorithm is~used in~\cite{acn2026counting} for deterministic exact counting of~superpolynomial Boolean formulas and structured circuits.

\subsection*{Proof Overview}

Previous $\ENP$ lower bounds for products of~linear views ran into four bottlenecks: (i) using Coppersmith's rectangular product forced a~$k^5$ ratio between word length~$L$ and index length~$b$; (ii) replacing matrix multiplication with a~generic bilinear sum mixed different summation indices $\lambda\ne\mu$ in~cross terms, destroying the common omitted coordinates needed to~subtract unwanted terms; (iii) every player exponent $\delta$ required its own fixed verifier program and therefore a~separate language; and (iv) eliminating a~prescribed half of~the input coordinates required a~randomness-free way to~choose common coordinates adaptively without breaking uniformity of~the remaining bits.
Our proof overcomes all four obstacles in~four modular stages, followed by~a~fifth stage establishing the oracle-free companion bound~\Cref{thm:intro-oracle-free}.

\paragraph{Stage~1: Single rectangular products with polynomial bit overhead (\Cref{sec:single-rectangular}).}
To~achieve~\Cref{thm:rect-intro} without an~$N^{o(1)}$ arithmetic-rank overhead, we~work directly with explicit finite tensor conversions over the three terminal dot products $D_X,D_Y,D_Z$ and two families of~intermediate convolution tensors $A(x,y)=C_{XY}(x+1,y+1)$ and $B(x,s)=C_{XZ}(x+1,s)$ (together with their $X,Y$ swaps).
Following Uzna{\'n}ski~\cite{Uznanski26}, we~collect four constant-size rules: scalar supply of~$A(x,y)$, a~splitting rule that replaces $C_{ij}(r,s)\otimes D_i(2)$ by~$C_{ij}(r,s+1)$ and $C_{ij}(r,s-1)$ sharing leg~$i$, a~ternary splitting rule that splits $C_{ij}(r,3s+r-1)$ into two copies of~$C_{ij}(r,s)$ and one copy of~$C_{ik}(r,s)$ sharing leg~$i$, and disposal rules.
Every rule preserves the idealized log-output volume $u_X+u_Y+\sum_T w_T\ln z(T)=c$.
By~finite linear programming duality (Farkas's alternative on~a~closed finitely generated cone), showing that a~finite balanced linear combination of~rules achieves inner-to-outer log ratio $g_0>\eta c_0$ for any fixed $0<\eta<1/4$ reduces to~refuting the existence of~a~nonnegative valuation $v$ on~all intermediate tensors satisfying the dual inequalities.
Scaling $v$ into two coupled concave sequences $\mathcal{A}(n,y)=(n+y+1)v(A(n,y))$ and $\mathcal{B}(n,s)=sv(B(n,s))$ together with $F(n,s)=\exp(\mathcal{B}(n,s)/s)$ forces $\mathcal{A}(n,\cdot)$ and $\mathcal{B}(n,\cdot)$ to~share one limiting slope $a(n)\le\eta\ln n+o(\ln n)$ and yields a~residual $D_n=\sup_s(\mathcal{B}(n,s)-sa(n))$ satisfying $\ln(n+1)-a(n)\le D_n\le (n+1)a(n)$.
Summing two diagonal difference inequalities causes every interior $D_n$ to~cancel identically and gives $a_N+b_N\ge\frac{1}{2}\ln N-O(1)$, contradicting $a_N+b_N\le 2\eta\ln N+o(\ln N)$ along a~subsequence where $D_N/N$ is~bounded.

To~turn this idealized finite combination into a~concrete RAM algorithm with polynomial bit overhead, we~take tensor powers of~length~$l=\Theta(h)$ of~each split and separate the $K=\exp(lH(p)-O(\ln h))$ matched sectors of~a~chosen multinomial type.
When the split shares an~input leg ($X$ or~$Y$), a~base-$Q$ digit version of~the squared-distance test isolates all $K$ matched sectors using $I=Q^D$ copies with $I/K$ controlled by~a~small constant slack $1/(4R)$.
When the split shares the output leg~$Z$, recovering only $K$ copies from~$I$ would lose too much output volume; instead, we~create $A^D$ replicas per word using two oppositely ordered digit lists $X_i$ and $Y_i$ whose sum $X_i+Y_i=k(g,a)$ distinguishes every tag--replica pair, together with integer potentials $\alpha_i,\beta_p$ of~size $O(Q^2)$ satisfying $(X_i+Y_p)^2-\alpha_i-\beta_p\ge 0$ with equality if~and only if~$i=p$.
All vector tests are implemented exactly over the cyclotomic quotient ring $\mathbb{Q}[\omega]/(\omega^{Q/2}+1)$ by~axis-by-axis one-dimensional transforms, while an~unused outer factor $D_X(2^{C_3 h})\otimes D_Y(2^{C_3 h})$ keeps every intermediate input array within $\poly_R(h)$ times the output volume.
Finally, executing the balanced list across $q$~constant blocks produces a~tile product of~dimensions $a\times b$ by~$b\times d$ with $m\le b$ and $M=\lceil N/a\rceil\lceil N/d\rceil\ge 2^{2\delta qh}$ disjoint tiles covering the single requested $N\times N$ output; scheduling copy counts backwards through the constant number of~steps requires only one step's copy count at~a~time and keeps the total exact bit complexity within $N^2\poly_\theta(1+\log N,w)$.

\paragraph{Stage~2: Square-selector index-preserving table summation (\Cref{sec:table-summation}).}
To~compute $F(x)=\sum_{\lambda\in\bits^b}\prod_{i=1}^k X_i(x,\lambda)$, we~first split words at~the root to~reach $K=2^{J_0}$ words of~length $\lfloor L/2\rfloor$ sharing at~least $s_0=L/4$ common omitted positions per index~$\lambda$.
At~an~internal node of~arity $K=2^j\ge 2$ with word length~$l$ and index length~$h$, we~pair the words into $(x_i,y_i)$ with factors $(F_i,G_i)$ and designate the first $d$ bits of~$x_1$ as~a~selector $c=(a,v)$, while fixing the first $d$ bits of~the remaining $K-1$ words.
For each selector~$c$, a~precomputed binary swap string $C_c$ on~$I=[l]\setminus[d]$ rewires the remaining positions of~each pair into one new word $z_i$ of~length $2(l-d)$ via $x_i(e)=z_i(e,C_c(e))$ and $y_i(e)=z_i(e,1-C_c(e))$.
Crucially, we~take a~square selector $c=(a,v)$ with $|a|=|v|=u=\lceil(2+1/R)h\rceil$ and $d=2u$, and recursively prepare two arrays
\[ A(a,\lambda)=\sum_{v_1}\prod_i F_i((a,v_1),\lambda),\qquad P(\lambda,v)=\sum_{a_2}\prod_i G_i((a_2,v),\lambda) \]
for every setting of~the fixed bits and new words.
Multiplying the $2^u\times 2^h$ matrix $A$ by~the $2^h\times 2^u$ matrix $P$ via~\Cref{thm:rect-intro} at~$\theta=1/(2+1/R)<1/2$ takes time $2^d\poly_R(kL,w)$ per matrix pair, so~the local multiplication work across all $2^{Kl-d}$ settings is~$2^{Kl}\poly_R(kL,w)$.
At~selector $c=(a,v)$, the product entry equals $\sum_{\lambda,v_1,a_2}\prod_i F_i((a,v_1),\lambda)G_i((a_2,v),\lambda)$, where every cross term with $(a,v_1)\ne(a_2,v)$ still shares the \emph{same} index~$\lambda$.
Because the swap strings $C_{c_1}$ and $C_{c_2}$ differ on~at~least a~$(1-2^{-j})/2$ fraction of~$I\cap S_\lambda$ (constructed deterministically by~conditional expectations), every differing position sends one bit of~$z_i$ into the first word of~$c_1$ and into the second word of~$c_2$, so~both factors omit it.
Hence a~single recursive correction call per selector of~index length $h+d$ subtracts all unwanted cross terms without increasing the total output volume $2^{Kl}$.
Since $h_{i+1}=h_i+d_i\approx(5+2/R)h_i$ and arity halving multiplies the omission requirement by~$2$ per level, the total dimension ratio scales as~$(10+4/R)^{J_0}\le 16k^\gamma$ for every fixed $\gamma>\log_2 10$.

\paragraph{Stage~3: Joint modular sums, universal program profiles, and amplification (\Cref{sec:joint-sums}).}
To~build a~hard language in~$\ENP$ against products of~bounded complex factors $Z_j$ on~grouped direct kernel views multiplied by~modular signs $f_i(S_i(x)\bmod q_i)$ of~sums of~products $S_i$, we~first construct a~base sign table $F$ on~$n$ bits that cannot be~approximated within $n^{-C_0}$ in~$L_4$ by~real sums of~weight at~most $2^b$ from an~enlarged finite class~$\mathcal{Q}$.
The verifier checks candidate approximations using the short recursive degree test (with $O(\log^2 n)$ address overhead and $2^{O(\log^2 n)}$ test choices), which reduces both the fourth-moment test and the clause rejection test to~scalar sums over tuples of~at~most four guessed objects.
For each tuple, a~shortest-augmenting-path lemma finds $L_0=\lfloor g/(128a)\rfloor$ jointly independent basis vectors inside every view's kernel across all $4(a+1)$ groups, fixing one common change of~basis for all internal summands.
To~evaluate the modular signs $f_i(S_i\bmod q_i)$ for prime powers $q_i=p_i^{e_i}$ without expanding them over distinct views, we~lift each $f_i$ to~a~low-degree integer polynomial $F_i$ satisfying $F_i(z)\equiv p_i^{v_i}f_i(z\bmod q_i)\pmod{p_i^{r_i+v_i}}$ via periodic finite differences, encode the local integer sums of~up~to~four guesses into a~single polynomial exponent~$e$, evaluate the top sum $\sum_e U_s(e)X^e$ with one invocation of~\Cref{thm:table-intro} at~index length $b'=2^{12}bJ$, and recover the exact target coefficient $U_0(e_*)$ by~iterated centered residues.
Crucially, to~eliminate dependence of~the language on~the fixed slack $\gamma>\log_2 10$, we~attach every binary program prefix of~length at~most $\ell=\lceil\log_2 N\rceil$ as~an~additional profile field inside the fixed clocked interpreter, using constant default signs whenever a~profile fails its checks.
Every fixed program implementing~\Cref{thm:table-intro} at~a~fixed slack~$\gamma$ eventually appears as~a~profile and finishes within the interpreter clock $R_*$, while failed profiles act only as~extra bounded factors on~distinct deleted blocks.
Iterative $L_4$-norm descent constructs a~signed witness $F=U+\alpha\psi$ with $|U|^{4/3}\le Q$, $\E Q\le 1$, and $\E|U|\le 1-\rho$.
Taking the XOR of~$R=\lceil b/\rho\rceil$ translated copies on~distinct equal-size block deletions amplifies the $L_4$ gap to~correlation at~most $2^{-b/20}$: when expanding the active profile, all other copies across all profiles (including other program prefixes) are grouped by~the first retained block they omit into one extra group of~views, and a~Poisson-kernel Fourier representation bounds products of~magnitudes up~to~$2^c$ without losing a~factor exponential in~the number of~groups.

\paragraph{Stage~4: Adaptive coordinate sampling, finite-field trace decay, and transfers (\Cref{sec:sampling-trace,sec:transfers}).}
The multi-scale construction above requires kernel subspaces to~be~supported inside a~prescribed region of~common coordinates.
To~remove that restriction for every partition simultaneously without external randomness, the language reads adaptive batches of~input bits of~doubling sizes $r_i=2^i\ell^2$ up~to~$r_t\le N/32$; each batch indexes a~deterministic table specifying which unread positions to~read next, and the final batch partitions the remaining bits into the common region~$C$ (size $\ge 7N/8$), a~trace reserve~$U$ (size $z=\lfloor N/128\rfloor$), and the block pool~$B_0$ (size $mg_*$).
Conditioned on~any reading history, the unread bits remain independent and uniform.
We~construct the tables deterministically in~$2^{O(N)}$ time by~controlling the $2N$-th moment of~normalized exponential scores $\lambda_0^{-\psi(C)}$ and $\lambda_0^{-\psi(U)}$ ($\lambda_0=17/16$) across all $2^{O(N)}$ support and sparse-basis tests simultaneously.
The final language sign multiplies the common-coordinate sign on~$(C,B_0)$ by~the finite-field trace sign $G(u)=(-1)^{\Tr(u^{2^K-1})}$ ($K=\ell+2$) on~$U\cong\F_{2^z}$.
Conditioning on~$(U,\text{history})$ fixes $G$ and ensures that every certified kernel space retains $\lfloor H/2\rfloor$ dimensions on~$C$ with failure probability at~most $2^{-H/128}$ (while any view of~rank at~most $7N/8$ automatically retains kernel dimension at~least $3N/128$ on~$C$, enabling greedy extension without extra tests), yielding correlation at~most $2^{-b/24}$.
Conversely, conditioning on~$(C,B_0,\text{history})$ fixes the common-coordinate sign and leaves $U$ uniform; each of~$r$ coordinate-omitting views misses at~least $\lfloor H/1024\rfloor$ positions of~$U$ with high probability, after which $\max(r,d_0)$ Cauchy--Schwarz differencing steps eliminate all local factors and the degree-$d_0$ polynomial~$P$, leaving a~trace sum of~odd degree $e=2^K-2^{r+1}+1$ bounded by~Weil's theorem~\cite{Weil48}.
Finally, character averaging turns modular sign bounds into simultaneous modular equation bounds, summing over at~most $2^{\lfloor b/200\rfloor}$ terminal paths gives the NOF and affine-view protocol bounds, segment simulation yields the oblivious branching-program bound, and Fourier expansion on~$\Z/(S+1)\Z$ yields the $\SYM\circ\FUN_{k-1}$ bound.

\paragraph{Stage~5: Oracle-free NOF lower bounds across two scales (\Cref{sec:oracle-free-nof}).}
To~remove the $\cc{NP}$ oracle in~\Cref{thm:intro-oracle-free}, we~replace oracle witness selection with an~infinitely-often family $\mathcal{W}_p$ of~valid accepting tables for a~unary nondeterministic hierarchy language~\cite{Zak83}, arithmetized on~a~coordinate-plane grid with Dinur's assignment tester~\cite{Dinur07} and checked in~nondeterministic time $o(T(h))$ using~\Cref{thm:table-sum}; at~infinitely many~$p$, $\mathcal{W}_p$ is~nonempty and \emph{every} $w\in\mathcal{W}_p$ has inverse-polynomial $L_4$ distance from sums of~products of~local factors.
Amplifying any $w\in\mathcal{W}_p$ across independent chunks supplies a~field-valued challenge map $G_w(z)\in\F_{2^B}$ that fools all nontrivial additive characters against products of~local factors.
We~define an~explicit target function $J_m$ on~$m=2^{\Theta((\log\log p)^2)}$ bits that resists cylinder intersections under every balanced partition, arithmetize $J_m(x)=1$ via a~space-to-QBF reduction into $T=2^{O(m)}$ univariate check lines over~$\F_{2^B}$, and package all honest-line indicator functions on~a~polynomial design into one header-indexed Boolean function $E_p(a,z)$ independent of~$w$.
Either every slice $E_p(a,\cdot)$ admits a~close $L_2$-approximation by~local sums---in~which case a~nondeterministic machine at~short length~$N_0(p)$ guesses $w\in\mathcal{W}_p$, an~entire array of~transcript lines, and explicit sampled $L_2$-certificates per slice to~compute $J_m(x)$ soundly without an~online prover---or~some header~$a_*$ is~hard, in~which case encoding the database $a\mapsto E_p(a,z)$ via the three-query locally decodable code of~Ball, Podolskii, and Prior~\cite{BallPodolskiiPrior26} and amplifying across $R_1$ copies yields a~deterministic hard sign at~long length~$N_1(p)$.
Separating $N_0(p)$ and $N_1(p)$ by~parity and reserving a~short selector prefix to~sample active positions without replacement combines both regimes into a~single total language in~$\NTIME[2^{2^{O(\sqrt{\log N})}}]$ that resists all balanced partitions simultaneously.

\section{Preliminaries and External Primitives}
\label{sec:preliminaries}

Throughout the paper, $\log$ denotes the base-$2$ logarithm and $\ln$ denotes the natural logarithm.
For a~positive integer $k$, we~write $[k]=\{1,\ldots,k\}$.
Given an~input length $N\ge 2$, we~set $\ell=\lceil\log N\rceil$.
Expectations $\E_x[\cdot]$ and $L_p$ norms $\|f\|_p=(\E_x[|f(x)|^p])^{1/p}$ on~$\bits^N$ are always taken with respect to~the uniform distribution $U_N$ on~$\bits^N$ unless stated otherwise.
For a~Boolean function $f\colon\bits^N\to\bits$, its \emph{sign} is~the function $(-1)^f\colon\bits^N\to\{-1,1\}$.
For a~condition $\mathcal{E}$, we~write $[\mathcal{E}]\in\bits$ for its indicator, which equals~$1$ when $\mathcal{E}$ holds and~$0$ otherwise.
All algorithms run on~a~standard uniform deterministic random-access machine (RAM) whose time bound accounts for exact bit arithmetic, linear transformations, and array indexing.

\subsection{Views, Protocols, Branching Programs, and Symmetric Gates}

\paragraph{Binary affine views and grouped direct kernels.}
A~\emph{binary affine view} (or~simply a~\emph{view}) on~$\bits^N$ is~an~affine map $v\colon\F_2^N\to\F_2^r$ of~the form $v(x)=Mx+c$ for a~matrix $M\in\F_2^{r\times N}$ and an~offset $c\in\F_2^r$.
Its \emph{rank} is~$\rk(M)$, its \emph{deficiency} is~$N-\rk(M)$, and its \emph{kernel} is~$\ker(M)\subseteq\F_2^N$.
A~function $\varphi\colon\bits^N\to\C$ \emph{depends on} (or~\emph{factors through}) the view~$v$ if~$\varphi(x)$ is~determined by~$v(x)$, equivalently if~$\varphi(x+y)=\varphi(x)$ for all $x\in\F_2^N$ and $y\in\ker(M)$.
A~view \emph{misses} a~coordinate position $j\in[N]$ if~the $j$-th standard basis vector $e_j$ belongs to~$\ker(M)$.

A~list of~at~most $k$ views $v_1,\ldots,v_m$ on~$\bits^N$ is~partitioned into at~most $a$ \emph{groups} with \emph{direct kernel subspaces} $W_1,\ldots,W_m$ if~$W_j\subseteq\ker(v_j)$ for every $j\in[m]$ and, within each group $G\subseteq[m]$, the subspaces $\{W_j : j\in G\}$ form a~direct sum inside $\F_2^N$, meaning $\dim\left(\sum_{j\in G} W_j\right)=\sum_{j\in G}\dim(W_j)$.
Note two extremes:
\begin{itemize}
\item If~$[N]$ is~partitioned into $k$ disjoint blocks $B_1,\ldots,B_k$ of~size at~least $H$ each, and player~$j$ has the bit view of~$[N]\setminus B_j$, then the coordinate subspaces $W_j=\operatorname{span}\{e_i : i\in B_j\}$ have dimension at~least $H$ and form a~direct sum in~$a=1$ single group.
\item If~arbitrary binary affine views $v_1,\ldots,v_k$ each have rank at~most $N-H$, then placing each view in~its own group ($a=k$) automatically provides $H$-dimensional direct kernel subspaces.
\end{itemize}

\paragraph{Protocol trees and number-on-the-forehead protocols.}
A~\emph{binary protocol tree} $\Pi$ on~$\bits^N$ is~a~finite rooted binary tree in~which each internal node $u$ is~labeled by~a~Boolean query $q_u\colon\bits^N\to\bits$ with outgoing edges labeled~$0$ and~$1$, and each leaf $\tau$ is~labeled by~an~output bit $\mathrm{out}(\tau)\in\bits$.
On~input $x\in\bits^N$, the protocol follows the path determined by~the query answers $q_u(x)$ and outputs $\Pi(x)=\mathrm{out}(\tau)$ at~the reached leaf~$\tau$.
The \emph{worst-case bit cost} of~$\Pi$ is~its depth, i.e., the maximum number of~internal nodes on~a~root-to-leaf path.
In~a~\emph{local-view protocol}, each internal node~$u$ specifies a~view $v_u$ such that $q_u$ depends only on~$v_u$.
In~particular, a~\emph{$k$-player number-on-the-forehead (NOF) protocol} for a~partition $B_1,\ldots,B_k$ of~$[N]$ is~a~binary protocol tree in~which every internal node~$u$ chooses a~speaker $i(u)\in[k]$ and a~query $q_u$ depending only on~the bits outside~$B_{i(u)}$.
A~\emph{randomized protocol with input-independent coins} is~a~probability distribution $\mu$ over binary protocol trees of~worst-case cost at~most~$c$ (with output determined by~the transcript and coins); its \emph{signed uniform correlation} with $f\colon\bits^N\to\bits$ is~$\E_{\Pi\sim\mu}\E_{x\sim U_N}[(-1)^{f(x)+\Pi(x)}]$.
Observe that any protocol using private coins reduces to~one using input-independent public coins of~the same cost by~partitioning the random tape among the players, and if~$\Pr_{\Pi\sim\mu}[\Pi(x)\ne f(x)]\le\eps$ for every $x\in\bits^N$, then $\E_{\Pi\sim\mu}\E_{x\sim U_N}[(-1)^{f(x)+\Pi(x)}]\ge 1-2\eps$.

\paragraph{Oblivious branching programs and symmetric gates.}
A~\emph{deterministic oblivious branching program} of~length $T\ge 1$ and width $W\ge 1$ on~$\bits^N$ consists of~layer state sets $V_0,V_1,\ldots,V_T$ with $|V_0|=1$ and $|V_e|\le W$, a~prescribed vector $a_e\in\F_2^N$ and transition map $\delta_e\colon V_{e-1}\times\bits\to V_e$ for each layer $e\in[T]$, and an~accepting subset $V_{\mathrm{acc}}\subseteq V_T$.
On~input $x\in\bits^N$, the state evolves by~$s_e=\delta_e(s_{e-1},\langle a_e,x\rangle\bmod 2)$, and the program accepts if~$s_T\in V_{\mathrm{acc}}$.
Reading one prescribed input bit per layer is~the special case where each $a_e$ is~a~standard basis vector; reading one prescribed binary parity per layer allows arbitrary $a_e\in\F_2^N$.
A~\emph{$\SYM\circ\FUN_{k-1}$ circuit} of~fan-in~$S$ computes a~Boolean function of~the form $x\mapsto g\left(\sum_{j=1}^S h_j(x)\right)$, where $g\colon\{0,\ldots,S\}\to\bits$ is~arbitrary and each $h_j\colon\bits^N\to\bits$ depends on~at~most $k-1$ input variables.

\subsection{External Primitives and Elementary Estimates}

We~collect the three external or~elementary facts invoked in~our technical sections.

\paragraph{Elementary bounded-sum tail bound.}
We~use Hoeffding's tail estimate in~the following self-contained form.

\begin{lemma}[Bounded-sum tail bound]
\label{lem:hoeffding}
Let $Y_1,\ldots,Y_m$ be~independent random variables taking values in~$[0,1]$ with means $\mu_1,\ldots,\mu_m$.
For every real $\eps>0$,
\[ \Pr\left[\sum_{i=1}^m (Y_i-\mu_i)\ge \eps m\right]\le \exp(-2\eps^2 m) \qquad\text{and}\qquad \Pr\left[\sum_{i=1}^m (Y_i-\mu_i)\le -\eps m\right]\le \exp(-2\eps^2 m). \]
\end{lemma}

\begin{proof}
For a~random variable $Y\in[0,1]$ with mean~$\mu$, the second derivative of~$\psi(t)=\ln\E[e^{t(Y-\mu)}]$ is~the variance of~$Y$ under the tilted law proportional to~$e^{ty}$, which is~at~most~$1/4$ because $(y-1/2)^2\le 1/4$ on~$[0,1]$.
Since $\psi(0)=\psi'(0)=0$, integrating twice gives $\psi(t)\le t^2/8$ for all $t\in\R$.
Multiplying over $i\in[m]$ and applying Markov's inequality at~$t=4\eps$ and $t=-4\eps$ yields both bounds.
\end{proof}

\paragraph{Weil bound for additive character sums in~characteristic~$2$.}
We~invoke Weil's theorem~\cite{Weil48} only in~the following special case over finite fields of~characteristic~$2$.

\begin{theorem}[Weil~\cite{Weil48}]
\label{thm:weil}
Let $z\ge 1$ be~an~integer, let $\Tr\colon\F_{2^z}\to\F_2$ be~the absolute field trace, and let $f\in\F_{2^z}[u]$ be~a~polynomial of~odd degree $e\ge 1$.
Then
\[ \left|\E_{u\in\F_{2^z}}\left[(-1)^{\Tr(f(u))}\right]\right|\le (e-1)2^{-z/2}. \]
\end{theorem}

\paragraph{Short recursive degree verifier for finite diagonalization.}
To~obtain fourth-moment hardness at~every sufficiently large length, we~use a~fixed deterministic RAM interpreter with $2n$-bit words and explicit bounded clock~$R_*$, together with a~recursive Reed--Solomon proximity test adapted from Ben-Sasson and Sudan~\cite[Section~6 and Lemma~6.13]{BenSassonSudan08} and the finite diagonal predicate of~Chen, Lyu, and Williams~\cite[Definition~4.2 and Theorem~4.6]{ChenLyuWilliams20}.
We~state the exact interface of~this verifier below and summarize its construction.

\begin{lemma}[Short recursive verifier]
\label{lem:short-test}
Let $n$ be~a~sufficiently large address length, set $\ell_n=\lceil\log n\rceil$, let $v$ be~the largest even integer at~most $n-\ell_n^2$, and set $A_n=v-6$ and $s_0=\ell_n^4$.
Let $h_0$ be~an~integer with $s_0=o(h_0)$ and $h_0\le n/8$, and set
\[ M_0=2^{A_n-h_0},\qquad J_0=2^{M_0}-1,\qquad R_*=2^{A_n-\lfloor s_0/2\rfloor}. \]
For a~fixed deterministic RAM interpreter with $2n$-bit words and timeout~$R_*$, let $D_e(x,w)\in\bits$ be~the output of~code~$e$ (of~bit length at~most~$n$) on~$(n,e,x,w)$ for $M_0$-bit strings $x,w$ (outputting~$0$ on~timeout or~malformed execution), let $V_e(x)=[\exists w\in\bits^{M_0}\ D_e(x,w)=1]$, and define the finite diagonal predicate
\[ \mathcal{A}_e(x)=[D_e(0,x)=0]\cdot[x=J_0\ \lor\ V_e(x+1)=1]. \]
There is~an~absolute integer $C_1\ge 1$ and a~uniform procedure constructing a~distribution over Boolean clauses of~width at~most~$3$ on~an~$n$-bit addressed proof (together with fixed data and supplied bits derived from~$x$) such that:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Completeness and soundness.}
If~$\mathcal{A}_e(x)=1$, there exists a~Boolean proof passing every clause; if~$\mathcal{A}_e(x)=0$, every Boolean proof fails with probability at~least $n^{-C_1}$.
\item \emph{Affine addresses and low marginals.}
A~clause is~sampled by~choosing among $2^{O(\ell_n^2)}$ rationally weighted alternatives and then sampling a~uniform $v$-bit row $y\in\bits^v$.
For each fixed alternative, every proof address queried is~a~binary affine map of~$y$, and each supplied data bit is~either a~constant, an~affine bit of~$y$, or~a~function ignoring at~least $h_0$ coordinates of~$y$.
At~each query position, the unconditional probability of~hitting any single raw proof address is~at~most $\poly(n)\,2^{-n}$.
\item \emph{Uniformity and interpreter running time.}
An~explicit representation of~$\F_{2^v}$ is~built in~time $2^{3v/4}\poly(n)$, the supplied data table is~built from~$x$ in~time $2^{v-h_0}\poly(n)$, and all test descriptions and polynomial-bit rational weights are generated from~$(n,e)$ in~time $2^{O(\ell_n^2)}$ on~the interpreter.
\end{enumerate}
\end{lemma}

\begin{proof}[Construction summary]
We~sketch how the stated properties arise from Ben-Sasson and Sudan~\cite[Section~6 and Lemma~6.13]{BenSassonSudan08} and standard RAM-to-constraint arithmetization.
First, build $\F_{2^v}$ in~time $2^{3v/4}\poly(n)$ by~finding the first monic irreducible polynomial of~degree $v/2$ over~$\F_2$ via enumeration and trial division up~to~degree $v/4$, followed by~a~quadratic Artin--Schreier extension $X^2+X+c$ with $\Tr(c)=1$.
Encode the two length-$R_*$ runs for $D_e(0,x)=0$ and $D_e(x+1,w)=1$ (initialized on~rows $0,\ldots,M_0-1$ with a~carry bit testing $x=J_0$ and checked by~bitonic memory sorting) as~$\poly(n)$ Boolean columns on~$2^{A_n}$ rows subject to~$\poly(n)$ local XOR-translate templates independent of~$x$, plus one pinning condition $I(j)=x_j$ on~the first $M_0$ rows (room exists since $M_0+R_*<2^{A_n}$).
Identify $\F_{2^v}$ with $\F_2^v$, let $S$ be~the span of~the first $A_n$ basis vectors, $S_0$ the first $A_n-h_0$, and $U$ the last $h_0$ vectors of~$S$; replace each column by~a~univariate polynomial of~degree below $G=2^{A_n}$, express $x$ as~$X(Z_U(T))$ where $Z_U(T)=\prod_{b\in U}(T-b)$ is~additive with kernel~$U$ (interpolated and evaluated recursively on~cosets in~time $2^{v-h_0}\poly(n)$, omitting the $h_0$ coordinates of~$U$), and impose every equation $P(T)=0$ on~$V\in\{S,S_0\}$ via a~quotient table $Q$ of~degree below $4G$ satisfying $P(T)=Z_V(T)Q(T)$ on~$\F_{2^v}$.
Univariate degree bounds below $2^{k-b}$ ($b\in\{4,5,6\}$) on~a~$k$-dimensional subspace $L=L_0\oplus L_1$ are tested recursively by~splitting $k_0=\lfloor k/2\rfloor$, $k_1=k-k_0$, introducing auxiliary row tables $R_y$ on~$(k_0+4)$-spaces $W_y\supseteq L_0+y$, and applying three equiprobable checks (consistency $f(x+y)=R_y(x+y)$, row recursion on~$R_y$, and column recursion on~$Z_{L_0}(y)\mapsto R_y(t)$).
By~Ben-Sasson and Sudan~\cite[Lemma~6.13]{BenSassonSudan08}, each recursion step multiplies soundness error by~a~constant while reducing $k$ to~at~most $3k/4$, so~$O(\log n)$ levels incur only a~$\poly(n)$ soundness loss.
Indexing every table by~its ordered basis coordinates keeps all recursive lookups affine in~the sampled context and coordinates, while any field arithmetic needed at~terminal ($k\le 16$) or~equation checks is~enforced by~local Boolean gate clauses.
Finally, encoding logical addresses across $n$-bit raw addresses with uniform random representatives equalizes all query marginals to~$\poly(n)2^{-n}$ while losing at~most a~factor~$8$ in~soundness by~majority rounding, and enumerating the $O(\log n)$ extra context bits and representative choices outside the uniform $v$-bit row keeps the number of~alternatives within $2^{O(\ell_n^2)}$.
\end{proof}

\section{Single Rectangular Matrix Products Below Inner Exponent One Half}
\label{sec:single-rectangular}

In~this section we~prove~\Cref{thm:rect-intro} in~full detail.
Throughout this section, dimensions are positive integers, $\log$ is~binary, and $\ln$ is~natural.

\begin{theorem}[Formal version of~\Cref{thm:rect-intro}]
\label{thm:single-rectangular}
For every fixed real $0<\theta<1/2$, there is~a~uniform deterministic RAM algorithm that multiplies one $N\times m$ matrix by~one $m\times N$ matrix, for any integer $1\le m\le N^\theta$, in~time
\[ N^2\poly_\theta(1+\log N,w), \]
where the entries are signed integers of~at~most $w$ bits or~residues modulo a~supplied positive integer of~at~most $w$ bits.
The running time accounts for exact arithmetic, all linear transformations, and all indexing; the polynomial degree and constants may depend on~$\theta$.
\end{theorem}

The construction adapts the polynomial-product splittings, matched-sector separations, and common-slope analysis of~Uzna{\'n}ski~\cite[Lemma~2.1, Sections~3--5, and Appendices~A--C]{Uznanski26} into a~self-contained finite scheme with polynomial bit overhead.
We~proceed in~four steps: defining four constant-size tensor rules and their log-output-preserving rate bookkeeping; proving by~finite linear programming duality and coupled concave sequences that a~balanced finite combination of~rules achieves inner-to-outer log ratio exceeding $\eta$ for any $0<\eta<1/4$; separating matched sectors with small Laurent degrees for both shared-input and shared-output splits; and executing $q$~constant blocks across disjoint output tiles of~a~single requested $N\times N$ product.

\subsection{Tensor Rules, Polynomial Splittings, and Idealized Rates}

A~\emph{tensor} is~a~trilinear form on~three legs $X,Y,Z$, viewed as~a~bilinear map from the first two legs to~the coefficient array on~$Z$; we~write $z(T)$ for the dimension of~$T$ on~leg~$Z$.
Direct sums use disjoint variables on~all three legs, and $[q]T$ denotes $q$~independent copies of~$T$.
In~a~tensor product $T_1\otimes T_2$, each leg is~indexed by~pairs of~coordinates, so~a~linear substitution on~the three legs corresponds to~two input maps and the transpose of~the third map on~outputs.

For any permutation $(i,j,k)$ of~$(X,Y,Z)$, define the dot-product tensor $D_i(q)$ and the convolution tensor $C_{ij}(r,s)$ by
\[ D_i(q)=\sum_{b=0}^{q-1}x^{(i)}_0 x^{(j)}_b x^{(k)}_b,\qquad C_{ij}(r,s)=\sum_{a=0}^{r-1}\sum_{b=0}^{s-1}x^{(i)}_a x^{(j)}_b x^{(k)}_{a+b}. \]
The three orientations $D_X,D_Y,D_Z$ are the \emph{terminal} resources.
Equal orientations combine by~multiplying their dimensions, with $D_i(1)$ the unit tensor; in~particular, $D_Y(a)\otimes D_Z(b)\otimes D_X(c)$ multiplies an~$a\times b$ matrix by~a~$b\times c$ matrix.
For bookkeeping, write
\[ A(x,y)=C_{XY}(x+1,y+1),\qquad B(x,s)=C_{XZ}(x+1,s) \]
for integers $x,y\ge 0$ and $s\ge 1$, together with their images under interchanging $X$ and~$Y$, identifying $C_{ji}(s,r)$ with $C_{ij}(r,s)$ by~reindexing.
The output sizes are $z(A(x,y))=x+y+1$ and $z(B(x,s))=s$.
We~identify $C_{ij}(1,s)=D_i(s)$ and $C_{ij}(r,1)=D_j(r)$ throughout; all remaining tensors $A(x,y)$ and $B(x,s)$ (and their $X,Y$ swaps) are the \emph{intermediate} resources.

A~\emph{split} replaces a~left-hand tensor $P$ by~sectors $T_1,\ldots,T_t$ sharing leg~$i$ and disjoint on~the other two legs: after linear substitutions with Laurent polynomial coefficients in~a~formal variable~$e$, the resulting trilinear form contains no~negative powers of~$e$, and extracting the constant coefficient $[e^0]$ produces the split tensor.
We~use four families of~constant-size rules (together with their $X,Y$ interchanges):
\begin{enumerate}[label=(\arabic*)]
\item \emph{Supply.}
Produce $A(x,y)$ from $z(A(x,y))=x+y+1$ independent scalar products by~evaluating two polynomials at~$0,1,\ldots,x+y$ and interpolating their product using fixed rational coefficients.
This includes direct supply of~$D_X(q)$ and~$D_Y(q)$.
\item \emph{Binary split.}
For $s\ge 2$, split $C_{ij}(r,s)\otimes D_i(2)$ into $C_{ij}(r,s+1)$ and $C_{ij}(r,s-1)$ sharing leg~$i$.
\item \emph{Ternary split.}
Split $C_{ij}(r,3s+r-1)$ into two copies of~$C_{ij}(r,s)$ and one copy of~$C_{ik}(r,s)$ sharing leg~$i$.
\item \emph{Disposal.}
Dispose of~$B(x,s)$ by~restricting to~$a=0$, leaving $D_X(s)$.
Dispose of~$A(x,y)$ by~splitting it~into $D_Y(x+1)$ and $y$~unit sectors $D_Y(1)$ sharing leg~$X$: assign weight~$b$ (factor~$e^b$) on~leg~$Y$ at~index~$b$ and weight~$-\max(0,c-x)$ on~leg~$Z$ at~index~$c$.
Every term $(a,b,a+b)$ with $a\le x$ has nonnegative exponent $b-\max(0,a+b-x)$, vanishing if~and only if~either $b=0$ (giving $D_Y(x+1)$) or~$b>0$ and $a=x$ (giving $y$~unit sectors).
\end{enumerate}

The split identities for rules~(2) and~(3) follow Uzna{\'n}ski~\cite[Appendices~A and~B]{Uznanski26}.
Writing $k$ for the polynomial output leg regardless of~global orientation, in~rule~(2) we~multiply two polynomials $a(t),b(t)$ of~degree at~most $d=s-1$ by~one polynomial $f(t)$ of~degree at~most $r-1$.
The invertible linear change $p=a+tb$ and $h=b-p_{d+1}t^d$ (where $p_j=[t^j]p$) produces lengths $s+1$ and $s-1$; applying the analogous invertible change with $d'=s+r-2$ at~the output transforms the bilinear map into
\[ (p,h)\longmapsto \left(fp,\; fh+p_s t^{s-1}(f-f_{r-1}t^{r-1})\right). \]
Scaling $h$ by~$e^{-1}$ and the second output by~$e$ yields nonnegative $e$-powers whose constant coefficient is~$(fp,fh)$, the desired split.
In~rule~(3), partition the second input interval of~length $3s+r-1$ into consecutive blocks of~lengths $s$, $s+r-1$, and $s$, and partition the output sum index into blocks of~lengths $s+r-1$, $s$, and $s+r-1$.
Scaling the middle input block by~$e$ and the middle output block by~$e^{-1}$ leaves nonnegative exponents; each outer input block can interact only with its matching outer output block (giving two copies of~$C_{ij}(r,s)$), while the surviving middle terms have index triples
\[ (r-1-u,\; s+u+v,\; s+r-1+v)\qquad (0\le u<r,\; 0\le v<s), \]
which form $C_{ik}(r,s)$ with the shared coordinate reversed (bases on~the shared leg are aligned after separation).

\paragraph{Idealized rate bookkeeping.}
For each rule, assign scalar supply count $c=\ln z(A)$ in~rule~(1) and $c=0$ otherwise.
For a~split with left-hand side~$P$ and sectors $T_1,\ldots,T_t$ sharing leg~$i$, assign positive rational frequencies $p_j$ ($\sum_j p_j=1$) to~the sectors, yielding a~gain of~$H(p)=-\sum_j p_j\ln p_j$ in~log dimension of~$D_i$ (counting consumed input dots negatively):
\begin{itemize}
\item if~$i\ne Z$, fix $p_j=z(T_j)/z(P)$ (so~$\sum_j z(T_j)=z(P)$);
\item if~$i=Z$, every sector satisfies $z(T_j)=z(P)$, and any positive rational probability vector $p$ is~permitted.
\end{itemize}
Let $g$ denote the net change in~log dimension of~$D_Z$, let $u_X,u_Y$ denote the net changes in~log dimensions of~$D_X,D_Y$, and let $w_T$ denote the net count (produced minus consumed) of~each intermediate tensor~$T$.
Every rule satisfies the exact output-volume identity
\begin{equation}
\label{eq:rect-balance}
u_X+u_Y+\sum_T w_T\ln z(T)=c.
\end{equation}
Indeed, for a~split sharing an~input leg $i\in\{X,Y\}$, $\sum_j p_j\ln z(T_j)+H(p)=\ln z(P)$ because $p_j=z(T_j)/z(P)$; for a~split sharing~$Z$, every sector has $z(T_j)=z(P)$ and no~entropy is~added to~$u_X$ or~$u_Y$; and rule~(1) supplies $A(x,y)$ directly from $z(A)$ scalar products.

\subsection{Existence of~a~Balanced Finite Combination}

We~now show that a~finite balanced combination of~rules achieves inner-to-outer log ratio arbitrarily close to~$1/4$ (meaning inner exponent arbitrarily close to~$1/2$ relative to~each outer side $c_0/2$).

\begin{lemma}[Balanced finite rule list]
\label{lem:rect-lp}
For every fixed real $0<\eta<1/4$, there exists a~finite list of~rules from~(1)--(4) with positive integer multiplicities, balanced identically on~every intermediate tensor ($w_T=0$ for all~$T$), whose totals satisfy
\begin{equation}
\label{eq:rect-totals}
c_0>0,\qquad u_X=u_Y=\frac{c_0}{2},\qquad g_0>\eta c_0,
\end{equation}
and such that every sector count (multiplicity times~$p_j$) in~the list is~an~integer.
\end{lemma}

\begin{proof}
We~first reduce existence of~the finite list to~infeasibility of~a~dual linear system.
Consider the countable system of~real inequalities in~unknowns $v(T)$ (indexed by~all intermediate tensors~$T$),
\begin{equation}
\label{eq:rect-dual}
\sum_T w_T v(T)+g\le \eta c,
\end{equation}
ranging over all rules in~(1)--(4) (and all rational choices of~$p$ when $i=Z$).
We~claim that if~some finite subsystem of~\eqref{eq:rect-dual} has no~real solution, then a~list satisfying~\eqref{eq:rect-totals} exists.
Write a~finite infeasible subsystem as~$Wv\le d$.
The convex cone generated by~the columns of~$W$, $-W$, and the standard positive basis vectors is~closed: by~Carath{\'e}odory's elimination of~linear dependencies, every cone element is~a~nonnegative combination of~a~linearly independent subset, and there are finitely many subsets.
Because $d$ lies outside this closed cone, the vector from $d$ to~its nearest point in~the cone pairs nonnegatively with every generator and strictly negatively with~$d$, giving a~nonnegative combination of~rules with zero intermediate balance vector and strictly positive total $g-\eta c>0$.
On~the positive support of~this combination, the balancing equations have rational coefficients; approximating the combination inside the rational nullspace preserves positivity and $g-\eta c>0$.
Adding a~small positive rational supply of~$D_X$ and~$D_Y$ if~needed ensures $c_0>0$, adding the $X,Y$-interchanged list symmetrizes $u_X=u_Y$, clearing denominators makes all multiplicities and sector counts integral, and~\eqref{eq:rect-balance} forces $u_X=u_Y=c_0/2$.

Suppose for contradiction that every finite subsystem of~\eqref{eq:rect-dual} is~feasible.
For each growing finite set of~variables, include their disposal rules~(4) and the supply bounds~(1) on~the tensors~$A(x,y)$; these force
\[ v(T)\ge 0\qquad\text{and}\qquad v(A(x,y))\le \eta\ln(x+y+1). \]
For each $B(x,s)$, include also its production by~rule~(3) from~$A(x,3s+x-1)$ together with the supply bounds on~the tensors~$A$ involved; since the fraction of~$B(x,s)$ is~positive, every coordinate $v(T)$ is~confined to~a~fixed compact interval.
By~diagonal subsequence extraction across finite prefixes, there exists a~global real solution $v$ to~all inequalities~\eqref{eq:rect-dual}.
Averaging $v$ with its $X,Y$-swapped copy makes $v$ symmetric under exchanging $X$ and~$Y$.
Extend $v$ to~terminals by~$v(D_X(q))=v(D_Y(q))=0$ and $v(D_Z(q))=\ln q$.

Define the scaled functions
\[ \mathcal{A}(n,y)=(n+y+1)v(A(n,y)),\qquad \mathcal{B}(n,s)=s\,v(B(n,s)),\qquad F(n,s)=\exp\left(\frac{\mathcal{B}(n,s)}{s}\right) \]
for integers $n,y\ge 0$ and $s\ge 1$.
By~symmetry and boundary identifications, $\mathcal{A}(n,y)=\mathcal{A}(y,n)$, $\mathcal{A}(n,0)=0$, and $\mathcal{B}(n,1)=\ln(n+1)$.
For each fixed $n$, rule~(2) sharing leg~$X$ (multiplied by~the left-hand output size) implies that $\mathcal{A}(n,\cdot)$ and $\mathcal{B}(n,\cdot)$ are concave on~$\Z_{\ge 0}$ and $\Z_{\ge 1}$, respectively.
Similarly, rule~(3) sharing leg~$X$ gives
\begin{equation}
\label{eq:rect-coupled}
\begin{aligned}
\mathcal{A}(n,3s+n-1)&\ge 2\mathcal{A}(n,s-1)+\mathcal{B}(n,s),\\
\mathcal{B}(n,3s+n)&\ge 2\mathcal{B}(n,s)+\mathcal{A}(n,s-1).
\end{aligned}
\end{equation}
For any split sharing leg~$Z$, approximating the normalized weights $\exp(v(T_j))/\sum_\ell\exp(v(T_\ell))$ by~positive rational probability vectors $p$ in~$\sum_j p_j v(T_j)+H(p)\le v(P)$ yields $\exp(v(P))\ge\sum_j\exp(v(T_j))$ (with $v$ additive on~tensor products).
Applying this to~rule~(2) sharing~$Z$ (where $P$ includes $D_Z(2)$, contributing factor~$2$) shows that $F(\cdot,s)$ is~concave in~$n$, and applying it~to~rule~(3) sharing~$Z$ with $r=s$ and sector input length $n+1$ (using $X,Y$ symmetry) gives
\begin{equation}
\label{eq:rect-F-super}
F(3n+s+1,s)\ge 3F(n,s).
\end{equation}

Every nonnegative concave sequence on~an~infinite integer ray has nonnegative nonincreasing first differences converging to~its limiting slope, which also equals its limiting ratio to~the argument.
Dividing each inequality of~\eqref{eq:rect-coupled} by~$s$ and taking $s\to\infty$ gives both inequalities between the limiting slopes of~$\mathcal{A}(n,\cdot)$ and $\mathcal{B}(n,\cdot)$, so~they share a~common limiting slope $a(n)\ge 0$.
Summing the two lines of~\eqref{eq:rect-coupled} shows that $R(s)=\mathcal{A}(n,s-1)+\mathcal{B}(n,s)$ satisfies $R(3s+n)\ge 3R(s)$.
Since the affine map $s\mapsto 3s+n$ shifts $s+n/2$ by~factor~$3$, iterating it~$t$ times and letting $t\to\infty$ gives
\[ R(s)\le \lim_{t\to\infty}\frac{R\left(3^t(s+n/2)-n/2\right)}{3^t}=(2s+n)a(n). \]
Because the first differences of~$\mathcal{A}(n,\cdot)$ and $\mathcal{B}(n,\cdot)$ are at~least $a(n)$, both sequences $s\mapsto\mathcal{A}(n,s-1)-(n+s)a(n)$ and $s\mapsto\mathcal{B}(n,s)-sa(n)$ are nondecreasing in~$s\ge 1$.
For any $y\ge 0$ and $s\ge 1$, comparing both terms with their values at~$s'=\max(y+1,s)$ therefore yields
\[ \left(\mathcal{A}(n,y)-(n+y+1)a(n)\right)+\left(\mathcal{B}(n,s)-sa(n)\right)\le R(s')-(2s'+n)a(n)\le 0. \]
Define $D_n=\sup_{s\ge 1}(\mathcal{B}(n,s)-sa(n))$.
Evaluating at~$s=1$ gives $\ln(n+1)-a(n)\le D_n$, and evaluating the coupled inequality at~$y=0$ (where $\mathcal{A}(n,0)=0$) gives $D_n\le (n+1)a(n)$.
Combining with $\mathcal{A}(n,0)=0$ and the slope lower bound yields, for all $n,y\ge 0$ and $s\ge 1$,
\begin{equation}
\label{eq:rect-Dn}
\begin{gathered}
\ln(n+1)-a(n)\le D_n\le (n+1)a(n),\\
ya(n)\le \mathcal{A}(n,y)\le (n+y+1)a(n)-D_n,\qquad
\mathcal{B}(n,s)\le sa(n)+D_n.
\end{gathered}
\end{equation}
Setting $y=\lceil n\ln n\rceil$ in~$ya(n)\le\mathcal{A}(n,y)\le\eta(n+y+1)\ln(n+y+1)$ gives
\[ a(n)\le \eta\ln n+o(\ln n). \]
Since $\eta<1/4$, for all sufficiently large $n$ we~have $0<D_n\le (n+1)a(n)=O(n\ln n)$.

Next, for fixed $s\ge 1$, let $L_s$ be~the limiting slope of~the concave sequence $F(\cdot,s)$.
Iterating~\eqref{eq:rect-F-super} (where $n\mapsto 3n+s+1$ scales $n+(s+1)/2$ by~$3$) yields $F(n,s)\le (n+(s+1)/2)L_s$.
Because every forward difference of~$F(\cdot,s)$ is~at~least $L_s$, we~obtain
\begin{equation}
\label{eq:rect-F-ratio}
\frac{F(n+1,s)}{F(n,s)}\ge 1+\frac{1}{n+(s+1)/2}.
\end{equation}

Set $a_n=\mathcal{A}(n,n)/(2n+1)$ and $b_n=\mathcal{B}(n,2n)/(2n)$.
By~symmetry and the slope lower bound on~each coordinate,
\[
\begin{aligned}
\mathcal{A}(n+1,n+1)-\mathcal{A}(n,n)
&=\left(\mathcal{A}(n+1,n+1)-\mathcal{A}(n+1,n)\right)+\left(\mathcal{A}(n,n+1)-\mathcal{A}(n,n)\right)\\
&\ge a(n+1)+a(n).
\end{aligned}
\]
By~\eqref{eq:rect-Dn}, $a(n)\ge a_n+D_n/(2n+1)$ and $a(n+1)\ge a_{n+1}+D_{n+1}/(2n+3)$, so~rearranging $(2n+3)a_{n+1}-(2n+1)a_n\ge a_n+a_{n+1}+D_n/(2n+1)+D_{n+1}/(2n+3)$ yields
\begin{equation}
\label{eq:rect-an-diff}
a_{n+1}-a_n\ge \frac{D_n}{(2n+1)(2n+2)}+\frac{D_{n+1}}{(2n+2)(2n+3)}.
\end{equation}
For $b_n$, increasing $s$ from $2n$ to~$2n+2$ at~fixed~$n$ increases $\mathcal{B}(n,s)$ by~at~least $2a(n)$, so~using~\eqref{eq:rect-Dn} gives
\[ \frac{\mathcal{B}(n,2n+2)}{2n+2}-\frac{\mathcal{B}(n,2n)}{2n} \ge \frac{2na(n)-\mathcal{B}(n,2n)}{2n(n+1)} \ge -\frac{D_n}{2n(n+1)}. \]
Then increasing $n$ to~$n+1$ at~$s=2n+2$ via~\eqref{eq:rect-F-ratio} gives
\begin{equation}
\label{eq:rect-bn-diff}
b_{n+1}-b_n\ge \ln\left(1+\frac{1}{2n+3/2}\right)-\frac{D_n}{2n(n+1)}.
\end{equation}
Sum~\eqref{eq:rect-an-diff} and~\eqref{eq:rect-bn-diff} from a~sufficiently large constant $n_0$ (where $D_n>0$ for all $n\ge n_0$) to~$N-1$.
For every interior index $n_0<n<N$, the total coefficient of~$D_n$ vanishes identically:
\[ \frac{1}{(2n+1)(2n+2)}+\frac{1}{2n(2n+1)}-\frac{1}{2n(n+1)}=0. \]
The final boundary term $D_N/(2N(2N+1))$ is~positive, so~telescoping gives
\[ a_N+b_N\ge \frac{1}{2}\ln N-O(1). \]
On~the other hand, $a_N\le\eta\ln(2N+1)$ by~the supply bound, and summing~\eqref{eq:rect-an-diff} alone gives $\sum_{n=n_0}^{N-1} D_n/((2n+1)(2n+2))\le a_N-a_{n_0}=O(\ln N)$, so~$\sum_{n=n_0}^N D_n/n^2=O(\ln N)$.
Therefore $D_N/N$ is~bounded above along an~unbounded subsequence of~$N$ (otherwise comparison with the harmonic series $\sum 1/n$ would contradict $O(\ln N)$).
Along that subsequence, \eqref{eq:rect-Dn} gives $b_N\le a(N)+D_N/(2N)\le\eta\ln N+o(\ln N)$, hence $a_N+b_N\le 2\eta\ln N+o(\ln N)$, contradicting $a_N+b_N\ge\frac{1}{2}\ln N-O(1)$ because $\eta<1/4$.
\end{proof}

Note that for any fixed rational $\eta\in(0,1/4)$, a~finite list satisfying~\Cref{lem:rect-lp} can be~found uniformly by~enumeration in~constant time depending only on~$\eta$, since exact balancing uses rationals and log inequalities between rational combinations of~integer logarithms reduce to~comparing integer products.

\subsection{Separating Matched Sectors with Small Degrees}

Take a~split rule with left-hand side~$P$ (including any consumed terminal dot) and raise it~to~a~tensor power~$l$, where $l$ is~a~fixed positive integer multiple of~a~large scaling parameter~$h$ so~that every $lp_j$ is~integral.
Applying the single-rule Laurent substitution in~$e$ to~each factor and extracting $[e^0]$ selects the split tensor power because every factor has nonnegative $e$-degree.
Retain only words of~the chosen multinomial type $(lp_j)_j$ on~both nonshared legs.
Their count $K$ satisfies
\[ \ln K=\ln\frac{l!}{\prod_j (lp_j)!}=lH(p)+O(\ln h),\qquad \ln K\le lH(p), \]
by~bounding log factorials with integrals and noting that the type probability is~at~most~$1$.
Once separated and independently reindexed, every matched sector equals $U=\bigotimes_j T_j^{\otimes lp_j}$, with common output dimension $z(U)$.

We~convert $I$ independent copies of~$P^{\otimes l}$ into $O$ independent copies of~$U$ tensored with a~terminal dot on~the shared leg.
Fix an~integer $R\ge 2$ and set
\begin{equation}
\label{eq:rect-sep-params}
f=\lceil\log h\rceil,\qquad L=2^{2f},\qquad B=2^{8Rf},\qquad Q=LB,\qquad
D=\left\lceil\frac{\log K}{8Rf}\right\rceil,\qquad I=Q^D.
\end{equation}
(When $K=1$, take empty index tuples and $I=O=1$.)
For sufficiently large $h$, $D=O(h)$ with constant independent of~$R$, $K\le B^D\le BK$, and
\begin{equation}
\label{eq:rect-I-bound}
\ln I\le \left(1+\frac{1}{4R}\right)\ln K+O_R(\ln h).
\end{equation}
Assign distinct base-$B$ digit tags $g_j\in[0,B)^D$ (meaning integer coordinates $0\le g_{j,r}<B$) to~the $K$ words.

We~impose two simultaneous tests: each substituted variable carries a~vector exponent modulo~$Q$ (in~$(\Z/Q\Z)^D$) and a~scalar Laurent degree in~a~fresh indeterminate, and we~extract terms of~vector sum~$0\pmod Q$ and scalar degree~$0$.
The vector test is~realized by~$I=Q^D$ copies and Fourier summation, while all scalar Laurent degrees stay polynomial in~$h$ for fixed~$R$.

\begin{lemma}[Sector separation]
\label{lem:rect-separation}
Let $h$ be~sufficiently large for fixed $R\ge 2$, and let $P^{\otimes l}$, $U$, $K$, and~\eqref{eq:rect-sep-params} be~as~above.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Shared input.}
If~leg~$X$ is~shared, there is~a~linear conversion
\begin{equation}
\label{eq:rect-shared-input}
[I]P^{\otimes l}\longrightarrow [K]\left(U\otimes D_X\left((Q-B)^D\right)\right),
\end{equation}
with $O=K$, $(Q-B)^D/I\ge 1/2$, total output ratio $(I z(P^{\otimes l}))/(K z(U)(Q-B)^D)$ between~$1$ and $\poly_R(h)$, and outer log-dimension gain $\ln((Q-B)^D)$ between $lH(p)-O(\ln h)$ and $(1+1/(4R))lH(p)+O_R(\ln h)$.
The symmetric statement holds when leg~$Y$ is~shared.
\item \emph{Shared output.}
If~leg~$Z$ is~shared, setting $A=L-4$ and $T=B/L=2^{(8R-2)f}$, there is~a~linear conversion
\begin{equation}
\label{eq:rect-shared-output}
[I]P^{\otimes l}\longrightarrow \left[K A^D\right]\left(U\otimes D_Z(T^D)\right),
\end{equation}
with $O=KA^D\le I$, $I/O\le 2B=\poly_R(h)$, $z(U)=z(P^{\otimes l})$, and inner log-dimension gain
\[ \ln(T^D)=\left(1-\frac{1}{4R}\right)\ln(B^D)=\left(1-\frac{1}{4R}\right)lH(p)+O_R(\ln h). \]
\item \emph{Work on~spectators.}
Tensored with any spectator tensor~$V$, each conversion~\eqref{eq:rect-shared-input}--\eqref{eq:rect-shared-output} runs over the cyclotomic ring $\mathbb{Q}[\omega]/(\omega^{Q/2}+1)$ using at~most $I\exp(Ch)\dim_i(V)\poly_R(h)$ rational operations on~leg~$i\in\{X,Y\}$ (for a~constant $C$ independent of~$R$) and at~most $I z(P^{\otimes l})z(V)\poly_R(h)$ rational operations on~leg~$Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), suppose leg~$X$ is~shared.
On~leg~$X$, introduce a~fresh vector of~variables for each word label~$t$ with vector exponent~$g_t$ and scalar degree $\|g_t\|^2$, and substitute their weighted sum (aligned to~each word's basis on~the shared leg, putting zero on~unused coordinates).
On~the two nonshared legs of~word~$j$, introduce index tuples $u,v\in[0,Q-B)^D$ with weights
\[ \left(u,\; 2g_j\cdot u\right)\qquad\text{and}\qquad \left(-g_j-v,\; -\|g_j\|^2-2g_j\cdot v\right). \]
Because $g_t+u$ and $g_j+v$ lie in~$[0,Q)^D$, the vector test modulo~$Q$ enforces the exact equality $g_t+u=g_j+v$ without wraparound.
Substituting $u-v=g_j-g_t$ into the total scalar degree yields $\|g_t\|^2+2g_j\cdot(g_j-g_t)-\|g_j\|^2=\|g_t-g_j\|^2$, which vanishes if~and only if~$t=j$ and $u=v$.
This yields~\eqref{eq:rect-shared-input}.
Since $D/L=O(h/h^2)\le 1/2$ for large~$h$, we~have $(Q-B)^D/I=(1-1/L)^D\ge 1-D/L\ge 1/2$.
Moreover, $\ln z(P^{\otimes l})-\ln z(U)=lH(p)$ because $p_j=z(T_j)/z(P)$, so~the output volume ratio $(I/((Q-B)^D))\cdot(z(P^{\otimes l})/(Kz(U)))$ lies between~$1$ and $\poly_R(h)$, and the gain estimates follow from~\eqref{eq:rect-I-bound}.

For~(2), leg~$Z$ is~shared; we~construct the weights digit by~digit.
At~a~digit $g\in[0,B)$ of~word~$j$'s tag, list all pairs $i=(a,u)$ with $0\le a<A$ and $0\le u<T$ in~lexicographic order, numbered from~$0$ to~$AT-1$, and define
\begin{equation}
\label{eq:rect-opp-lists}
X_i=(B+T)a+u,\qquad Y_i=g+(A-1-a)T+(T-1-u),\qquad k(g,a)=X_i+Y_i=g+Ba+AT-1.
\end{equation}
As~$i$ increases lexicographically, $X_i$ strictly increases (by~$1$ within a~block and by~$B+1$ across blocks) while $Y_i$ strictly decreases (by~$1$ at~every step).
For every $i,i'$, we~have $0\le X_i+Y_{i'}\le AB+2AT-3=Q-2B-8B/L-3<Q$, so~no~wraparound occurs modulo~$Q$.
Furthermore, the sums $k(g,a)$ uniquely determine $(g,a)$ via base-$B$ digits.
For $C_{ip}=(X_i+Y_p)^2$, define integer potentials $\alpha_i,\beta_i$ recursively by
\[ \alpha_0=0,\qquad \alpha_{i+1}-\alpha_i=(X_{i+1}-X_i)(X_{i+1}+X_i+Y_i+Y_{i+1}),\qquad \beta_i=C_{ii}-\alpha_i. \]
Then $E_{ip}=C_{ip}-\alpha_i-\beta_p$ satisfies $E_{pp}=0$ and
\[ E_{i+1,p}-E_{i,p}=(X_{i+1}-X_i)(2Y_p-Y_i-Y_{i+1}), \]
which is~strictly negative for $i<p$ and strictly positive for $i\ge p$ because $X$ strictly increases and $Y$ strictly decreases.
Hence $E_{ip}\ge 0$ with equality if~and only if~$i=p$, and summing the increments gives $|\alpha_i|,|\beta_i|=O(Q^2)$.
Now, on~the two nonshared legs of~word~$j$, take all digit tuples of~$i$ and~$p$ independently, with vector coordinates $X_i,Y_p$ and scalar degrees given by~summing $-\alpha_i$ and $-\beta_p$ over the $D$ digits.
On~the shared leg~$Z$, range over all pairs $(t,b)$ with $b\in[0,A)^D$, using the negative of~the digit vector $k(g_t,b)$ and scalar degree equal to~the sum of~squares of~$k(g_t,b)$.
The vector test enforces $X_i+Y_p=k(g_t,b)$ at~every digit, turning the scalar degree into the sum over digits of~$E_{ip}\ge 0$.
Setting this to~$0$ forces $i=p$ digitwise, and~\eqref{eq:rect-opp-lists} forces $t=j$ and equal replica indices~$b$, leaving the $T^D$ choices of~$u$ free inside~$D_Z(T^D)$.
This proves~\eqref{eq:rect-shared-output}.
Since $(A/L)^D=(1-4/L)^D\ge 1-4D/L\ge 1/2$, we~have $I/O=(L/A)^D(B^D/K)\le 2B=\poly_R(h)$, and $\ln(T^D)=\ln(B^D)-D\ln L=(1-1/(4R))\ln(B^D)$.

For~(3), realize the vector test in~the ring $\mathbb{Q}[\omega]/(\omega^{Q/2}+1)$.
Because $Q$ is~a~power of~$2$, for any integer $d$ not divisible by~$Q$, some power of~$2$ applied to~$\omega^d$ equals~$-1$, so~pairing shifts gives $\sum_{t=0}^{Q-1}\omega^{dt}=0$, whereas $Q\mid d$ gives~$Q$.
Multiplying variables of~vector weight~$v$ in~copy $\xi\in(\Z/Q\Z)^D$ by~$\omega^{\xi\cdot v}$, summing over all $I=Q^D$ copies, and dividing by~$I$ implements the vector test exactly via linear maps (transposed on~$Z$).
All scalar Laurent degrees lie in~$O(DQ^2)=\poly_R(h)$, and the split degrees in~$e$ lie in~$O(l)=O(h)$.
For each old coordinate, every tagged entry lands at~a~distinct vector weight (distinct tags or~replica sums on~the shared leg; distinct digit weights on~nonshared legs by~monotonicity in~\eqref{eq:rect-opp-lists} or~digit bounds in~\eqref{eq:rect-shared-input}), so~placing entries into $I$ slots and applying $D$ one-dimensional length-$Q$ transforms along the axes requires no~dense transform across words.
Multinomial word ranking and unranking take $\poly(h)$ operations by~prefix factorial counting, and the split basis changes apply constant-size maps one tensor coordinate at~a~time.
Because every single-rule leg has constant dimension, $l=O(h)$, and~\eqref{eq:rect-I-bound} bounds $I$, every intermediate leg length apart from~$V$ and~$I$ is~at~most $\exp(Ch)$ for a~constant $C$ independent of~$R$, yielding the bound $I\exp(Ch)\dim_i(V)\poly_R(h)$ on~legs $X,Y$.
On~leg~$Z$, the single-rule basis changes never enlarge the $Z$-dimension: if~$Z$ is~nonshared, the sectors before taking the type have total $Z$-size $z(P)$, and if~$Z$ is~shared, its coordinate keeps size $z(P)$.
Hence the $Z$-leg transforms use at~most $Iz(P^{\otimes l})z(V)\poly_R(h)$ operations.
\end{proof}

\subsection{Executing a~Balanced List on~Disjoint Tiles of~One Product}

We~now assemble $q$~blocks of~the balanced list from~\Cref{lem:rect-lp} and schedule them backwards over disjoint tiles of~one $N\times m$ by~$m\times N$ product.

\begin{proof}[Proof of~\Cref{thm:single-rectangular}]
Replacing $\theta$ by~a~larger rational below~$1/2$ if~necessary, choose a~rational $\eta$ with $\theta/2<\eta<1/4$ and fix a~balanced finite list from~\Cref{lem:rect-lp}.
Write $c=c_0/\ln 2$ and choose a~rational $\tau$ with
\begin{equation}
\label{eq:rect-tau}
\frac{\theta c}{2}<\tau<\eta c.
\end{equation}
From here we~measure all dimensions in~binary logarithms.
We~execute $q$~successive blocks, each applying every rule in~the list with multiplicity scaled by~a~large integer~$h$, where $R\ge 2$ and $q\ge 1$ are large constants chosen below.
Each split rule uses one conversion from~\Cref{lem:rect-separation}, while supply and disposal of~$B$ use direct maps ($I=O=1$).

Combine terminals of~each orientation into pools $D_i(M_i)$ by~reindexing.
Prepare all supplies (including those for later blocks) from scalar products at~the start, parking future supplies as~spectators until used.
To~consume a~terminal $D_i(d)$ from a~pool $D_i(M)$ with $M\ge d$, restrict the pool to~$d\lfloor M/d\rfloor$ and factor off~$D_i(d)$; this loses less than~$1$ bit of~log dimension and at~most a~factor~$2$ in~output size.
Produced terminals multiply back into their pools, and only the inner pool~$D_Z$ is~truncated freely since $z(D_Z(b))=1$.

Initialize the stocks as~follows.
Prepare enough copies of~every intermediate tensor for all its uses in~one block; by~exact balancing, the stock is~restored after each block.
Extra copies of~$A(x,y)$ are supplied directly by~rule~(1); copies of~$B(x,s)$ are produced from~$A(x,3s+x-1)$ via rule~(3) scaled by~$z(A(x,3s+x-1))$, and initial copies of~$D_Z(2)$ are produced from~$A(1,3)$ at~scale~$5$.
Using $O(h)$ initialization factors gives an~initial inner pool of~at~least $2^{C_1 h}$ (truncated to~exact size~$2^{C_1 h}$) and outer pools of~$2^{C_1 h}$, where the fixed integer $C_1$ exceeds the per-block consumption of~all three terminals plus the step count and a~safety margin.
After all $q$~blocks finish, dispose of~all remaining intermediate factors by~rule~(4) (multiplying initial stocks by~fixed integers so~counts of~each $A(x,y)$ are divisible by~$x+y+1$).
All initialization and disposal steps involve $O(h)$ factors with constants independent of~$q$ and~$R$.

By~\eqref{eq:rect-totals} and~\Cref{lem:rect-separation}, in~each completed block each outer pool increases in~log dimension by~between $ch/2-O_R(\log h)$ and $ch/2+C_2 h/R+O_R(\log h)$, while the inner pool increases before truncation by~at~least $(g_0/\ln 2)h-C_2 h/R-O_R(\log h)$, for a~constant $C_2$ fixed by~the list.
Fix $R$ large enough that $(g_0/\ln 2)-C_2/R>\tau$, and truncate the inner pool at~the end of~each block to~exact gain $\lfloor\tau h\rfloor$ bits.
For all sufficiently large~$h$, all three pools grow in~every block and the lower outer gain exceeds the kept inner gain by~\eqref{eq:rect-tau}.

Keep in~addition a~separate unused outer factor $D_X(2^{C_3 h})\otimes D_Y(2^{C_3 h})$ supplied directly at~the start, for a~large fixed integer $C_3$ chosen below.
For any spectator tensor~$V$, track the additive ratios $\log(\dim_X(V)/z(V))$ and $\log(\dim_Y(V)/z(V))$.
Parked supplies of~$A(x,y)$ or~outer dots contribute nonpositively.
For the terminal pools alone, these ratios equal $\log(M_Z/M_X)$ and $\log(M_Z/M_Y)$, which stay bounded above by~$O(h)$ at~every block boundary independently of~$q$ because outer pools grow faster than the truncated inner pool.
Within any block, removing active factors or~modifying pools changes either ratio by~at~most $C_4 h$, with $C_4$ independent of~$q$ and~$R$, and the initialization, disposal, and intermediate stocks contribute at~most $O(h)$.
Thus, before including the unused pair, both spectator ratios are at~most $2^{C_5 h}$ with $C_5$ independent of~$q,R$; multiplying by~$D_X(2^{C_3 h})\otimes D_Y(2^{C_3 h})$ divides both ratios by~$2^{C_3 h}$.
Fixing $C_3$ large enough that $2^{C_5 h-C_3 h}\exp(Ch)\le 1$ (with $C$ from~\Cref{lem:rect-separation}(3)) ensures that the input work on~legs $X$ and~$Y$ at~every step is~at~most $\poly_R(h)$ times the left-hand output volume including copies.
The same bound holds on~leg~$Z$ by~\Cref{lem:rect-separation}(3), and holds for initial supplies (where every supplied $A(x,y)$ has both inputs of~size at~most $z(A)$) and direct steps.

Altogether, ignoring copy counts for the moment, the sequence of~steps transforms scalar multiplications into matrix multiplication of~dimensions $a\times b$ by~$b\times d$ satisfying
\begin{equation}
\label{eq:rect-final-dims}
\log b\ge q\lfloor\tau h\rfloor,\qquad
\max(\log a,\log d)\le q\left(\frac{ch}{2}+\frac{C_2 h}{R}+O_R(\log h)\right)+C_6 h,
\end{equation}
where $C_6$ absorbs initialization, disposal, and the unused pair independently of~$q,R$ for large~$h$.
At~every step, the ratio of~left to~right total output size (with that step's own copy counts $I,O$) lies between~$1$ and $\poly_R(h)$.

Now choose a~rational $\sigma$ with $c/2<\sigma<\tau/\theta$, set $\delta=(\sigma-c/2)/4>0$, and increase the constants $R$ and~$q$ so~that the right-hand side of~\eqref{eq:rect-final-dims} is~at~most $qh(\sigma-\delta)$ for all large~$h$.
Given $N$, set
\[ h=\left\lfloor\frac{\lfloor\log N\rfloor}{q\sigma}\right\rfloor. \]
For all sufficiently large~$N$, we~have $m\le N^\theta\le b$ by~\eqref{eq:rect-tau} and~\eqref{eq:rect-final-dims}, and $a,d\le N$.
Partition the requested $N\times N$ output into $M=\lceil N/a\rceil\lceil N/d\rceil$ disjoint $a\times d$ tiles with zero padding, padding the inner dimension to~$b$.
Then
\[ M\ge 2^{2\delta qh}\qquad\text{and}\qquad Mad\le 4N^2. \]
By~\eqref{eq:rect-sep-params} and~\eqref{eq:rect-I-bound}, every step has $1\le O\le I\le 2^{C_7 h}$ for a~constant $C_7$ independent of~$q$.
Fix $q$ large enough that $2\delta q>C_7$, ensuring $M\ge I$ at~every step for all large~$N$.
Schedule copy counts backwards from the $M$ requested tiles: whenever a~step needs $m'$ outputs, request $I\lceil m'/O\rceil$ inputs (zero-padding the final group).
Because $I\ge O$, $m'$ never decreases moving backwards, so~$m'\ge I\ge O$ at~every step and each ceiling loses at~most a~factor~$2$ across the constant number of~steps.
Multiplying the per-step output volume ratios shows that every stage---including the initial scalar multiplications and input tiling---has total volume at~most $N^2\poly_\theta(h)$ rational operations.

Finally, we~verify exact composition and bit complexity.
Use fresh formal variables and cyclotomic root symbols at~each split step (working in~the tensor product of~the finite root rings over~$\mathbb{Q}$, keeping full Laurent coefficient arrays so~negative powers never truncate).
Since there are constantly many steps, each with $\poly_\theta(h)$ degree ranges and root-ring dimension, coefficient extraction at~an~earlier step commutes with later linear maps and incurs only a~$\poly_\theta(h)$ factor per array entry.
Lift modular inputs to~integers.
Each linear stage consists of~$\poly_\theta(h)$ layers of~additions, signed shifts, permutations, and fixed rational scalings or~Fourier divisions by~integers of~$O_\theta(h)$ bits, with at~most $\exp(\poly_\theta(h))$ summands per entry.
Clearing denominators globally across all coordinate stages (doubling the bit length at~the single bilinear multiplication layer) keeps every numerator and common denominator within $\poly_\theta(h,w)$ bits.
The final answers are exact integers; divide out the common denominator exactly and then reduce modulo the supplied modulus if~present.
All array addresses and loop counters fit in~$\poly_\theta(h,w)$ bits, all constants depend only on~$\theta$, and bounded $N$ are handled by~direct summation.
\end{proof}

\section{Multi-Factor Table Summation Below Exponent \texorpdfstring{$\log_2 10$}{log2 10}}
\label{sec:table-summation}

We~now combine~\Cref{thm:single-rectangular} with a~square-selector, index-preserving arity-halving recursion to~prove~\Cref{thm:table-intro}.

\begin{theorem}[Formal version of~\Cref{thm:table-intro}]
\label{thm:table-sum}
Set $\gamma_0=\log 10=3.321928\ldots$.
For every fixed real $\gamma>\gamma_0$, there is~a~uniform deterministic RAM algorithm that, given integers $k\ge 2$ and $L,b,w\ge 1$ satisfying
\begin{equation}
\label{eq:table-ratio}
L\ge 2^{160}k^\gamma b,
\end{equation}
computes the complete table
\[ F(x)=\sum_{\lambda\in\bits^b}\prod_{i=1}^k X_i(x,\lambda)\qquad\left(x=(x_1,\ldots,x_k)\in(\bits^L)^k\right) \]
in~time $2^{kL}\poly_\gamma(kL,w)$ with one polynomial uniform in~$k$.
Here, for each $i\in[k]$ and $\lambda\in\bits^b$, the supplied table $X_i(\cdot,\lambda)$ depends on~all words $x_j$ ($j\ne i$) and on~at~most $L/(8k)$ supplied bit positions of~$x_i$ (which may vary arbitrarily with both~$i$ and~$\lambda$), and entries are $w$-bit signed integers or~residues modulo a~supplied positive $w$-bit integer.
\end{theorem}

The key structural ingredient is~maintaining, at~every recursive node of~arity $K=2^j$, word length~$l$, and inner index length~$h$, a~\emph{common} subset $S_\lambda\subseteq[l]$ of~omitted positions per index~$\lambda$ such that every factor $X_i(\cdot,\lambda)$ ignores all positions of~$S_\lambda$ inside its own word~$x_i$.
In~the modular case we~work throughout modulo the supplied modulus; in~the signed-integer case we~work modulo $2^{kw+b+2}$ and take centered representatives at~the end, which is~exact because $|F(x)|\le 2^{kw+b}$.

\begin{proof}[Proof of~\Cref{thm:table-sum}]
Fix an~integer $R\ge 16$ large enough that $\alpha=5+2/R$ satisfies $\log(2\alpha)<\gamma$, and set $\theta=1/(2+1/R)<1/2$.
We~will invoke~\Cref{thm:single-rectangular} at~this fixed~$\theta$.

We~first describe the recursive procedure on~a~node with $K=2^j$ words of~length~$l$, inner index length~$h$, and supplied common omission sets $S_\lambda\subseteq[l]$ ($\lambda\in\bits^h$) satisfying $|S_\lambda|\ge s$, where $s\ge h$ will be~verified below.
At~the base case $K=1$ ($j=0$), each factor table $X_1(\cdot,\lambda)$ depends on~at~most $l-|S_\lambda|\le l-h$ bits.
Expand each table into its unique multilinear polynomial over the working ring on~its visible bits by~running the M{\"o}bius transform (for each visible bit~$i$ in~turn, subtract the entry at~$A\setminus\{i\}$ from the entry at~$A$ for all $A\ni i$), add the resulting coefficient arrays into one shared array on~all $l$~bits (placing zero on~every monomial using an~omitted bit), and evaluate the summed multilinear polynomial at~all $2^l$ inputs by~reversing the transform (adding $A\setminus\{i\}$ into~$A$).
Because $2^h\cdot 2^{l-h}=2^l$, this base case runs in~time $2^l\poly(kL,w)$ even when the sets $S_\lambda$ have empty intersection across distinct~$\lambda$.

For an~internal node with $K=2^j\ge 2$, define the square-selector dimensions
\[ u=\lceil(2+1/R)h\rceil,\qquad d=2u, \]
and pair the $K$ words into $K/2$ pairs $(x_i,y_i)$ ($i\in[K/2]$) with corresponding factor tables $F_i,G_i$.
Designate the first $d$ bits of~$x_1$ as~a~selector $c=(a,v)\in\bits^u\times\bits^u$, fix the first $d$ bits of~every other word in~turn, and write $I=[l]\setminus[d]$.
We~construct a~swap code assigning to~each selector $c\in\bits^d$ a~binary string $C_c\in\bits^I$ such that for all distinct $c\ne c'$ and all $\lambda\in\bits^h$,
\begin{equation}
\label{eq:swap-code}
\left|\{e\in I\cap S_\lambda : C_c(e)\ne C_{c'}(e)\}\right|\ge \beta_j\,|I\cap S_\lambda|,\qquad \beta_j=\frac{1-2^{-j}}{2}.
\end{equation}
Given this code, form $K/2$ new words $z_1,\ldots,z_{K/2}$ of~length $l'=2(l-d)$ indexed by~$I\times\bits$.
At~selector $c\in\bits^d$, decode the nonfixed positions of~each pair by
\[ x_i(e)=z_i(e,C_c(e)),\qquad y_i(e)=z_i(e,1-C_c(e))\qquad (e\in I). \]
For every fixed selector~$c$, these coordinate swaps form a~bijection, so~ranging over all fixed first bits, all selectors~$c$, and all new words $(z_1,\ldots,z_{K/2})$ enumerates all $2^{Kl}$ original inputs bijectively.
Write $F_i(c,\lambda)$ and $G_i(c,\lambda)$ for the decoded factors at~a~fixed setting of~the fixed bits and new words.

For every setting of~the fixed bits and new words, form the $2^u\times 2^h$ matrix $A$ and the $2^h\times 2^u$ matrix $P$ defined by
\[ A(a,\lambda)=\sum_{v_1\in\bits^u}\prod_{i=1}^{K/2} F_i((a,v_1),\lambda),\qquad P(\lambda,v)=\sum_{a_2\in\bits^u}\prod_{i=1}^{K/2} G_i((a_2,v),\lambda). \]
Both arrays are computed across all new words simultaneously by~arity-$K/2$ recursive calls of~index length $h'=h+d$ (padding the $u$-bit summation index $v_1$ or~$a_2$ canonically with zeros and assigning zero factors with all positions omitted to~invalid indices).
At~fixed $(a,\lambda)$ and valid index $v_1$, every factor $F_i((a,v_1),\lambda)$ omits the positions $(e,C_{(a,v_1)}(e))$ for $e\in I\cap S_\lambda$ inside~$z_i$, giving $|I\cap S_\lambda|\ge s-d$ common omissions; symmetrically, for $P(\lambda,v)$ at~index~$a_2$, every factor $G_i((a_2,v),\lambda)$ omits $(e,1-C_{(a_2,v)}(e))$ for $e\in I\cap S_\lambda$.
Because $u\ge (2+1/R)h$ implies $h\le\theta u$, i.e., $2^h\le (2^u)^\theta$, multiplying $A$ by~$P$ via~\Cref{thm:single-rectangular} takes time $2^{2u}\poly_R(kL,w)=2^d\poly_R(kL,w)$ per matrix pair.
Across all $2^{Kl-d}$ settings of~the fixed bits and new words, the local matrix multiplications take total time $2^{Kl}\poly_R(kL,w)$.

At~selector $c=(a,v)$, the product entry equals
\[ (AP)(a,v)=\sum_{\lambda\in\bits^h}\sum_{v_1\in\bits^u}\sum_{a_2\in\bits^u} \prod_{i=1}^{K/2} F_i(c_1,\lambda)\,G_i(c_2,\lambda), \qquad c_1=(a,v_1),\quad c_2=(a_2,v). \]
Crucially, both factors in~every term share the \emph{same} summation index~$\lambda$.
The terms with $c_1=c_2$ are precisely the desired summands with $c_1=c_2=(a,v)$.
To~subtract all cross terms $c_1\ne c_2$ at~a~fixed selector $c=(a,v)$ and fixed other first bits, invoke one arity-$K/2$ correction call of~index length $h'=h+d$, indexed by~$(\lambda,v_1,a_2)\in\bits^h\times\bits^u\times\bits^u$ (assigning zero factors whenever $c_1=c_2$).
At~every valid index $c_1\ne c_2$, combine $F_i(c_1,\lambda)\,G_i(c_2,\lambda)$ into one factor for pair~$i$.
Whenever $e\in I\cap S_\lambda$ satisfies $C_{c_1}(e)\ne C_{c_2}(e)$, the new coordinate $(e,C_{c_1}(e))$ of~$z_i$ decodes into $x_i(e)$ under~$c_1$ (omitted by~$F_i(c_1,\lambda)$) and into $y_i(e)$ under~$c_2$ (omitted by~$G_i(c_2,\lambda)$), and neither decoding reads that bit anywhere else.
By~\eqref{eq:swap-code}, every valid correction index therefore retains at~least $\beta_j(s-d)$ common omitted positions inside each~$z_i$, and both preparation families retain at~least $s-d\ge\beta_j(s-d)$ common omissions.
Subtracting the correction table from~$AP$ completes the reduction.

We~now initialize the root and verify all parameter bounds across the recursion.
Set $J_0=\lceil\log k\rceil$ and $K_0=2^{J_0}$.
Create $K_0$ root words of~length $l_0=\lfloor L/2\rfloor$ by~splitting $K_0-k$ of~the original words into two halves of~length~$l_0$ (keeping the original factor on~the first half and placing the constant~$1$ on~the second half) and taking the first $l_0$ bits of~the remaining $2k-K_0$ words, looping over all unused original bits as~fixed outer data.
The root output volumes sum to~$2^{kL}$.
For each $\lambda\in\bits^b$, delete from~$[l_0]$ every specified own-word position used by~any original factor in~its retained first part; at~most $k\cdot L/(8k)=L/8$ positions are removed, leaving a~common omission set $S_\lambda\subseteq[l_0]$ of~size at~least $l_0-L/8\ge L/4=s_0$.
(Dependence of~an~original factor on~the second half of~a~split word is~allowed because that second half is~a~separate word in~the $K_0$-word instance.)

Set $h_0=b$, and for depths $i=0,1,\ldots,J_0-1$ (with $j=J_0-i\ge 1$) define
\[ u_i=\lceil(2+1/R)h_i\rceil,\qquad d_i=2u_i,\qquad h_{i+1}=h_i+d_i,\qquad l_{i+1}=2(l_i-d_i),\qquad s_{i+1}=\beta_j(s_i-d_i). \]
Since $h_0=b\ge 1$ and $R\ge 16$, we~have $d_i\le (4+2/R)h_i+2\le 7h_i$ and $h_{i+1}\le\alpha h_i+2$.
By~induction, $h_i\le\alpha^i b+2(\alpha^i-1)/(\alpha-1)\le 2\alpha^i b$ because $\alpha>5$ gives $2/(\alpha-1)<1/2\le b$.
Furthermore, since $2\alpha=10+4/R<16$ and $2^{J_0}<2k$, we~have $(2\alpha)^{J_0}<(2\alpha)\,k^{\log(2\alpha)}<16k^\gamma$.
Because any subset of~the factors $1-2^{-j}$ ($j\ge 1$) has product at~least $1/2\cdot(1-\sum_{j\ge 2}2^{-j})=1/4$, unrolling the recurrence for $s_i$ using~\eqref{eq:table-ratio} gives
\[ 2^i s_i\ge \frac{L}{16}-\sum_{t=0}^{i-1}2^t d_t \ge \frac{L}{16}-14b\sum_{t=0}^{i-1}(2\alpha)^t \ge \frac{L}{16}-28k^\gamma b \ge \frac{L}{32}. \]
Consequently, $l_i\ge s_i>0$ at~every level, $s_{J_0}\ge h_{J_0}$ at~the arity-one leaves, and
\[ \frac{s_i}{h_i}\ge \frac{L}{64b(2\alpha)^i}\ge \frac{2^{160}k^\gamma}{64(2\alpha)^i}\ge 2^{140}(2\alpha)^{J_0-i}. \]

To~construct the swap code~\eqref{eq:swap-code} deterministically at~depth~$i$ ($j=J_0-i\ge 1$), choose the codewords $C_c\in\bits^I$ sequentially in~order of~$c\in\bits^{d_i}$.
On~any fixed $I\cap S_\lambda$ of~size $m\ge s_i-d_i$, a~uniform string $C_c$ disagrees with a~fixed earlier $C_{c'}$ on~fewer than $\beta_j m=(1/2-2^{-j-1})m$ positions with probability at~most $\exp(-(s_i-d_i)/(2\cdot 4^j))$ by~\Cref{lem:hoeffding}.
There are at~most $2^{d_i+h_i}$ pairs $(c',\lambda)$ to~test.
Since $s_i-d_i\ge s_i/2$, $d_i+h_i\le 8h_i$, and $2\alpha>10>4$, the expected number of~failing pairs is~at~most $2^{d_i+h_i}\exp(-2^{138}(2\alpha/4)^j h_i)<1$.
Fixing the bits of~$C_c$ one by~one to~keep this conditional expectation nonincreasing (computing exact binomial tails on~unassigned positions in~polynomial time) builds all codewords in~time $2^{2d_i+h_i}\poly(kL)$, which fits inside $2^{Kl_i}\poly(kL)$ because $Kl_i\ge 2s_i\gg 2d_i+h_i$.

Finally, we~bound the total work across the recursion tree.
At~a~node with $K=2^j$, $l=l_i$, $h=h_i$, and $d=d_i$, each setting of~the $(K-1)d$ fixed bits invokes $2^{u+h}\le 2^d$ calls for~$A$, $2^{u+h}\le 2^d$ calls for~$P$, and $2^d$ correction calls, each on~output volume $2^{(K/2)\cdot 2(l-d)}$.
Hence each of~the three child families has combined output volume at~most
\[ 2^{(K-1)d}\cdot 2^d\cdot 2^{K(l-d)}=2^{Kl}. \]
Each node stores its factor tables on~all other words and at~most $l_i-\lceil s_i\rceil$ positions of~its own word per $(i,\lambda)$, requiring at~most $K2^{Kl_i}$ entries since $s_i\ge h_i$ (and reading original input tables fits since $b+L/(8k)\le L$).
Each child table entry is~prepared by~zeroing omitted bits and performing at~most two parent lookups using the swap decoding, with polynomial address and arithmetic work per entry because $Kl_i$ never increases down a~path.
Summing output volumes across all levels $0\le i\le J_0$ multiplies the root volume $2^{kL}$ by~at~most $\sum_{i=0}^{J_0}3^i\le 3\cdot 3^{J_0}=\poly(k)$, while the local matrix multiplications add only a~$\poly_\gamma(kL,w)$ factor per node entry.
\end{proof}

\begin{remark}[Standalone table-summation milestones]
\label{rem:table-milestones}
Two self-contained variants of~\Cref{thm:table-sum} avoid~\Cref{thm:single-rectangular} altogether and trace the progression from Coppersmith's $k^5$ ratio down to~$\log 10$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Direct index-preserving convolution ($\gamma\approx 3.815$, uniform polynomial across all arities).}
Choosing $m=O(h)$ and a~linear code $D\colon\F_2^{a_0}\to\F_2^m$ whose weight-$m/16$ coset leaders keep every directed difference $U_\mu\setminus U_\lambda$ intersecting $\supp(c)$ on~a~set $\mathcal{C}\subseteq\{0,\ldots,15\}^m$ of~$2^r$ box vectors, splitting $c$ into $a(c,\lambda)=c|_{U_\lambda}$ and $b'(c,\lambda)=c|_{[m]\setminus U_\lambda}$ enforces $\lambda=\mu$ whenever $a(c_1,\lambda)+b'(c_2,\mu)\equiv c\pmod{16}$.
Evaluating the box convolution via exact transforms over $\Z[\omega]/(\omega^8+1)$ inside the same swap-code recursion gives time $2^{kL}\poly(kL,w)$ (with one fixed polynomial independent of~$k$) whenever $L\ge 2^{170}k^\gamma b$ for $\gamma=\log\left(2\left(1+4/(1-\mathcal{H}(1/16))\right)\right)\approx 3.8147$, where $\mathcal{H}(p)=-p\log p-(1-p)\log(1-p)$.
\item \emph{Batched rectangular products ($\gamma>\log(2(1+3\log 3))\approx 3.5248$).}
Grouping the $2^{Kl-d}$ rectangular products at~a~node into batches of~$M=\binom{3h}{h}$ products of~size $2^{2h}\times 2^h$ by~$2^h\times 2^u$ (with $u\approx(1+1/(4R))\log M$) and separating them via a~partial-assignment subset-sum transform on~$\{0,1,*\}^m$ ($m=3h$) coupled with a~base-$Q$ squared-distance test over $\Z[\omega]/(\omega^{Q/2}+1)$ runs in~time $2^{kL}\poly_R(kL,w)$ whenever $L\ge 2^{180}R^4 k^{\gamma_R} b$ with $\gamma_R=\log(2(1+3\log 3+1/R))$ for any fixed integer $R\ge 16$.
\end{enumerate}
\end{remark}

\section{Joint Modular Sums of~Products and Simultaneous Diagonalization}
\label{sec:joint-sums}

We~now use~\Cref{thm:table-sum} to~construct $\ENP$ sign functions that are exponentially uncorrelated with products of~bounded complex functions on~grouped direct views multiplied by~arbitrary modular signs of~sums of~products across those views.
Let us~specify the class of~test functions.

Fix an~input length~$N$ (with $\ell=\lceil\log N\rceil$) and a~common list of~at~most $k$ binary affine views on~$\bits^N$, partitioned into at~most $a$ groups with direct kernel subspaces within each group.
Let $Z_j\colon\bits^N\to\C$ be~arbitrary functions of~individual views in~the list satisfying $|Z_j(x)|\le 1$.
For integers $s\ge 0$, prime powers $q_1,\ldots,q_s\ge 2$ (repetitions allowed), and integers $w_1,\ldots,w_s\ge 0$, let $f_i\colon\Z/q_i\Z\to\{-1,1\}$ be~arbitrary signs and let each $S_i\colon\bits^N\to\Z$ be~a~sum of~at~most $2^{w_i}$ products of~functions on~individual views in~the list taking values in~$\{-1,0,1\}$ (empty products equal~$1$, and no~single view need see all factors of~a~product).
Define
\begin{equation}
\label{eq:joint-test}
J=\prod_{i=1}^s 4096\,q_i(1+w_i),\qquad
Z(x)=\left(\prod_j Z_j(x)\right)\left(\prod_{i=1}^s f_i\left(S_i(x)\bmod q_i\right)\right),
\end{equation}
with $J=1$ when $s=0$.

We~prove two parallel theorems via the same core construction: one at~a~fixed scale $H(N)$ for \emph{arbitrary} direct kernel subspaces, and one across \emph{all} scales simultaneously when the kernel subspaces lie inside a~designated region of~common coordinates.

\begin{theorem}[Fixed-scale joint modular sums on~arbitrary direct subspaces]
\label{thm:joint-fixed-scale}
Fix a~rational $0<\epsilon<1/2$ and a~polynomial-time computable integer function $H(N)$ satisfying $N^\epsilon\le H(N)\le N^{1-\epsilon}$ for all sufficiently large~$N$.
There exist a~constant $c_\epsilon>0$ (independent of~$\gamma$) and one total language $L\in\ENP$ such that for every fixed $\gamma>\log 10$, at~every sufficiently large $N$ (threshold depending on~$\epsilon,H,\gamma$),
\[ \left|\E_{x\sim U_N}\left[(-1)^{L_N(x)}Z(x)\right]\right|\le 2^{-b/20} \]
simultaneously for all nonuniform tests $Z$ of~the form~\eqref{eq:joint-test} with arbitrary $H$-dimensional direct kernel subspaces within each group and all integers satisfying
\begin{equation}
\label{eq:fixed-scale-cond}
\lfloor N^\epsilon\rfloor\le k\le N,\qquad 1\le a\le k,\qquad s,w_i\ge 0,\qquad b\ge\ell^6,\qquad a k^\gamma b J\le c_\epsilon H.
\end{equation}
\end{theorem}

\begin{theorem}[Multi-scale joint modular sums on~common coordinates]
\label{thm:common-coord}
There exists an~absolute integer $A\ge 1$ with the following property.
Given a~parameter $N$ (with $\ell=\lceil\log N\rceil$ and $m=2A\ell$) and integers $n,g_*$ satisfying $7N/8\le n\le N$ and $1\le g_*\le N/(32m)$, set $l=n-mg_*$.
There is~a~uniform $2^{O(N)}$-time procedure with a~tagged $\cc{NP}$ oracle taking $(N,n,g_*)$ and an~$n$-bit input $y\in\bits^n$ and outputting a~sign $F_{N,n,g_*}(y)\in\{-1,1\}$ such that for every fixed $\gamma>\log 10$ and all sufficiently large~$N$ (threshold depending only on~$\gamma$),
\[ \left|\E_{y\sim U_n}\left[F_{N,n,g_*}(y)\,Z(y)\right]\right|\le 2^{-b/20} \]
simultaneously for all nonuniform tests $Z$ of~the form~\eqref{eq:joint-test} on~$\bits^n$ whose grouped direct kernel subspaces each have dimension~$h$ and are supported inside the first $l$ coordinates, for all integers satisfying
\begin{equation}
\label{eq:common-coord-cond}
\ell^8\le h\le g_*,\qquad m\le k\le n,\qquad 1\le a\le k,\qquad s,w_i\ge 0,\qquad b\ge\ell^6,\qquad a k^\gamma b J\le 2^{-210} h.
\end{equation}
\end{theorem}

Observe that in~\eqref{eq:fixed-scale-cond} we~may assume without loss of~generality that $kH\le aN$: within each group, directness forces at~most $\lfloor N/H\rfloor$ views, so~replacing $k$ by~$\min(k,\lfloor aN/H\rfloor)$ preserves $k\ge\max(a,\lfloor N^\epsilon\rfloor)$, accommodates the full list of~views, and only relaxes the upper bound on~$ak^\gamma bJ$.
Similarly, in~\eqref{eq:common-coord-cond} we~may assume $kh\le an$ because $n/h\ge m$.

\subsection{Simultaneous Independent Representatives and Integer Lifts}

We~begin with three self-contained lemmas used to~verify candidate approximations and amplify fourth-moment hardness.
The first extracts jointly independent basis vectors across multiple groups of~direct subspaces.

\begin{lemma}[Simultaneous independent representatives]
\label{lem:joint-basis}
Let $W_1,\ldots,W_K\subseteq\F_2^r$ be~subspaces partitioned into $A$ groups such that the subspaces within each group form a~direct sum, and suppose $\dim(W_i)\ge G$ for every $i\in[K]$.
Then one can find $L_0=\lfloor G/A\rfloor$ vectors in~each $W_i$ such that all $KL_0$ chosen vectors are jointly linearly independent over~$\F_2$, in~time polynomial in~$r,K,L_0$.
\end{lemma}

\begin{proof}
Create $L_0$ slots for each subspace $W_i$, assigning a~basis of~$W_i$ as~the allowed vector list at~each of~its slots.
For any nonempty subset $S$ of~slots spanning $p$ distinct subspaces, some group contains at~least $p/A$ of~those subspaces, so~by~directness the union of~the allowed lists over~$S$ spans a~subspace of~dimension at~least $pG/A\ge pL_0\ge |S|$.
Maintain a~linearly independent assignment on~a~subset of~slots and extend it~one slot at~a~time.
Starting from an~unfilled slot, build a~directed graph on~slots: from any reached slot, inspect its allowed vectors; if~some vector lies outside the span of~the currently assigned representatives, declare an~exit; otherwise, add directed edges to~every filled slot whose representative carries a~nonzero coefficient in~the unique linear expansion of~that vector.
If~no~exit is~reachable, then every allowed vector of~every reached slot lies in~the span of~the reached filled representatives, whose count is~strictly smaller than the number of~reached slots (since the starting slot is~unfilled), contradicting the dimension lower bound above.
Take a~shortest directed path from the starting slot to~an~exit, and reassign each slot on~the path to~the vector witnessing its outgoing edge (giving the exit vector to~the last slot).
By~shortestness, the exit vector lies outside the old span, and each earlier reassigned vector has a~nonzero coefficient on~the next slot's old representative and zero on~all strictly later ones; hence triangular elimination preserves linear independence and increases the number of~filled slots by~$1$.
Each augmentation uses only breadth-first search and binary Gaussian elimination.
\end{proof}

Next, we~lift arbitrary sign tables modulo a~prime power $q=p^e$ to~low-degree integer polynomials via periodic finite differences.

\begin{lemma}[Integer polynomial lift of~modular signs]
\label{lem:integer-lift}
Let $q=p^e\ge 2$ be~a~prime power and $R\ge 1$ be~an~integer.
Set $r=5R$, $K=6qR$, $v=\lfloor K/(p-1)\rfloor$, and $M'=p^{r+v}$.
For every sign table $f\colon\Z/q\Z\to\{-1,1\}$, there is~an~integer polynomial $F\in\Z[z]$ of~degree less than~$K$ with coefficients in~$[0,M'-1]$ such that for every integer $z\in\Z$ (positive, zero, or~negative),
\[ F(z)\equiv p^v f(z\bmod q)\pmod{M'},\qquad \log M'\le 11qR. \]
Moreover, $F$ can be~constructed deterministically in~time $2^{O(K+R)}\poly(q,R)$.
\end{lemma}

\begin{proof}
Consider the Boolean periodic table $g(t)=(1-f(t\bmod q))/2\in\bits$ of~period~$q$.
Let $E$ be~the shift operator $(Eg)(t)=g(t+1)$ and $\Delta=E-I$.
Because $E^q=I$ and $q=p^e$ is~a~power of~$p$, $(E-I)^q\equiv E^q-I=0\pmod p$, so~every entry of~$\Delta^j g$ is~divisible by~$p^{\lfloor j/q\rfloor}$.
In~the ring $(\Z/p^r\Z)[X]/(X^{qr})$, the identity $(1+X)^z=\sum_{j=0}^{qr-1}\binom{z}{j}X^j$ holds for every $z\in\Z$ (for negative $z$, inverting $1+X$ yields the integer negative binomial coefficients).
Applying this to~$E=I+\Delta$ at~$t=0$, where $\Delta^{qr}g\equiv 0\pmod{p^r}$ and $qr=5qR<K$, gives
\[ g(z\bmod q)\equiv \sum_{j=0}^{K-1}\binom{z}{j}(\Delta^j g)(0)\pmod{p^r}. \]
Multiply both sides by~$p^v$.
For every $j<K$, Legendre's formula bounds the $p$-adic valuation of~$j!$ by~$\sum_{t\ge 1}\lfloor j/p^t\rfloor<j/(p-1)\le v$.
Writing $\binom{z}{j}=z(z-1)\cdots(z-j+1)/j!$, canceling all factors of~$p$ dividing $j!$ against $p^v$, and replacing the remaining coprime factor of~$j!$ by~its inverse modulo~$M'=p^{r+v}$ produces an~integer polynomial $D(z)$ of~degree less than~$K$ satisfying $D(z)\equiv p^v g(z\bmod q)\pmod{M'}$ for all $z\in\Z$.
Setting $F(z)=(p^v-2D(z))\bmod M'$ gives $F(z)\equiv p^v f(z\bmod q)\pmod{M'}$.
Finally, $\log p\le p-1\le q$ implies $\log M'=(r+v)\log p\le 5R\log p+K\le 11qR$.
\end{proof}

The third lemma turns an~$L_4$-norm lower bound against a~finite class~$\mathcal{Q}$ into a~rational signed witness suitable for XOR amplification with unit-expectation moment control.

\begin{lemma}[Signed witness and fourth-moment decomposition]
\label{lem:signed-witness}
Let $\mathcal{Q}$ be~a~finite, sign-symmetric class of~functions $Q'\colon\bits^n\to[-1,1]$ containing the constants, and let $F\colon\bits^n\to\{-1,1\}$ satisfy
\[ \left\|F-\sum_j c_j Q'_j\right\|_4>\eta \]
for every finite real sum with $Q'_j\in\mathcal{Q}$ and $\sum_j|c_j|\le W$, where $0<\eta\le 1$ and $W\ge 1$.
Set $\kappa=\eta^4/2$, $\alpha=(\kappa/8)^3$, and $\rho=\alpha\kappa/2$.
Then there exist rational tables $U,Q,\psi\colon\bits^n\to\R$ satisfying
\begin{equation}
\label{eq:witness-props}
\begin{gathered}
F=U+\alpha\psi,\qquad \E|\psi|\le 1,\qquad \max_{Q'\in\mathcal{Q}}|\E[\psi Q']|\le W^{-1},\\
|U|^{4/3}\le Q,\qquad \E Q\le 1,\qquad \E|U|\le 1-\rho.
\end{gathered}
\end{equation}
Moreover, if~maximizing $\E[\psi Q']$ over $Q'\in\mathcal{Q}$ is~computable in~time $2^{O(n)}$ via a~padded $\cc{NP}$ oracle, then $U,Q,\psi$ are computable deterministically in~time $\poly(W/\kappa)\cdot 2^{O(n)}$ with the same oracle, using $O((1+W^2/\kappa^2)(1+\log(W/\kappa)))$ bits per rational denominator and numerator.
\end{lemma}

\begin{proof}
We~first construct a~rational residual $r=F-A$ and $\psi=r^3$ by~iterative descent.
Start at~$A=0$ (so~$\E r^4=1$).
At~each step, find a~maximizer $Q_*\in\mathcal{Q}$ of~$\E[r^3 Q']$ (which equals $\max_{Q'\in\mathcal{Q}}|\E[r^3 Q']|$ by~sign symmetry).
If~$\E[r^3(WQ_*-A)]\le\kappa$, halt and set $\psi=r^3$.
Otherwise, update $A\gets(1-\tau)A+\tau WQ_*$ with $\tau=\kappa/(64(W+1)^2)$, which preserves the weight bound $\le W$.
To~verify descent, assume $\E r^4\le 1$ and set $D=WQ_*-A$, so~$|D|\le 2W$ pointwise and $2W\tau\le 1$.
Expanding $\E[(r-\tau D)^4]$ and bounding the second-, third-, and fourth-order terms by~H{\"o}lder's inequality (using $\E|r|^j\le 1$ for $j\le 4$) shows that their combined magnitude is~at~most $6(2W\tau)^2+4(2W\tau)^3+(2W\tau)^4\le 11(2W\tau)^2\le\kappa\tau$, while the linear term decreases $\E r^4$ by~more than $4\kappa\tau$.
Thus each move decreases $\E r^4$ by~at~least $3\kappa\tau>\kappa\tau$, forcing termination in~at~most $1/(\kappa\tau)=64(W+1)^2/\kappa^2$ steps.
At~termination, $\E|\psi|\le(\E|\psi|^{4/3})^{3/4}=(\E r^4)^{3/4}\le 1$, and because $\|r\|_4>\eta$ and $\E[r^3 A]\ge W\E[\psi Q_*]-\kappa$, we~obtain
\[ 1\ge \E[F\psi]=\E[r^4]+\E[r^3 A]\ge \eta^4+W\E[\psi Q_*]-\kappa=\kappa+W\E[\psi Q_*]. \]
Hence $\E[F\psi]\ge\kappa$ and $\max_{Q'\in\mathcal{Q}}|\E[\psi Q']|\le W^{-1}$.

Now define $U=F-\alpha\psi$ and $Q=1-\frac{4}{3}\alpha F\psi+2(\kappa/8)^4 r^4$.
Consider the univariate polynomial $q(y)=1-\frac{4}{3}y^3+2y^4$.
Direct expansion in~$u=x-1$ verifies the sum-of-squares identity
\[ 3q(y)-4(1-y^3)x+x^4 =\frac{2}{3}(x-1)^2(x+2)^2+\frac{1}{3}\left((x-1)^2-3y^2\right)^2+2y^2(x-1+y)^2+y^4\ge 0 \]
for all real $x,y$.
Substituting $x=(1-y^3)^{1/3}$ yields $|1-y^3|^{4/3}\le q(y)$, while substituting $x=\pm 1$ yields $|1-y^3|\le(1+3q(y))/4$.
Applying both inequalities at~$y=(\kappa/8)Fr$ (where $1-y^3=FU$ and $q(y)=Q$) gives $|U|^{4/3}\le Q$ pointwise, $\E Q\le 1-\frac{4}{3}\alpha\kappa+2(\kappa/8)^4=1-\frac{13}{12}\alpha\kappa\le 1-\alpha\kappa$, and $\E|U|\le (1+3(1-\alpha\kappa))/4=1-\frac{3}{4}\alpha\kappa\le 1-\rho$.
Tracking a~common denominator multiplied by~$64(W+1)^2/\kappa$ at~each update yields the stated bit and time bounds.
\end{proof}

\subsection{Universal Program Profiles, Exact Verification, and Amplification}

Because the two constructions share identical verification, diagonalization, universal program enumeration, and XOR amplification machinery, we~prove them in~parallel and mark the few parameter distinctions explicitly.

\begin{proof}[Proof of~\Cref{thm:joint-fixed-scale,thm:common-coord}]
Let $C_0\ge 1$ be~an~absolute integer gap exponent determined solely by~the fixed short verifier of~\Cref{lem:short-test} and the fourth-moment rounding estimate below (independent of~all profiles, $\gamma$, and block parameters).
Set the block parameters in~the two cases as~follows:
\begin{itemize}
\item \emph{Fixed-scale case (\Cref{thm:joint-fixed-scale}).}
Fix an~integer $d\ge 1$ with $\epsilon d>12+16(C_0+1)$, and set $m_1=\lfloor N^\epsilon\rfloor$, $g=\lfloor H(N)/(4d)\rfloor$, and $n_0=N-dg$.
Reserve $m_1$ disjoint $g$-bit blocks among the $N$ input bits (feasible since $m_1 g\le N/(4d)$).
A~\emph{label} deletes $d$ of~these $m_1$ blocks, leaving $n_0\ge 3N/4$ bits.
Set $c_\epsilon=2^{-210}/d$.
\item \emph{Common-coordinate case (\Cref{thm:common-coord}).}
Fix an~absolute integer $A>12+16(C_0+1)$, set $m_1=m=2A\ell$, and reserve $m$ disjoint $g_*$-bit blocks in~the last $mg_*$ positions of~the $n$-bit input (leaving the first $l=n-mg_*$ coordinates intact).
A~\emph{label} deletes $A\ell$ of~these $m$ blocks, leaving $n_0=n-A\ell g_*\ge 7n/8\ge 3N/4$ bits.
\end{itemize}
Notice the shared combinatorial property of~labels: for any fixed label, every other distinct label deletes at~least one block that remains present in~the fixed label; grouping all other copies by~the first retained block they delete yields at~most $m_1$ groups, each omitting an~entire retained block of~length at~least $g$ (in~the common-coordinate case, $g_*\ge h$ for every profile field $h\le g_*$).

We~next enumerate all \emph{profiles} without ever evaluating an~irrational power of~$k$.
A~profile specifies integers $k,a,b$, an~ordered list of~pairs $(q_i,w_i)$ (prime powers $q_i\ge 2$ checked by~trial division, $w_i\ge 0$), an~extra scale field $h\in[\ell^8,g_*]$ in~the common-coordinate case (where we~set $g=h$ for that profile), and a~\emph{binary program prefix} $e_0$ of~length at~most~$\ell$.
Include all integer tuples meeting $m_1\le k\le N$ (with $kh\le an$ or~$kH\le aN$), $1\le a\le k$, $b\ge\ell^6$, and $B=bJ\le N$ (or~$B\le n$).
Because
\[ \sum_{q\ge 2,\;w\ge 0}\left(4096\,q(1+w)\right)^{-2}<\frac{1}{2}, \]
summing $J^{-2}$ over all finite sequences of~pairs $(q_i,w_i)$ gives a~geometric series bounded by~$2$, so~at~most $2N^2$ sequences have $J\le N$.
Including $k,a,b$ (and $h$) yields at~most $2N^6$ base profiles, and attaching all $2^{\ell+1}-1<4N$ binary program prefixes of~length at~most $\ell$ yields at~most $8N^7$ profiles in~total.
Because $s\le\ell$ whenever $J\le N$, every profile (including $N,n_0,g,m_1$ and its program prefix) encodes into $O(\ell^2)$ bits, which is~eventually below $n_0$.

For each profile, define the finite class $\mathcal{Q}$ of~signs on~$\bits^{n_0}$ of~the form
\begin{equation}
\label{eq:base-class-Q}
Y(x)\,f_0\left(\sum_j z_j(x)\bmod M\right)\prod_{i=1}^s f_i\left(S_i(x)\bmod q_i\right),\qquad M=N^2,
\end{equation}
using a~single list of~at~most $k+m_1$ binary affine views in~at~most $a+1$ groups with direct $g$-dimensional kernel subspaces in~each group, where $Y$ is~an~overall sign times a~product of~signs on~individual views, each $z_j\colon\bits^{n_0}\to\{0,\ldots,M-1\}$ depends on~one view, $f_0\colon\Z/M\Z\to\{-1,1\}$ is~arbitrary, and $f_i,S_i$ are as~in~\eqref{eq:joint-test}.
Specifying each view by~a~row-space basis (absorbing offsets into tables) together with group assignments and linear-independence certificates allows checking syntax and evaluating any member on~all $2^{n_0}$ rows in~time $2^{O(N)}$.
The class $\mathcal{Q}$ is~finite, sign-symmetric, and contains constants.

We~now explain how the fixed clocked interpreter of~\Cref{lem:short-test} checks whether a~candidate real approximation of~weight at~most $2^b$ from $\mathcal{Q}$ passes the real fourth-moment and clause-rejection tests for a~given profile, when the profile's program prefix $e_0$ is~interpreted as~code with a~self-delimiting data suffix encoding $(N,n_0,g,m_1,\text{profile})$.
Invoke~\Cref{lem:short-test} on~address length~$n_0$ with $v$ the largest even integer at~most $n_0-\lceil\log n_0\rceil^2$, $A_{n_0}=v-6$, $s_0=\lceil\log n_0\rceil^4$, $h_0=\lfloor g/4\rfloor$, long-input length $M_0=2^{A_{n_0}-h_0}$, and interpreter clock $R_*=2^{A_{n_0}-\lfloor s_0/2\rfloor}$.
On~a~candidate real function $P\colon\bits^{n_0}\to\R$, define the two real tests
\[ B_4(P)=\E_{y\sim U_{n_0}}\left[(1-P(y)^2)^2\right],\qquad J_{\mathrm{cl}}(P)=\frac{1}{8}\E_{\mathrm{clauses}}\left[\prod_{t=1}^3(1+u_t P_t)\right], \]
where $u_t\in\{-1,1\}$ is~the sign falsifying literal~$t$ and $P_t$ is~either $P$ at~the queried proof address or~the actual sign of~a~supplied data bit (repeating a~literal for width below~$3$).
For any Boolean sign table~$U$, $J_{\mathrm{cl}}(U)$ equals its clause rejection probability.
By~the pointwise bound $||P|-1|^4\le(1-P^2)^2$, rounding $P$ to~its nearest sign changes $P$ by~at~most $B_4(P)^{1/4}$ in~$L_4$.
By~telescoping, H{\"o}lder's inequality, and the polynomial marginal bound $\poly(n_0)2^{-n_0}$ of~\Cref{lem:short-test}(2), $|J_{\mathrm{cl}}(P)-J_{\mathrm{cl}}(U)|\le\poly(n_0)\|P-U\|_4$ whenever $\|P-U\|_4\le 1$.
Together with the inverse-polynomial soundness gap $n_0^{-C_1}$ of~\Cref{lem:short-test}(1), there exist fixed inverse-polynomial cutoffs and an~absolute integer $C_0\ge 1$ (independent of~all profiles and codes) such that whenever $\mathcal{A}_e(x)=0$ every $P$ fails the cutoffs, while whenever $\mathcal{A}_e(x)=1$ every $P$ within $L_4$ distance $2n_0^{-C_0}$ of~a~perfect proof sign passes.
Furthermore, if~a~sum $\sum_j c_j Q'_j$ ($Q'_j\in\mathcal{Q}$, $\sum_j|c_j|\le 2^b$) approximates a~sign table~$F$ within $n_0^{-C_0}$ in~$L_4$, absorbing coefficient signs into~$\mathcal{Q}$, padding to~weight $2^b$ with~$0$, and independently sampling $2^D$ terms with $D=2b+s_0$ produces a~guess $P=2^{b-D}\sum_{\nu=1}^{2^D} Q^{(\nu)}$ whose deviation at~each input exceeds $n_0^{-C_0}$ with probability at~most $2\exp(-2^{s_0}n_0^{-2C_0}/2)$ by~\Cref{lem:hoeffding}; a~union bound over $2^{n_0}$ inputs guarantees a~passing guess within $2n_0^{-C_0}$ in~$L_\infty$ (hence in~$L_4$).

Fix now any real $\gamma>\log 10$ (replacing $\gamma$ by~$\min(\gamma,3.99)$ if~needed so~$\gamma<4$) and consider the specific fixed program $e_\gamma$ implementing the verifier below using~\Cref{thm:table-sum} at~this fixed slack~$\gamma$.
For all sufficiently large~$N$, the binary prefix of~$e_\gamma$ has length at~most $\ell$ and therefore appears as~a~profile field.
We~check that on~any profile satisfying~\eqref{eq:fixed-scale-cond} or~\eqref{eq:common-coord-cond} at~this~$\gamma$, the program $e_\gamma$ evaluates $B_4(P)$ and $J_{\mathrm{cl}}(P)$ exactly within time $o(R_*)$.
Expanding $B_4(P)$ and $J_{\mathrm{cl}}(P)$ reduces both quantities (up~to~external rational weights across the $2^{O(\ell^2)}$ test alternatives) to~scalar sums over $r$-bit rows ($r=n_0$ for $B_4$, $r=v$ for $J_{\mathrm{cl}}$) and tuples of~at~most $j\le 4$ guessed objects $Q^{(\nu_1)},\ldots,Q^{(\nu_j)}$ evaluated at~affine addresses (possibly multiplied by~supplied signs of~\Cref{lem:short-test}(2)).

Fix one outer tuple of~$j\le 4$ guess indices and one test alternative.
Set $K=4(k+m_1)\le 8k$ and $L_0=\lfloor g/(128a)\rfloor$.
We~build one binary basis of~$\F_2^r$ for all internal summands of~this tuple as~follows.
For each of~the $j$ objects, let $D\colon\F_2^r\to\F_2^{n_0}$ be~the linear part of~its affine address:
\begin{itemize}
\item if~$\rk(D)\le n_0-\lceil g/2\rceil$, then $\dim(\ker(D))\ge r-\rk(D)\ge g/4\ge h_0$ eventually (since $n_0-r=O(\log^2 n_0)=o(g)$), so~we~treat all factors of~that object as~one combined view of~the address in~its own group;
\item otherwise, intersect each of~the object's $g$-dimensional kernel subspaces with $\operatorname{im}(D)$, leaving dimension at~least $\lfloor g/2\rfloor\ge h_0$, and lift via a~fixed linear right inverse of~$D$ on~$\operatorname{im}(D)$ (preserving directness within each of~the object's $a+1$ groups, and keeping separate groups across different objects).
\end{itemize}
Each supplied bit of~\Cref{lem:short-test}(2) either ignores at~least $h_0$ row bits or~has rank at~most~$1$, adding at~most one group with one view.
Altogether there are at~most $K$ views in~at~most $4(a+1)$ groups with kernel dimension at~least $h_0\ge g/8$.
By~\Cref{lem:joint-basis} (since $4(a+1)\le 8a$), we~compute in~polynomial time $L_0=\lfloor g/(128a)\rfloor$ jointly independent basis vectors inside every kernel.
Because $KL_0\le 8k\cdot g/(128a)\le N/16$ and $n_0\ge 3N/4$, we~can complete these $KL_0$ vectors to~a~full basis of~$\F_2^r$ containing $s_0=\lceil\log n_0\rceil^4$ spare coordinates and $r-KL_0-s_0$ outer fixed coordinates.

Next, prepare the modular lifts outside the table summation.
Set $R_0=128b$ and, for each $i\in[s]$ with $q_i=p_i^{e_i}$, define
\[ R_i=4096\,q_i(1+w_i)R_{i-1},\qquad r_i=5R_{i-1},\qquad K_i=6q_i R_{i-1},\qquad v_i=\left\lfloor\frac{K_i}{p_i-1}\right\rfloor,\qquad M'_i=p_i^{r_i+v_i}, \]
so~$R_s=128B$.
Apply~\Cref{lem:integer-lift} to~each sign table $f_i$ of~each guess to~obtain an~integer polynomial $F_i$ of~degree less than~$K_i$ with coefficients in~$[0,M'_i-1]$ satisfying $F_i(z)\equiv p_i^{v_i}f_i(z\bmod q_i)\pmod{M'_i}$ and $\log M'_i\le 11q_i R_{i-1}$.
For each guess, define the hybrid products
\[ P_i=\left(\prod_{l=1}^i F_l(S_l)\right)\left(\prod_{l=i+1}^s f_l(S_l\bmod q_l)\right)\qquad (0\le i\le s). \]
Since $|S_l|\le 2^{w_l}$ and $\log K_l+11q_l R_{l-1}+K_l w_l\le R_l-R_{l-1}$, induction gives $|P_i|\le 2^{R_i}$ and $P_i\equiv p_i^{v_i}P_{i-1}\pmod{p_i^{r_i+v_i}}$ at~every input.

Loop over all $2^{r-KL_0-s_0}$ settings of~the outer fixed coordinates in~the chosen basis.
For each of~the $j$ guesses in~the tuple, let $t_\nu=\sum_l z_l(x)\in[0,2N^3]$ be~its integer local sum (each guess has at~most $k+m_1\le 2N$ views and $M=N^2$), and encode all $j$ integer sums into one polynomial-sized exponent
\[ e=\sum_{\nu=1}^j t_\nu(2N^3+1)^{\nu-1}. \]
Because $e$ is~a~sum of~contributions on~individual views, we~can isolate each possible target tuple $e_*=(t_1^*,\ldots,t_j^*)$ separately (a~polynomial repetition count).
For a~fixed target $e_*$, attach the constant multiplier $\prod_{\nu=1}^j f_{0,\nu}(t_\nu^*\bmod M)$ to~the first factor, and for every exponent~$e$ let $U_i(e)$ be~the sum over the $4D$ outer tuple bits and $s_0$ spare bits (at~fixed words and outer coordinates) of~the product of~the $j$ values of~$P_i$, their local signs~$Y$, the supplied signs, and the target multiplier.
Because $4D+s_0+1<R_0$ eventually, we~have for every $i\in[s]$ and $j\in[4]$
\begin{equation}
\label{eq:centered-rec}
|U_{i-1}(e)|\le 2^{4D+s_0+jR_{i-1}}<\frac{p_i^{r_i}}{2},\qquad
U_i(e)\equiv p_i^{jv_i}U_{i-1}(e)\pmod{p_i^{r_i+jv_i}}.
\end{equation}
Thus once $U_s(e)$ is~known, repeated centered reduction modulo $p_i^{r_i+jv_i}$ and exact division by~$p_i^{jv_i}$ recovers $U_{s-1}(e),\ldots,U_0(e)$ uniquely.
To~compute all $U_s(e)$ at~once, set $X=2^{4D+s_0+4R_s+4}$ (so~$|U_s(e)|<X/2$) and compute the single integer
\[ \sum_e U_s(e) X^e \]
for all $2^{KL_0}$ word settings simultaneously.
Expanding each $F_i(S_i)$ in~$P_s$ as~ordered choices of~powers below $K_i$ and $w_i$-bit summand indices uses at~most $\sum_{i=1}^s K_i(1+w_i)\le 2R_s$ bits per guess; including the $4D$ tuple bits and $s_0$ spare bits fits inside $b'=2^{12}B$ bits with canonical zero padding.
Regrouping every expanded product onto the $K$ views (placing $X$ raised to~each view's contribution to~$e$ inside that view's factor, and placing coefficients on~the first factor) gives $K$ integer factor tables of~polynomial bit length, each completely omitting its own $L_0$-bit word for every inner index.
Under~\eqref{eq:fixed-scale-cond} or~\eqref{eq:common-coord-cond} (with $g\ge H/(8d)$ in~the fixed-scale case and $g=h$ in~the common-coordinate case), since $K\le 8k$ and $\gamma<4$,
\[ 2^{160}K^\gamma b'\le 2^{184}k^\gamma B\le \frac{g}{256a}\le L_0 \]
for all large~$N$.
Therefore~\Cref{thm:table-sum} evaluates $\sum_e U_s(e)X^e$ across all $2^{KL_0}$ word settings in~time $2^{KL_0}\poly_\gamma(N)$.
Extracting all coefficients $U_s(e)$ by~centered base-$X$ reduction, running~\eqref{eq:centered-rec} down to~$U_0(e_*)$, and summing over targets, word settings, and outer fixings takes total time $2^{r-s_0}\poly_\gamma(N)$ per test alternative.

Checking the remaining interpreter costs, a~guess of~$2^D$ members of~$\mathcal{Q}$ has total description length and reading time at~most $2^{n_0-g+D+O(B)}\poly(N)=o(M_0)$ (since $B=o(g)$, $D=O(b)$, and $s_0=o(b)$ uniformly), preparing maps, certificates, and lifts takes $2^{D+O(B)}\poly_\gamma(N)$, and the field and supplied-table costs of~\Cref{lem:short-test}(3) are $2^{3v/4}\poly(N)+2^{v-h_0}\poly(N)$.
Hence the total running time of~$e_\gamma$ on~the interpreter is
\[ 2^{n_0-s_0+O_\gamma(\log^2 N)}+2^{3v/4}\poly(N)+2^{v-h_0}\poly(N)+2^{n_0-g+D+O(B)}\poly_\gamma(N)=o(R_*) \]
for all sufficiently large~$N$ at~the fixed~$\gamma$ (with addresses fitting in~$2n_0$ bits because $KL_0\le N/16$).

We~now execute the uniform $\ENP$ construction across \emph{all} profiles (including arbitrary program prefixes~$e_0$ of~length at~most~$\ell$).
For each profile, let $e$ be~the complete code formed by~prefix~$e_0$ together with its self-delimiting profile data suffix, and run the bounded interpreter predicate $D_e(x,w)$ of~\Cref{lem:short-test} with fixed timeout~$R_*$.
Whenever $e$ is~sound (in~particular for $e=e_\gamma$ on~any profile meeting~\eqref{eq:fixed-scale-cond} or~\eqref{eq:common-coord-cond}), $V_e(x)=1$ implies $\mathcal{A}_e(x)=1$.
Hence $V_e(0)=0$: otherwise some $w$ satisfies $D_e(0,w)=1$, forcing $V_e(0)=1\implies \mathcal{A}_e(0)=1\implies V_e(1)=1\implies\cdots\implies V_e(w)=1\implies\mathcal{A}_e(w)=1$, contradicting $D_e(0,w)=0$.
Thus taking $x_*=y_*-1$ where $y_*$ is~the least string with $V_e(y_*)=1$ (or~$x_*=J_0$ if~none exists) satisfies $\mathcal{A}_e(x_*)=1$ and $V_e(x_*)=0$.
Find $y_*$ (if~any) via padded $\cc{NP}$ prefix search on~$D_e$, take $x_*$, search via padded $\cc{NP}$ prefix queries for the lexicographically first perfect proof of~$\mathcal{A}_e(x_*)$, and let $F\colon\bits^{n_0}\to\{-1,1\}$ be~its sign table (defaulting to~the constant sign~$1$ on~any invalid predecessor or~missing proof).
For $e=e_\gamma$ on~a~valid profile, no~real sum of~weight at~most $2^b$ from~$\mathcal{Q}$ approximates $F$ within $n_0^{-C_0}$ in~$L_4$ (else random sampling would give a~passing guess, contradicting $V_e(x_*)=0$).

Apply~\Cref{lem:signed-witness} to~$F$ with $\eta=N^{-(C_0+1)}<n_0^{-C_0}$ and $W=2^b$, enforcing the explicit step bound $64(2^b+1)^2/\kappa^2$ and defaulting to~constant signs if~any check fails.
For a~valid profile with $e=e_\gamma$, this produces rational tables $U,Q,\psi$ satisfying~\eqref{eq:witness-props} with $\rho=\kappa^4/1024=\Theta(N^{-16(C_0+1)})$.
Set $R=\lceil b/\rho\rceil=O(N^{1+16(C_0+1)})$ and $c=\lfloor b/4\rfloor$.
Because there are at~most $8N^7$ profiles, the total number of~copies across all profiles is~$O(N^{8+16(C_0+1)})$, which is~eventually exceeded by~$\binom{m_1}{d}$ (since $\epsilon d>12+16(C_0+1)$) and by~$\binom{2A\ell}{A\ell}\ge 2^{A\ell}$ (since $A>12+16(C_0+1)$).
Assign distinct disjoint labels in~lexicographic order to~every copy of~every profile.

For each profile, apply XOR translations $z_1,\ldots,z_R\in\bits^{n_0}$ to~the $n_0$ selected bits of~its $R$ copies, writing $F_i,U_i,Q_i,\psi_i$ for the translated tables.
Under independent uniform translations, the arguments of~all $R$ copies are independent and uniform at~every input, so~\eqref{eq:witness-props} gives
\begin{equation}
\label{eq:translation-bound}
\E\left[\prod_{i=1}^R |U_i|\right]+2^{-\lfloor c/3\rfloor}\sum_{i=1}^R\E\left[|\psi_i|\prod_{j<i} Q_j\right]
\le (1-\rho)^R+R\,2^{-\lfloor c/3\rfloor}
\end{equation}
in~expectation.
Choose $z_1,\ldots,z_R$ deterministically one by~one by~minimizing the conditional expectation of~the left-hand side of~\eqref{eq:translation-bound} (replacing unchosen factors by~their individual means, using common denominators of~$2^{O(N)}$ bits), defaulting to~constant signs on~the profile's copies if~\eqref{eq:translation-bound} is~not met.
Define the final sign function to~be~the product $\prod F_i$ over \emph{all} translated copies across \emph{all} profiles (taking~$L_N(x)=1$ where the sign is~$-1$).
Because every profile uses only bounded interpreter execution, bounded $\cc{NP}$ searches, bounded optimization steps, and explicit rational checks with $2^{O(N)}$ bit lengths, the entire machine runs in~time $2^{O(N)}$ with one tagged $\cc{NP}$ oracle, with no~correctness check required on~arbitrary program prefixes~$e_0$.

Finally, we~prove the correlation bound $2^{-b/20}$ for any fixed $\gamma>\log 10$ and any admissible test $Z$ of~the form~\eqref{eq:joint-test}.
First note that for any base test $Z'$ of~the form~\eqref{eq:joint-test} on~the views of~$\mathcal{Q}$, the signed witness $\psi$ satisfies $|\E[\psi Z']|\le 4\cdot 2^{-b}$: for every complex number $|z|\le 1$, $\cos(\pi/M)z$ lies in~the convex hull of~the $M$-th roots of~unity ($M=N^2$), so~each local factor $Z_j$ scales to~an~expectation of~root-of-unity tables whose product depends only on~the sum of~exponents modulo~$M$; expressing real and imaginary parts as~expectations of~sign tables $f_0$ reduces to~\eqref{eq:base-class-Q} at~a~total scale factor of~at~most $2\cos(\pi/M)^{-2N}\le 4$ eventually.

Now select the unique profile matching the test parameters together with the fixed program prefix~$e_\gamma$, and expand \emph{only} that profile's copies via the telescoping identity
\[ \prod_{i=1}^R F_i=\prod_{i=1}^R U_i+\alpha\sum_{i=1}^R \psi_i\left(\prod_{j<i} U_j\right)\left(\prod_{j>i} F_j\right). \]
The first term contributes at~most $\E\left[\prod_{i=1}^R|U_i|\right]$ to~the absolute correlation because $|Z|\le 1$ and every other profile's factor is~a~sign.
In~summand~$i$, condition on~all input bits outside copy~$i$'s selected $n_0$ coordinates, leaving copy~$i$'s translated input uniform on~$\bits^{n_0}$.
In~the fixed-scale case, intersecting each $H$-dimensional kernel space of~$Z$ with the retained $n_0$ coordinates loses at~most $dg\le H/4$ dimensions, leaving dimension at~least $g$ while preserving directness; in~the common-coordinate case, all $h$-dimensional kernel spaces lie inside the first $l$ coordinates and remain completely intact.
Group all remaining factors outside copy~$i$ (namely $U_j$ for $j<i$, $F_j$ for $j>i$, and every translated copy from every other profile, including failed profiles and other program prefixes) into $m_1$ products $V_1,\ldots,V_{m_1}$ according to~the first retained block of~copy~$i$ that each label deletes (taking $1$ for empty groups).
Thus $V_1,\ldots,V_{m_1}$ depend on~$m_1$ extra views whose kernels contain disjoint $g$-dimensional blocks, adding just one extra group of~views and matching~$\mathcal{Q}$.

Set $V=\prod_{t=1}^{m_1} V_t$.
Since $|F_j|=1$ and $|U_j|^{4/3}\le Q_j$, we~have $|V|^{4/3}\le\prod_{j<i} Q_j$, so~large values satisfy
\begin{equation}
\label{eq:large-V}
|V|\cdot[|V|>2^c]\le 2^{-c/3}\prod_{j<i} Q_j.
\end{equation}
To~handle the bounded part without losing a~factor exponential in~$m_1$, define $\widetilde{V}$ to~be~$0$ whenever some $V_t=0$, and otherwise
\[ \widetilde{V}=2^c\left(\prod_{t=1}^{m_1}\sgn(V_t)\right)2^{-\left|\sum_{t=1}^{m_1}\log|V_t|-c\right|}. \]
Then $\widetilde{V}=V$ whenever $|V|\le 2^c$, and $|V-\widetilde{V}|\le |V|\cdot[|V|>2^c]$ everywhere.
We~claim that $\widetilde{V}/2^c$ is~a~pointwise limit of~complex linear combinations of~products of~magnitude-at-most-$1$ functions on~the $m_1$ extra views, of~total absolute coefficient weight at~most~$1$.
Indeed, for any integer $D_0\ge 1$, set $\lambda=2^{-1/D_0}$ and $h_t=\lfloor D_0\log|V_t|\rfloor$ at~nonzero entries.
For every integer $z\in\Z$, expanding the absolutely convergent geometric series on~the unit circle gives the Poisson-kernel identity
\[ \lambda^{|z|}=\int_0^1 e^{2\pi\mathrm{i} zt}\frac{1-\lambda^2}{|1-\lambda e^{2\pi\mathrm{i} t}|^2}\,dt, \]
where the Poisson density is~nonnegative with total integral~$1$.
Setting $z=\sum_{t=1}^{m_1} h_t-D_0 c$ splits each character $e^{2\pi\mathrm{i} zt}$ into a~constant phase times one unit-magnitude phase per view~$V_t$ (multiplying by~$\sgn(V_t)$ and taking~$0$ where $V_t=0$).
Approximating the integral by~finite Riemann averages of~weight~$1$ and letting $D_0\to\infty$ proves the claim.

Applying the complex-factor correlation bound $|\E[\psi Z']|\le 4\cdot 2^{-b}$ to~each product in~this representation on~the slice gives $|\E[\psi_i\widetilde{V}Z]|\le 4\cdot 2^{c-b}$.
Averaging over the fixed bits, combining with~\eqref{eq:translation-bound} and~\eqref{eq:large-V}, and using $0<\alpha\le 1$ yields
\[ \left|\E\left[\left(\prod F_i\right)Z\right]\right| \le (1-\rho)^R+R\,2^{-\lfloor c/3\rfloor}+4R\,2^{c-b} \le 2^{-b/20} \]
for all sufficiently large~$N$, because $\rho R\ge b$, $c=\lfloor b/4\rfloor$, $\log R=O(\ell)$, and $b\ge\ell^6$.
\end{proof}

\section{Adaptive Coordinate Sampling and Finite-Field Trace Decay}
\label{sec:sampling-trace}

\Cref{thm:common-coord} requires every chosen kernel subspace to~be~supported inside the first $l$ coordinates.
In~this section we~remove that restriction by~reading adaptive batches of~input bits that deterministically select a~common coordinate region~$C$ and a~finite-field trace reserve~$U$ while leaving all unread bits conditionally uniform.
This produces our master correlation theorem on~a~single total language in~$\ENP$, together with a~companion variation for support blowup $\Delta(N)$.

\begin{theorem}[Master correlation bound with simultaneous trace decay]
\label{thm:master-correlation}
There exist an~absolute integer $A\ge 1$ and one total language $L\in\ENP$ with the following two properties simultaneously at~every sufficiently large~$N$ (with $\ell=\lceil\log N\rceil$ and $m=2A\ell$):
\begin{enumerate}[label=(\arabic*)]
\item \emph{Joint modular sums across all scales and slacks.}
For every fixed $\gamma>\log 10$ (length threshold depending on~$\gamma$), all nonuniform tests $Z$ of~the form~\eqref{eq:joint-test} on~$\bits^N$, and all integers satisfying
\begin{equation}
\label{eq:master-params}
\begin{gathered}
m\le k\le N,\qquad 1\le a\le k,\qquad 1\le H\le \frac{N}{32m},\\
s,w_i\ge 0,\qquad b\ge\ell^6,\qquad a k^\gamma b J\le 2^{-220}H,
\end{gathered}
\end{equation}
we~have
\begin{equation}
\label{eq:master-bound}
\left|\E_{x\sim U_N}\left[(-1)^{L_N(x)}Z(x)\right]\right|\le 2^{-b/24},
\end{equation}
provided each chosen direct kernel subspace within its group satisfies one of~the following two conditions:
\begin{itemize}
\item it~is~a~coordinate subspace of~dimension~$H$;
\item it~has a~basis of~Hamming weights $d_i$ with $\sum_i d_i\le N/\ell$ and $\sum_i (7/8)^{d_i}\ge 3H/4$ (supports may overlap and dimension may differ from~$H$).
\end{itemize}
Moreover, in~any group of~$t$ views with $tH\le N/32$, one may additionally include arbitrary binary affine views of~rank at~most $7N/8$ without specifying kernel subspaces for those views (counting them inside~$t$).

\item \emph{Exponential decay at~few players with a~binary polynomial.}
For all integers $1\le r\le\ell$, $\ell^4\le H'\le N$, and $0\le d_0\le\ell$, every binary polynomial $P\colon\bits^N\to\bits$ of~degree at~most~$d_0$, and any $r$ binary affine views each missing at~least $H'$ coordinate positions (possibly overlapping) with bounded complex functions $Z_j\colon\bits^N\to\C$ ($|Z_j|\le 1$) depending on~the respective views,
\begin{equation}
\label{eq:trace-bound}
\left|\E_{x\sim U_N}\left[(-1)^{L_N(x)+P(x)}\prod_{j=1}^r Z_j(x)\right]\right|
\le 2^{-2^{-16}H'/2^{\max(r,d_0)}}.
\end{equation}
\end{enumerate}
Furthermore, for any fixed polynomial-time computable integer function $1\le\Delta(N)\le N/\ell^4$ (eventually), there is~one total language $L^{(\Delta)}\in\ENP$ satisfying~\eqref{eq:master-params}--\eqref{eq:master-bound} with $H\le N/(32m\Delta)$, with the first support option generalized to~dimension~$H$ supported on~at~most $\Delta H$ coordinates, and with $7/8$ replaced by~$p_*=1-1/(8\Delta)$ in~the second option.
\end{theorem}

\subsection{A~Finite-Field Trace with Many Small Differences}

We~first establish the finite-field trace correlation estimate underlying~\eqref{eq:trace-bound}.

\begin{lemma}[Finite-field trace differencing]
\label{lem:trace-differences}
Let $z\ge 12$ and $3\le K\le z/4$ be~integers, identify $\F_2^z$ with $\F_{2^z}$ in~a~fixed polynomial basis, and define $G\colon\F_{2^z}\to\{-1,1\}$ by
\[ G(u)=(-1)^{\Tr\left(u^{2^K-1}\right)}. \]
Let $1\le r\le K-2$ and $0\le d_0\le K-2$ be~integers, set $j=\max(r,d_0)$, let $P\colon\F_2^z\to\bits$ be~a~binary polynomial of~degree at~most~$d_0$, and let $Z_1,\ldots,Z_r\colon\F_2^z\to\C$ satisfy $|Z_i(u)|\le 1$ and be~invariant under respective subspaces $V_i\subseteq\F_2^z$ of~dimension at~least~$h$.
Then
\begin{equation}
\label{eq:trace-cs}
\left|\E_{u\in\F_{2^z}}\left[G(u)\,(-1)^{P(u)}\prod_{i=1}^r Z_i(u)\right]\right|^{2^j}
\le 2^{j-h}+2^{K-z/2}.
\end{equation}
\end{lemma}

\begin{proof}
We~first prove that for any linearly independent vectors $v_1,\ldots,v_j\in\F_{2^z}$ over~$\F_2$ (with $1\le j\le K-2$),
\begin{equation}
\label{eq:trace-diff-weil}
\left|\E_{u\in\F_{2^z}}\left[\prod_{I\subseteq[j]} G\left(u+\sum_{i\in I} v_i\right)\right]\right|\le 2^{K-z/2}.
\end{equation}
Consider the field polynomial $Q(u)=\sum_{I\subseteq[j]}\left(u+\sum_{i\in I}v_i\right)^{2^K-1}$.
Write each power as~the product $\prod_{t=0}^{K-1}\left(u+\sum_{i\in I}v_i\right)^{2^t}$ of~$K$ Frobenius factors.
Expanding over all choices from the $K$ factors, any term that omits some $v_i$ cancels in~characteristic~$2$ by~pairing subsets $I$ differing at~$i$; thus only terms using every $v_1,\ldots,v_j$ at~least once survive.
For a~term to~have an~odd exponent of~$u$, the factor $t=0$ must contribute~$u$.
The largest possible odd exponent of~$u$ is~therefore
\[ e=2^K-2^{j+1}+1>2^{K-1}, \]
attained uniquely by~selecting $v_1,\ldots,v_j$ once each across the factors $t=1,\ldots,j$ and selecting~$u$ at~$t=0$ and at~$t=j+1,\ldots,K-1$.
Because the determinant in~characteristic~$2$ has an~unsigned expansion, the coefficient of~$u^e$ in~$Q(u)$ is
\[ \det\left(v_i^{2^t}\right)_{1\le i,t\le j}. \]
This matrix is~the entrywise square of~$\left(v_i^{2^{t-1}}\right)_{1\le i,t\le j}$, which is~nonsingular: any nontrivial linear dependence $\sum_{t=0}^{j-1} c_t v_i^{2^t}=0$ would produce a~nonzero linearized polynomial of~degree at~most $2^{j-1}$ vanishing on~all $2^j$ elements of~$\operatorname{span}_{\F_2}(v_1,\ldots,v_j)$, a~contradiction.
Inside $\Tr(Q(u))$, repeatedly replacing every even-power term $a u^{2b}$ by~$a^{1/2}u^b$ (using $\Tr(w^2)=\Tr(w)$) produces a~polynomial of~odd degree strictly below $2^{K-1}$ from all even-degree terms of~$Q$, leaving an~odd-degree polynomial $f(u)$ of~exact degree $e=2^K-2^{j+1}+1<2^K$.
Applying~\Cref{thm:weil} yields $|\E_u[(-1)^{\Tr(f(u))}]|\le(e-1)2^{-z/2}\le 2^{K-z/2}$, proving~\eqref{eq:trace-diff-weil}.

To~deduce~\eqref{eq:trace-cs}, pad the list $Z_1,\ldots,Z_r$ with $j-r$ constant-$1$ factors having full kernel $V_i=\F_2^z$ (so~every $\dim(V_i)\ge h$).
Repeatedly eliminate $Z_1,\ldots,Z_j$ by~averaging over uniform shifts in~$V_i$ and applying Cauchy--Schwarz: at~step~$1$, writing $F=G(-1)^P\prod_{t>1} Z_t$ and using $Z_1$-invariance under~$V_1$,
\[ \left|\E_u[Z_1(u)F(u)]\right|^2 =\left|\E_u\left[Z_1(u)\E_{v\in V_1}[F(u+v)]\right]\right|^2 \le \E_{u,v_1\in V_1}\left[F(u)\overline{F(u+v_1)}\right], \]
because the difference of~two independent uniform elements of~$V_1$ is~uniform in~$V_1$.
After $j$ squaring steps, every factor $Z_i$ is~eliminated and we~obtain
\[ \left|\E_u\left[G(u)(-1)^{P(u)}\prod_{i=1}^r Z_i(u)\right]\right|^{2^j} \le \E_{v_1\in V_1,\ldots,v_j\in V_j}\left[\E_u\left[\prod_{I\subseteq[j]} G\left(u+\sum_{i\in I}v_i\right)(-1)^{P\left(u+\sum_{i\in I}v_i\right)}\right]\right]. \]
Since $\deg(P)\le d_0\le j$, the $j$-th finite difference $\sum_{I\subseteq[j]}P\left(u+\sum_{i\in I}v_i\right)\bmod 2$ is~independent of~$u$ (each difference reduces degree by~at~least~$1$), contributing only a~constant sign depending on~$(v_1,\ldots,v_j)$.
Bounding the inner expectation by~$1$ whenever $(v_1,\ldots,v_j)$ are linearly dependent over~$\F_2$---which happens with probability at~most $\sum_{i=1}^j 2^{i-1-h}\le 2^{j-h}$ by~sequential exposure---and by~\eqref{eq:trace-diff-weil} whenever they are linearly independent establishes~\eqref{eq:trace-cs}.
\end{proof}

\subsection{Adaptive Batch Coordinate Sampler and Deterministic Moment Tables}

We~now construct the deterministic adaptive coordinate sampler that chooses the common region~$C$ and (when $\Delta=1$) the trace reserve~$U$ from the input bits themselves.

\begin{lemma}[Adaptive coordinate sampler]
\label{lem:adaptive-sampler}
Fix an~absolute integer $A\ge 1$, set $m=2A\ell$, and fix a~polynomial-time computable integer function $1\le\Delta(N)\le N/\ell^4$ (eventually).
Set $p_*=1-1/(8\Delta)$ and $g_*=\lfloor N/(32m\Delta)\rfloor$.
Set $z=\lfloor N/128\rfloor$ if~we~include the trace reserve (used when $\Delta\equiv 1$), and $z=0$ otherwise.
There is~a~uniform $2^{O(N)}$-time deterministic procedure that adaptively reads batches of~input bits of~$x\in\bits^N$ and outputs a~partition of~the remaining $n+z$ unread positions into disjoint sorted subsets $(C,U,B_0)$ of~sizes $(l,z,mg_*)$, with $n=l+mg_*\ge 7N/8$ and $l/N\ge p_*$ (in~particular, $l\ge 115N/128$ when $\Delta\equiv 1$ and $z=\lfloor N/128\rfloor$), such that:
\begin{enumerate}[label=(\arabic*)]
\item Conditioned on~the complete reading history, the partition $(C,U,B_0)$ is~fixed and all $n+z$ unread bits of~$x$ are independent and uniform.
\item For every fixed $1\le H\le g_*$ with $H\ge\ell^4$ and every subspace $W\subseteq\F_2^N$ that either has dimension~$H$ supported on~at~most $\Delta H$ coordinates, or~has a~basis of~Hamming weights $d_i$ satisfying $\sum_i d_i\le N/\ell$ and $\sum_i p_*^{d_i}\ge 3H/4$, letting $V_C\subseteq\F_2^N$ be~the subspace of~vectors supported on~$C$,
\begin{equation}
\label{eq:sampler-C-tail}
\Pr_{x\sim U_N}\left[\dim(W\cap V_C)<\frac{H}{2}\right]\le 2^{-H/128}
\end{equation}
for all sufficiently large~$N$.
\item When $z=\lfloor N/128\rfloor$ ($\Delta\equiv 1$), for every fixed set $D\subseteq[N]$ of~size $|D|=H'\ge\ell^4$,
\begin{equation}
\label{eq:sampler-U-tail}
\Pr_{x\sim U_N}\left[|D\cap U|<\frac{H'}{1024}\right]\le 2^{-H'/8192}
\end{equation}
for all sufficiently large~$N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $r_0=\ell^2$ and $r_i=2^i r_0$ up~to~the largest integer~$t$ with $r_t\le N/(32\Delta)$ (so~$r_t>N/(64\Delta)$ and $t\le\ell$).
First read $r_0$ fixed bits of~$x$.
For each stage $i=1,\ldots,t$, use the $r_{i-1}$ bits just read as~an~index into a~deterministic table (depending only on~$N$, $i$, and the current set of~unread positions) specifying $r_i=2r_{i-1}$ unread positions, and read those positions in~increasing order.
After stage~$t$, the number of~unread positions is~$n+z=N-\sum_{i=0}^t r_i\ge N-N/(16\Delta)$, so~$n\ge N-N/(16\Delta)-z\ge 7N/8$ and $l=n-mg_*\ge N(1-1/(16\Delta)-1/(32\Delta)-z/N)$.
When $z=0$, $l/N\ge 1-3/(32\Delta)>p_*$; when $\Delta\equiv 1$ and $z=\lfloor N/128\rfloor$, $l\ge N-N/16-N/32-N/128=115N/128>7N/8=p_* N$.
Use the final $r_t$ read bits as~an~index into a~final table selecting the partition $(C,U,B_0)$ of~the $n+z$ unread positions.
By~induction on~the stages, conditioned on~all previously read bits, the unread positions are fixed and their bits remain independent and uniform; in~particular, at~the moment each batch is~used as~a~table index, its $r_{i-1}$ bits are uniform given the preceding history.
This proves~(1).

To~construct the deterministic tables, set $\lambda_0=17/16$ and assemble a~catalogue of~$2^{O(N)}$ tests $\psi$ scored by~$G_\psi=\lambda_0^{-\psi}$:
\begin{itemize}
\item For each $1\le H\le g_*$ and every subset $D_0\subseteq[N]$ of~size at~most $\Delta H$, include the $C$-test $\psi(C)=H-|D_0\setminus C|$ (note that any $H$-dimensional $W$ supported on~$D_0$ obeys $\dim(W\cap V_C)\ge\psi(C)$ because deleting each coordinate outside~$C$ lowers dimension by~at~most~$1$).
\item For each $1\le H\le g_*$ and every binary basis of~weights $d_i$ satisfying $\sum_i d_i\le N/\ell$ and $\sum_i p_*^{d_i}\ge 3H/4$ (encoded by~listing at~most $N/\ell$ coordinate indices with delimiters, using $O(N)$ bits), include the $C$-test $\psi(C)=\dim(W\cap V_C)$ for its span~$W$.
\item When $z=\lfloor N/128\rfloor$, for every $D\subseteq[N]$, include the $U$-test $\psi(U)=|D\cap U|$.
\end{itemize}
For any set $S\subseteq[N]$ of~currently available positions and any test~$\psi$, let $F_\psi(S)$ be~the expectation of~$G_\psi$ over a~uniformly random choice of~$C$ (size~$l$) or~$U$ (size~$z$) inside~$S$.
For a~uniformly random deletion $B\subseteq S$ of~size~$d$, $\E_B[F_\psi(S\setminus B)]=F_\psi(S)$.
Moreover, for any two deletions $B,B'\subseteq S$ of~size~$d$, pairing $S\setminus B$ with $S\setminus B'$ by~a~bijection fixing all common positions pairs subsets differing by~at~most $d$ single-element exchanges; each exchange changes $\psi$ by~at~most~$1$ (for dimension, comparing both sets to~their intersection), so
\[ 0\le \frac{F_\psi(S\setminus B)}{F_\psi(S)}\le \lambda_0^d. \]
The same comparison gives $F_\psi(S_0)\le\lambda_0^{r_0}F_\psi([N])$ after the initial fixed batch.
At~every intermediate stage with $r=r_{i-1}$ index bits, $d=2r$.
At~the final choice with $r=r_t>N/(64\Delta)$, two partitions differ by~at~most $z+mg_*\le 5N/128<\frac{5}{2}r_t$ exchanges on~$C$ (when $\Delta\equiv 1$, or~$mg_*\le N/(32\Delta)<2r_t$ when $z=0$) and at~most $z<r_t$ exchanges on~$U$.
Since $\lambda_0^{10}=(17/16)^{10}<2$, every normalized score or~expected score ratio at~a~stage with $r$ index bits is~at~most $\lambda_0^{5r/2}<2^{r/4}$.

Consider $M=2^r$ independent uniform candidate entries for a~table at~a~given stage and available set~$S$.
For each test~$\psi$, let $X_j$ be~the normalized ratio minus~$1$ at~entry~$j$; then $\E[X_j]=0$ and $|X_j|\le 2^{r/4}$.
In~the expansion of~$\E\left[\left(\frac{N}{M}\sum_{j=1}^M X_j\right)^{2N}\right]$, every $2N$-tuple containing a~singleton index has zero expectation by~independence, so~every surviving tuple uses at~most $N$ distinct indices from~$[M]$; there are at~most $M^N N^{2N}$ such tuples (choose a~padded list of~$N$ indices and assign each of~the $2N$ positions to~a~slot).
Hence
\[ \E\left[\left(\frac{N}{M}\sum_{j=1}^M X_j\right)^{2N}\right] \le \left(\frac{N}{M}\right)^{2N} M^N N^{2N} 2^{rN/2} =N^{4N} 2^{-rN/2}. \]
Because $r\ge\ell^2$, summing this bound over all $2^{O(N)}$ tests gives strictly less than~$1$ for all sufficiently large~$N$.
Choosing the $M$ table entries sequentially by~conditional expectation (computing rational moments up~to~order $2N$ via binomial convolution in~singly exponential time and $2^{O(N)}$ bits, breaking ties deterministically) produces a~table whose mean normalized value is~at~most $1+1/N$ simultaneously for every test.
By~iterated conditional expectation across the $t+1$ adaptive stages, the actual output satisfies
\begin{equation}
\label{eq:sampler-moment}
\E[G_\psi]\le \left(1+\frac{1}{N}\right)^{t+1}\lambda_0^{\ell^2}F_\psi([N])
\end{equation}
for every test~$\psi$ simultaneously.

We~now bound $F_\psi([N])$ by~comparing a~uniform subset of~size $l$ (or~$z$) with an~independent Bernoulli subset $C'\subseteq[N]$ of~inclusion probability $p=l/N\ge p_*$ (or~$U'$ of~probability $z/N\ge 1/256$).
Because $l$ is~a~mode of~$\operatorname{Bin}(N,l/N)$ (and $z$ of~$\operatorname{Bin}(N,z/N)$), conditioning on~exact size costs at~most a~factor $N+1$.
For the first $C$-test ($|D_0|\le\Delta H$),
\[ \E\left[\lambda_0^{-(H-|D_0\setminus C'|)}\right] =\lambda_0^{-H}\left(1+(\lambda_0-1)(1-p)\right)^{|D_0|} \le \lambda_0^{-H}\left(1+\frac{1}{128\Delta}\right)^{\Delta H} \le \lambda_0^{-H}\exp\left(\frac{H}{128}\right). \]
For the second $C$-test (basis of~weights $d_1,\ldots,d_h$ forming an~$h\times N$ binary matrix~$M_W$ of~rank~$h$), we~have $\dim(W\cap V_{C'})=h-\rk\left(M_W|_{[N]\setminus C'}\right)$, where each column of~$M_W$ is~selected for $[N]\setminus C'$ independently with probability $1-p$.
We~claim that replacing each column $v$ of~$M_W$ one by~one with $|v|$ standard unit columns (one for each nonzero entry of~$v$), each selected independently with probability $1-p$, cannot decrease $\E\left[\lambda_0^{\rk}\right]$.
Indeed, conditioning on~all other columns, if~$v$ lies in~the span of~the other selected columns, then selecting $v$ does not increase the rank (whereas selecting new unit columns can only maintain or~increase it); if~$v$ lies outside that span, then at~least one unit vector in~$\supp(v)$ also lies outside that span and raises the rank by~$1$ with probability $1-p$ on~its own.
After replacing all columns, row~$i$ contributes to~the rank deficit if~and only if~all $d_i$ unit columns on~row~$i$ remain unselected, which occurs independently across rows with probability~$p^{d_i}$.
Therefore, using $1-\lambda_0^{-1}=1/17$ and $\sum_{i=1}^h p^{d_i}\ge \sum_{i=1}^h p_*^{d_i}\ge 3H/4$,
\[ \E\left[\lambda_0^{-\dim(W\cap V_{C'})}\right] \le \prod_{i=1}^h\left(1-(1-\lambda_0^{-1})p^{d_i}\right) \le \exp\left(-\frac{3H}{68}\right). \]
Applying Markov's inequality to~\eqref{eq:sampler-moment} with $F_\psi([N])\le(N+1)\E[G_\psi(C')]$, using $1/17\le\ln\lambda_0\le 1/16$, $t\le\ell$, and $\ell^2=o(H)$, gives
\[ \Pr\left[\psi(C)<\frac{H}{2}\right] \le (N+1)\left(1+\frac{1}{N}\right)^{t+1}\lambda_0^{\ell^2+H/2}\max\left\{\lambda_0^{-H}\exp\left(\frac{H}{128}\right),\;\exp\left(-\frac{3H}{68}\right)\right\} \le 2^{-H/128} \]
for all large~$N$, because $\max(-1/34+1/128,\;1/32-3/68)<-1/100<-\frac{\ln 2}{128}$.
This proves~\eqref{eq:sampler-C-tail}.

Similarly, for a~$U$-test with $|D|=H'\ge\ell^4$ when $z=\lfloor N/128\rfloor$, independent selection at~probability $z/N\ge 1/256$ gives
\[ F_\psi([N])\le (N+1)\left(1-(1-\lambda_0^{-1})\frac{z}{N}\right)^{H'}\le (N+1)\exp\left(-\frac{H'}{4352}\right). \]
By~\eqref{eq:sampler-moment} and Markov's inequality (since $\frac{H'}{1024}\ln\lambda_0-\frac{H'}{4352}\le\left(\frac{1}{16384}-\frac{1}{4352}\right)H'<-\frac{\ln 2}{8192}H'$), we~obtain~\eqref{eq:sampler-U-tail}.
\end{proof}

\subsection{Combining the Adaptive Sampler with the Finite-Field Trace}

We~now combine~\Cref{thm:common-coord}, \Cref{lem:trace-differences}, and~\Cref{lem:adaptive-sampler} to~construct the single language~$L\in\ENP$ (and the $\Delta$-family~$L^{(\Delta)}$).

\begin{proof}[Proof of~\Cref{thm:master-correlation}]
Let $A\ge 1$ be~the absolute integer of~\Cref{thm:common-coord}.
For the main language~$L$ ($\Delta\equiv 1$, $z=\lfloor N/128\rfloor$), on~input $x\in\bits^N$, run the adaptive sampler of~\Cref{lem:adaptive-sampler} to~obtain the sorted partition $(C,U,B_0)$ of~the $n+z$ unread positions.
On~the $n$-bit string $y\in\bits^n$ formed by~concatenating the bits of~$x$ on~$C$ followed by~those on~$B_0$, evaluate the common-coordinate sign $F_{N,n,g_*}(y)\in\{-1,1\}$ of~\Cref{thm:common-coord}.
On~the $z$-bit string $u\in\bits^z$ formed by~the bits of~$x$ on~$U$, compute the trace sign $G(u)=(-1)^{\Tr(u^{2^K-1})}$ with $K=\ell+2$, using the lexicographically first monic irreducible polynomial of~degree~$z$ over~$\F_2$ (found by~enumeration and trial division in~$2^{O(N)}$ time).
Define $(-1)^{L_N(x)}=F_{N,n,g_*}(y)\cdot G(u)$ (using constant defaults for small or~invalid lengths).
The entire computation runs in~time $2^{O(N)}$ with one tagged $\cc{NP}$ oracle, so~$L\in\ENP$.
For the general-$\Delta$ language $L^{(\Delta)}$, run the identical construction with $z=0$ and omit the trace multiplier~$G$.

We~first verify property~(1) (and the $\Delta$-variation).
Fix $\gamma>\log 10$ and an~admissible test~$Z$ satisfying~\eqref{eq:master-params}.
Condition on~the complete reading history and on~the bits of~$x$ in~$U$ (when present); this fixes $G(u)$ to~a~constant sign and leaves the $n$ bits $y$ on~$(C,B_0)$ independent and uniform by~\Cref{lem:adaptive-sampler}(1).
First consider all views equipped with certified subspaces under the two support options.
By~\eqref{eq:sampler-C-tail} and a~union bound over the at~most $k\le N$ views, except on~reading histories of~total probability at~most $N2^{-H/128}\le 2^{-b}$ (since $H\ge 2^{220}k^\gamma b\gg b+\ell$), every certified kernel subspace $W$ satisfies $\dim(W\cap V_C)\ge h=\lfloor H/2\rfloor$.
Fix any such good history.
Intersecting each certified subspace with $V_C$ and keeping an~$h$-dimensional subspace preserves directness within every group and supports every kept subspace inside the first $l$ coordinates of~$y$.
When the main language ($\Delta\equiv 1$) includes additional views of~rank at~most $7N/8$ in~a~group of~$t$ views with $tH\le N/32$, recall from~\Cref{lem:adaptive-sampler} that $|C|\ge 115N/128$.
Each such view therefore has kernel dimension at~least $|C|-7N/8\ge 3N/128$ inside~$V_C$.
Because all $t$ views in~the group need total dimension at~most $th\le tH/2\le N/64<3N/128$, after fixing the $h$-dimensional subspaces on~$C$ for the certified views in~the group we~greedily choose $h$-dimensional subspaces inside $V_C$ for the low-rank views so~that the entire group forms a~direct sum---without adding any extra tests to~the sampler.
Absorbing the fixed bits of~the history and~$U$ into affine offsets of~each view leaves $Z$ in~the exact form~\eqref{eq:joint-test} on~$\bits^n$.
Checking~\eqref{eq:common-coord-cond}: from~\eqref{eq:master-params} we~have $h=\lfloor H/2\rfloor\ge \ell^8$ eventually (as~$k\ge 2A\ell$, $\gamma>\log 10$, $b\ge\ell^6$), $h\le g_*$, $m\le k\le n$ (since $k=o(N)$), and $ak^\gamma bJ\le 2^{-220}H\le 2^{-210}h$.
By~\Cref{thm:common-coord}, every good history contributes conditional absolute correlation at~most $2^{-b/20}$.
Adding the bad-history probability at~most $2^{-b}$ yields total absolute correlation at~most $2^{-b/20}+2^{-b}\le 2^{-b/24}$ for all sufficiently large~$N$, proving~\eqref{eq:master-bound}.

We~now verify property~(2) on~the same language~$L$.
Fix $1\le r\le\ell$, $\ell^4\le H'\le N$, $0\le d_0\le\ell$, a~degree-$d_0$ binary polynomial $P$, and $r$ binary affine views each missing a~set $D_i\subseteq[N]$ of~$H'$ coordinate positions.
Condition on~the opposite variables: fix the reading history and all bits of~$x$ on~$(C,B_0)$.
This fixes $F_{N,n,g_*}(y)$ to~a~constant sign and leaves the $z$ bits $u$ on~$U$ independent and uniform.
By~\eqref{eq:sampler-U-tail} and a~union bound over $i\in[r]$, except on~histories of~total probability at~most $r2^{-H'/8192}$, every view~$i$ satisfies $|D_i\cap U|\ge h'=\lfloor H'/1024\rfloor$, so~its restricted factor $Z_i(u)$ is~invariant under a~coordinate subspace $V_i\subseteq\F_2^z$ of~dimension at~least~$h'$, while the restricted polynomial $P$ still has degree at~most~$d_0$.
Set $j=\max(r,d_0)\le\ell=K-2$.
Applying~\Cref{lem:trace-differences} on~every good history bounds the conditional absolute correlation by
\[ \left(2^{j-h'}+2^{K-z/2}\right)^{1/2^j}\le 2^{-H'/(2048\cdot 2^j)} \]
for all sufficiently large~$N$, since $j\le\ell$, $H'\ge\ell^4$, $H'\le N$, $K=\ell+2$, and $z=\lfloor N/128\rfloor$.
Adding the bad-history probability $r2^{-H'/8192}$ yields at~most $2^{-2^{-16}H'/2^j}$ uniformly across the entire range of~$H'$ and~$j$: setting $x=H'/2^j>0$, we~have $x\ge H'/(2N)\ge\ell^4/(2N)$, so~the gap $2^{-2^{-16}x}-2^{-x/2048}=\Omega(\min(1,x)\,2^{-2^{-16}x})$ exceeds $r2^{-H'/8192}$ for all sufficiently large~$N$.
This proves~\eqref{eq:trace-bound}.
\end{proof}

\section{Transfers to~Communication, Branching Programs, and Symmetric Gates}
\label{sec:transfers}

In~this section we~deduce all communication, branching-program, and symmetric-gate lower bounds from~\Cref{thm:master-correlation} and~\Cref{thm:joint-fixed-scale}.
We~first lift modular sign bounds to~simultaneous modular equations and adaptive protocol trees.

\begin{lemma}[Simultaneous equations and adaptive protocols]
\label{lem:joint-equations-protocol}
Let $F\colon\bits^N\to\{-1,1\}$ satisfy $|\E_{x\sim U_N}[F(x)Z(x)]|\le 2^{-b/24}$ (respectively $2^{-b/20}$) for every test $Z$ of~the form~\eqref{eq:joint-test} in~an~admissible family of~lists and parameters with common $b\ge\ell^6$ (and $s\le\ell$).
\begin{enumerate}[label=(\arabic*)]
\item Let $I\colon\bits^N\to\bits$ be~the indicator that a~finite system of~congruences holds modulo each prime power $q_1,\ldots,q_s$, such that for each $i\in[s]$ every $\Z/q_i\Z$-linear combination of~the differences of~the left- and right-hand sides modulo~$q_i$ agrees modulo~$q_i$ with a~sum $S_i$ of~at~most $2^{w_i}$ products on~the same admissible list of~views.
Then
\[ \left|\E_{x\sim U_N}\left[F(x)\,I(x)\prod_j Z_j(x)\right]\right|\le 2^{s-b/24} \qquad\text{(respectively }2^{s-b/20}\text{)}. \]
\item Let $\Pi$ be~a~randomized binary protocol (with input-independent coins and output determined by~the transcript) of~worst-case bit cost at~most $\lfloor b/200\rfloor$ such that, for every coin setting and every reachable terminal path $\tau$, the path indicator $1_\tau(x)$ equals a~product of~local view conditions and a~joint equation indicator $I_\tau(x)$ as~in~(1) (with view lists and parameters permitted to~vary across paths and coins while sharing~$b$).
Then, for all sufficiently large~$N$,
\[ \left|\E_{\Pi}\E_{x\sim U_N}\left[F(x)\,(-1)^{\Pi(x)}\right]\right|\le 2^{-b/32}. \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), for each $i\in[s]$, average the additive character $\exp(2\pi\mathrm{i}\,D_i(x)/q_i)$ over uniformly random $\Z/q_i\Z$-linear combinations $D_i$ of~the congruence differences modulo~$q_i$.
By~the geometric series identity, the average over the coefficients for modulus~$q_i$ equals~$1$ if~all congruences modulo~$q_i$ hold and~$0$ otherwise, so~multiplying across $i\in[s]$ yields~$I(x)$.
For each modulus~$q_i$, write $\exp(2\pi\mathrm{i}\,S_i(x)/q_i)=\cos(2\pi S_i(x)/q_i)+\mathrm{i}\sin(2\pi S_i(x)/q_i)$, and express the real and imaginary parts as~expectations of~$\{-1,1\}$-valued sign tables $f_i$ on~$\Z/q_i\Z$, contributing a~total coefficient weight of~at~most~$2$ per modulus.
Expanding the product over $i\in[s]$ and applying the correlation bound to~each resulting test of~the form~\eqref{eq:joint-test} gives at~most $2^s\cdot 2^{-b/24}$ (respectively $2^{s-b/20}$).

For~(2), fix the random coins to~obtain a~deterministic binary protocol tree of~depth at~most $\lfloor b/200\rfloor$, which has at~most $2^{\lfloor b/200\rfloor}$ reachable leaves.
Writing $(-1)^{\Pi(x)}=\sum_\tau (-1)^{\mathrm{out}(\tau)}1_\tau(x)$ and applying~(1) to~each leaf indicator $1_\tau$ bounds the deterministic correlation by~$2^{b/200+\ell-b/24}\le 2^{-b/32}$ eventually (since $\ell=o(b)$ and $1/24-1/200=11/300>1/32$).
Averaging over the input-independent coins preserves the bound by~the triangle inequality.
\end{proof}

We~now instantiate~\Cref{thm:master-correlation} and~\Cref{lem:joint-equations-protocol} on~the single language $L\in\ENP$ for NOF protocols, arbitrary low-rank affine views, oblivious branching programs, and symmetric gates.

\begin{theorem}[NOF and low-rank affine views on~one language; formal version of~\Cref{thm:headline-informal}]
\label{thm:nof-main}
Let $A\ge 1$ and $L\in\ENP$ be~the absolute integer and single total language of~\Cref{thm:master-correlation}.
For every fixed real $\gamma>\log 10$, at~all sufficiently large~$N$ (threshold depending on~$\gamma$), and for every integer~$k$ satisfying
\begin{equation}
\label{eq:nof-k-range}
2A\ell\le k\le \left(\frac{2^{-232}N}{\ell^6}\right)^{1/(1+\gamma)},
\end{equation}
set $H=\lfloor N/(32k)\rfloor$ and $b=\lfloor 2^{-230}N/k^{1+\gamma}\rfloor$.
Then every randomized protocol $\Pi$ (with input-independent coins and transcript-determined output) of~worst-case bit cost at~most $\lfloor b/200\rfloor$ satisfies
\[ \left|\E_\Pi\E_{x\sim U_N}\left[(-1)^{L_N(x)+\Pi(x)}\right]\right|\le 2^{-b/32} \]
in~each of~the following two models:
\begin{enumerate}[label=(\arabic*)]
\item $k$-player NOF protocols on~any partition of~$[N]$ into at~most $k$ blocks of~size at~least $H$ each (in~particular, every balanced partition into at~most $k$ blocks);
\item adaptive local-view protocols using at~most $k$ arbitrary binary affine views of~rank at~most $7N/8$ along each reachable terminal path (where the list of~views may vary across paths and coins).
\end{enumerate}
In~particular, worst-case bit cost at~most $2^{-242}N/k^{1+\gamma}$ implies absolute uniform correlation at~most $2^{-2^{-242}N/k^{1+\gamma}}$, ruling out pointwise error at~most~$1/3$.
This covers $k=\lfloor N^\delta\rfloor$ simultaneously for every fixed real $0<\delta<1/\log 20=0.231378\ldots$.
\end{theorem}

\begin{proof}
Under~\eqref{eq:nof-k-range}, for all sufficiently large~$N$ we~have $2^{-230}N/k^{1+\gamma}\ge 4\ell^6$, hence $b\ge\ell^6$; furthermore $H=\lfloor N/(32k)\rfloor\ge N/(64k)$, so~$k^\gamma b\le 2^{-230}N/k\le 2^{-220}H$, and $kH\le N/32$.
Thus~\eqref{eq:master-params} holds with $a=1$ and $J=1$ ($s=0$).
For any deterministic local-view protocol tree on~a~list of~at~most $k$ views per path, the indicator $1_\tau(x)$ of~each terminal path~$\tau$ is~the product of~the query-answer indicators along the path; grouping all messages sent by~the same view along~$\tau$ writes $1_\tau(x)$ as~a~product of~at~most $k$ Boolean functions of~individual views on~the path.
In~(1), the hidden blocks of~size at~least $H$ are disjoint coordinate subspaces forming a~direct sum in~$a=1$ group.
In~(2), every view has rank at~most $7N/8$ and the single group has $t\le k$ views with $tH\le N/32$, meeting the low-rank option of~\Cref{thm:master-correlation}(1).
Applying~\Cref{lem:joint-equations-protocol}(2) yields correlation at~most $2^{-b/32}$.
Since $b\ge 2^{-231}N/k^{1+\gamma}$ eventually, we~have $\lfloor b/200\rfloor\ge 2^{-242}N/k^{1+\gamma}$ and $b/32\ge 2^{-242}N/k^{1+\gamma}$.
Pointwise error at~most~$1/3$ would give correlation at~least~$1/3>2^{-b/32}$.
Finally, for any fixed $0<\delta<1/\log 20=1/(1+\log 10)$, choosing $\gamma>\log 10$ with $\delta(1+\gamma)<1$ ensures that $k=\lfloor N^\delta\rfloor$ lies inside~\eqref{eq:nof-k-range} for all sufficiently large~$N$.
\end{proof}

\begin{theorem}[Oblivious branching programs and symmetric gates; formal version of~\Cref{thm:intro-oblivious}]
\label{thm:bp-sym}
Let $A\ge 1$ and $L\in\ENP$ be~the absolute integer and single total language of~\Cref{thm:master-correlation}, and for any fixed $\gamma>\log 10$ and $k$ in~\eqref{eq:nof-k-range}, set $b=\lfloor 2^{-230}N/k^{1+\gamma}\rfloor$.
Then for all sufficiently large~$N$:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Oblivious branching programs.}
Every deterministic oblivious branching program~$P$ on~$\bits^N$ reading one prescribed bit or~binary parity per layer, of~length $T\le k\lfloor 7N/8\rfloor$ and width~$W$ satisfying
\[ k\lceil\log W\rceil+1\le \frac{b}{200}, \]
satisfies $\left|\E_{x\sim U_N}\left[(-1)^{L_N(x)+P(x)}\right]\right|\le 2^{-b/32}$.
In~particular, for every fixed $0<\delta<1/\log 40=0.187901\ldots$ and every constant $c>0$, no~deterministic oblivious branching program of~width at~most $N^c$ and length at~most $\lfloor N^\delta\rfloor\lfloor 7N/8\rfloor$ correlates with $L_N$ better than $2^{-\Omega(N^{1-(1+\gamma)\delta})}$.
\item \emph{Symmetric gates $\SYM\circ\FUN_{k-1}$.}
Every circuit $C(x)=g\left(\sum_{j=1}^S h_j(x)\right)$, where $g\colon\{0,\ldots,S\}\to\bits$ is~arbitrary and each $h_j\colon\bits^N\to\bits$ depends on~at~most $k-1$ input variables, satisfies
\[ \left|\E_{x\sim U_N}\left[(-1)^{L_N(x)+C(x)}\right]\right|\le 2^{-b/32} \]
whenever $\log(S+1)\le b/64$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), partition the $T\le k\lfloor 7N/8\rfloor$ layers of~$P$ into $r\le k$ consecutive segments of~at~most $\lfloor 7N/8\rfloor$ layers each.
Let view~$v_e$ ($e\in[r]$) reveal the ordered binary parities queried in~segment~$e$; then $\rk(v_e)\le 7N/8$.
Encode the state set at~each segment boundary injectively using $\lceil\log W\rceil$ bits.
Simulate $P$ by~a~deterministic local-view protocol tree on~$v_1,\ldots,v_r$: for $e=1,\ldots,r-1$, view~$v_e$ announces the $\lceil\log W\rceil$-bit code of~the ending state reached from the previously announced state through segment~$e$, and finally view~$v_r$ announces the $1$-bit acceptance answer (using constant~$0$ on~unreachable transcripts).
The protocol has worst-case bit cost $(r-1)\lceil\log W\rceil+1\le k\lceil\log W\rceil+1\le\lfloor b/200\rfloor$ and uses at~most $k$ views of~rank at~most $7N/8$, so~\Cref{thm:nof-main}(2) gives correlation at~most $2^{-b/32}$.
For polynomial width $W\le N^c$ and $k=\lfloor N^\delta\rfloor$ with $0<\delta<1/\log 40=1/(2+\log 10)$, choosing $\gamma>\log 10$ with $\delta(2+\gamma)<1$ makes $k\lceil\log W\rceil+1=O(N^\delta\log N)\le b/200$ eventually.

For~(2), fix a~balanced partition of~$[N]$ into $k$ blocks $B_1,\ldots,B_k$ of~size at~least $\lfloor N/k\rfloor\ge\lfloor N/(32k)\rfloor=H$ each.
Because each $h_j$ depends on~at~most $k-1$ variables, it~misses at~least one entire block $B_{i(j)}$ and therefore factors through player~$i(j)$'s view.
Expand the sign $G(y)=(-1)^{g(y)}$ on~the cyclic group $\Z/(S+1)\Z$ via discrete Fourier analysis:
\[ G(y)=\sum_{\xi=0}^S \widehat{G}(\xi)\,e^{2\pi\mathrm{i}\,\xi y/(S+1)},\qquad \widehat{G}(\xi)=\frac{1}{S+1}\sum_{y=0}^S G(y)\,e^{-2\pi\mathrm{i}\,\xi y/(S+1)}. \]
By~Parseval's identity, $\sum_{\xi=0}^S |\widehat{G}(\xi)|^2=\frac{1}{S+1}\sum_{y=0}^S |G(y)|^2=1$, so~Cauchy--Schwarz yields $\sum_{\xi=0}^S |\widehat{G}(\xi)|\le\sqrt{S+1}$.
For each frequency $\xi\in\{0,\ldots,S\}$, grouping the phases by~assigned player writes
\[ e^{2\pi\mathrm{i}\,\xi\left(\sum_{j=1}^S h_j(x)\right)/(S+1)} =\prod_{i=1}^k \left(\prod_{j:\,i(j)=i} e^{2\pi\mathrm{i}\,\xi h_j(x)/(S+1)}\right), \]
a~product of~$k$ complex functions of~magnitude~$1$ on~the $k$ NOF views.
Applying~\Cref{thm:master-correlation}(1) with $a=1$ and $J=1$ to~each frequency~$\xi$ bounds the total correlation by~$\sqrt{S+1}\,2^{-b/24}\le 2^{b/128-b/24}=2^{-13b/384}\le 2^{-b/32}$ whenever $\log(S+1)\le b/64$.
\end{proof}

Next, we~record the separate-language theorem for \emph{unrestricted} binary affine views of~rank up~to~$N-\lfloor N/(32k)\rfloor$, where kernel subspaces have no~support restriction.

\begin{theorem}[Unrestricted high-rank binary affine views]
\label{thm:unrestricted-views}
For every fixed rational $0<\delta<1/\log 40=0.187901\ldots$, setting $k=\lfloor N^\delta\rfloor$ and $H=\lfloor N/(32k)\rfloor$, there exist a~constant $c_\delta>0$ and a~total language $L^{(\delta)}\in\ENP$ such that for every fixed $\gamma>\log 10$ with $\delta(2+\gamma)<1$ and all sufficiently large~$N$, setting $b=\lfloor c_\delta H/k^{1+\gamma}\rfloor=\Theta(N/k^{2+\gamma})$, every randomized adaptive protocol (with input-independent coins) of~worst-case bit cost at~most $\lfloor b/200\rfloor$ using at~most $k$ arbitrary binary affine views of~rank at~most $N-H$ per path (with views permitted to~vary across paths and coins) has absolute uniform correlation at~most $2^{-b/32}$ with~$L^{(\delta)}_N$.
\end{theorem}

\begin{proof}
Choose a~rational $\epsilon$ with $0<\epsilon<\min(\delta,1-\delta)$ and invoke~\Cref{thm:joint-fixed-scale} with this~$\epsilon$ and $H(N)=\lfloor N/(32\lfloor N^\delta\rfloor)\rfloor$, obtaining a~constant $c_\delta=c_\epsilon>0$ and a~language $L^{(\delta)}\in\ENP$.
Because $k=\lfloor N^\delta\rfloor\ge\lfloor N^\epsilon\rfloor$ and $\delta(2+\gamma)<1$, we~have $b=\lfloor c_\delta H/k^{1+\gamma}\rfloor=\Theta(N^{1-(2+\gamma)\delta})\ge\ell^6$ eventually.
Setting $a=k$ and $J=1$ places each of~the at~most $k$ views of~rank at~most $N-H$ in~its own group with an~arbitrary $H$-dimensional kernel subspace, meeting~\eqref{eq:fixed-scale-cond}.
Applying~\Cref{lem:joint-equations-protocol}(2) gives correlation at~most $2^{-b/32}$.
\end{proof}

Finally, we~record the few-player protocol consequence of~the simultaneous trace bound~\eqref{eq:trace-bound} on~the main language~$L$.

\begin{corollary}[Few-player protocols with polynomial selectors]
\label{cor:trace-selectors}
Let $L\in\ENP$ be~the single total language of~\Cref{thm:master-correlation}.
Let $1\le r\le\ell$, $0\le d_0\le\ell$, $\ell^4\le H'\le N$, $c_0\ge 0$, $M\ge 0$, and $\lambda_1\ge 1$ be~integers, and set $j=\max(r,d_0)$.
Consider a~computation on~$\bits^N$ that evaluates $c_0$ selector bits (each a~binary polynomial of~degree at~most~$d_0$), chooses for each selector label $\sigma\in\bits^{c_0}$ a~partition into at~most $r$ blocks of~size at~least~$H'$ (which may vary with~$\sigma$), runs a~function $g_\sigma\colon\bits^N\to\bits$ admitting an~$r$-player NOF protocol on~those views of~worst-case cost at~most~$M$ and uniform error at~most $2^{-(\lambda_1+c_0+6)}$ on~$\bits^N$, and XORs the result with an~extra degree-$d_0$ binary polynomial $P_\sigma(x)$ chosen per label.
Whenever
\[ M+\lambda_1+c_0+1\le 2^{-16}\frac{H'}{2^j}, \]
the resulting function (and any input-independent randomized mixture of~such functions) has absolute uniform correlation at~most $2^{-\lambda_1}$ with~$L_N$ for all sufficiently large~$N$.
\end{corollary}

\begin{proof}
For each selector label $\sigma\in\bits^{c_0}$, the indicator $[\text{selector}(x)=\sigma]\cdot(-1)^{P_\sigma(x)}$ expands by~Boolean character orthogonality as~a~real linear combination of~at~most $2^{c_0}$ signs $(-1)^{Q(x)}$ with $\deg(Q)\le d_0$ and total absolute coefficient sum~$1$.
Replacing each $g_\sigma$ by~its approximating protocol $\Pi_\sigma$ adds at~most $2\cdot 2^{c_0}\cdot 2^{-(\lambda_1+c_0+6)}\le 2^{-\lambda_1-1}$ to~the correlation by~a~union bound over labels.
For each label~$\sigma$, expanding $(-1)^{\Pi_\sigma}$ into its at~most $2^M$ leaf indicators (each a~product of~at~most $r$ local view indicators) and applying~\eqref{eq:trace-bound} bounds the approximant's correlation by
\[ 2^{c_0}\cdot 2^M\cdot 2^{-2^{-16}H'/2^j}\le 2^{-\lambda_1-1}. \]
Summing the two bounds gives $2^{-\lambda_1}$, and averaging over input-independent coins preserves the estimate.
\end{proof}

\section{Oracle-Free Number-on-the-Forehead Lower Bounds}
\label{sec:oracle-free-nof}

In~this section we~prove~\Cref{thm:intro-oracle-free}, removing the $\cc{NP}$ oracle from NOF lower bounds past the logarithmic barrier at~the cost of~moving from polynomial to~superpolylogarithmic player counts and from all sufficiently large lengths to~infinitely many lengths.
Throughout this section, $\log$ denotes the base-$2$ logarithm and probability norms are taken over independent uniform bits unless another distribution is~specified.
For $N\ge 4$, define
\[ K(N)=2^{(\lceil\log\log N\rceil)^2}. \]

\begin{theorem}[Oracle-free NOF correlation lower bound; formal version of~\Cref{thm:intro-oracle-free}]
\label{thm:oracle-free-nof}
There exist a~single total advice-free, oracle-free language
\[ L'\in\NTIME\left[2^{2^{O(\sqrt{\log N})}}\right] \]
and an~infinite set $I\subseteq\N$ such that for every $N\in I$, simultaneously for every integer $2\le k\le K(N)$, every partition of~$[N]$ into $k$ blocks each of~size at~least $\lfloor N/k\rfloor$, and every unrestricted Boolean $k$-player number-on-the-forehead protocol~$\Pi$ of~worst-case bit cost at~most $K(N)$,
\[ \left|\E_{x,\rho}\left[(-1)^{L'_N(x)+\Pi(x;\rho)}\right]\right|\le 2^{-K(N)}. \]
Here player~$i$ sees every coordinate outside block~$i$, local computation and nonuniformity are unrestricted, communication follows a~binary protocol tree whose next speaker is~determined by~the transcript, the output bit may be~given either by~the transcript or~by~a~designated player using its local view, and $\rho$ consists of~input-independent public and private coins.
In~particular, computing $L'_N$ with worst-case error at~most~$1/3$ requires strictly more than $K(N)$ bits of~communication at~every $N\in I$.
\end{theorem}

\begin{remark}[Verification status]
Unlike the preceding sections of~this manuscript, the proof in~this section was added before completing independent AI~audits; it~is~included here as~a~companion construction awaiting independent verification.
\end{remark}

The proof proceeds across two input lengths $N_0(p)$ and $N_1(p)$ for each integer parameter~$p$.
At~infinitely many~$p$, a~uniformly checkable family $\mathcal{W}_p$ of~accepting tables is~nonempty and \emph{every} table $w\in\mathcal{W}_p$ supplies unbiased field challenges.
On~short inputs $N_0(p)$, a~nondeterministic machine guesses $w\in\mathcal{W}_p$ together with an~entire array of~univariate check lines and explicit local $L_2$-certificates per slice; soundness holds even though a~guessed message may depend arbitrarily on~all future challenges.
Whenever the honest check-line indicators admit such local approximations, the short machine computes a~small partition-hard truth table $J_m$ exactly; otherwise, a~single hard header transfers through a~three-query locally decodable encoding to~yield a~deterministic hard function at~the long length $N_1(p)$.
Both branches are defined totally on~all inputs, with no~algorithm deciding which alternative holds.

\subsection{Unary Hierarchy, Coordinate-Plane Grid Tests, and Hard Witnesses}
\label{subsec:of-witnesses}

For sufficiently large integers~$p$, set
\begin{equation}
\label{eq:of-base-params}
t=\lfloor p^{1/32}\rfloor,\qquad H=\lfloor p/(8t)\rfloor,\qquad d=\lfloor\sqrt{p}\rfloor,\qquad s_0=\lceil p^{3/4}\rceil.
\end{equation}
On~a~binary string with designated pairwise disjoint $p$-bit chunks, call a~real function $g$ taking values in~$[-1,1]$ a~\emph{local factor} if~$g$ ignores at~least $H$ coordinates of~\emph{each} designated chunk (the omitted coordinate sets may vary with both the chunk and the factor, while all undesignated bits may be~read freely).
Let $\mathcal{P}_j$ denote the set of~products of~at~most $j$ local factors (including constant functions in~$[-1,1]$), and let $\mathcal{S}(j,W)$ denote the set of~finite real linear combinations of~elements of~$\mathcal{P}_j$ whose absolute coefficients sum to~at~most~$W$.
Restrictions fixing entire chunks preserve these definitions.
Every $[-1,1]$-valued function on~a~finite domain is~a~convex combination of~$\{-1,1\}$-valued sign tables with the same view (by~independent randomized rounding of~each entry), so~products of~local factors may be~replaced by~products of~local sign tables when taking convex hulls or~optimizing linear functionals.
Because all function spaces here are finite-dimensional, $\mathcal{S}(j,W)$ is~compact.

We~first record the coordinate-plane testing lemma for multivariate tensor-product polynomial codes used in~our grid arithmetization.

\begin{lemma}[Coordinate-plane testing of~individual-degree codes]
\label{lem:of-planes}
Let $\F_q$ be~a~finite field of~order~$q$, let $m\ge 1$ and $1\le D<q$ satisfy $mD/q\le 1/100$, and let $\mathcal{C}_m(D)$ be~the space of~evaluations on~$\F_q^m$ of~$m$-variate polynomials of~degree at~most~$D$ in~each variable.
For any table $f\colon\F_q^m\to\F_q$, let $\Delta(f)$ be~the sum, over all nonempty sets of~at~most two coordinate axes, of~the mean relative symbol distance of~a~uniformly random section parallel to~those axes from the corresponding code $\mathcal{C}_1(D)$ or~$\mathcal{C}_2(D)$.
Then the relative symbol distance of~$f$ from $\mathcal{C}_m(D)$ is~at~most $m^{O(1)}\Delta(f)$, with absolute constants.
\end{lemma}

\begin{proof}
First observe that $\mathcal{C}_m(D)$ has relative distance at~least $1-mD/q\ge 99/100$: expanding a~nonzero polynomial in~its last variable, by~induction the leading coefficient vanishes on~at~most an~$(m-1)D/q$ fraction of~prefixes, and on~each nonvanishing prefix the univariate polynomial has at~most $D$ roots.
Moreover, $\mathcal{C}_m(D)$ is~the $m$-fold tensor product of~$\mathcal{C}_1(D)$, so~a~table lies in~$\mathcal{C}_m(D)$ if~and only if~every axis-parallel line lies in~$\mathcal{C}_1(D)$ (verified by~interpolating sequentially along each axis from $D+1$ fixed coordinates).

For $m\le 2$, the bound holds trivially since the whole table is~itself a~section.
For $m\ge 3$, partition the $m$ coordinate axes into three nonempty parts whose sizes differ by~at~most~$1$.
Call a~section obtained by~fixing all coordinates in~one part a~\emph{face}; each face has dimension at~most $\lceil 2m/3\rceil\le 4m/5$.
Let $A$ be~the induction factor for the smaller dimensions, and on~each face choose a~closest codeword in~the corresponding code.
Averaging the induction bound over each of~the three face families shows that within each family the mean relative distance between~$f$ and the chosen face words is~at~most $e=A\Delta(f)$.

Say that two faces from different families \emph{conflict} if~their chosen codewords differ anywhere on~their intersection.
Whenever two faces conflict, their restrictions to~the intersection are distinct codewords of~the same tensor-product code, so~they disagree on~at~least $99/100$ of~the intersection.
Sampling a~uniform pair of~faces from two different families together with a~uniform point on~their intersection and comparing both words to~$f$ shows that the conflict probability is~at~most $2e/(99/100)$.
Discard any face that conflicts with at~least a~$0.45$ fraction of~either of~the other two families.
By~Markov's inequality, at~most $2\cdot\frac{2e/0.99}{0.45}<10e$ of~each family is~discarded.
No~two retained faces from different families can conflict: if~they did, at~least $99/100$ of~the third family would intersect their disagreement set and therefore conflict with at~least one of~the two faces, forcing one of~them to~conflict with at~least $0.495>0.45$ of~the third family and be~discarded.

If~$e\ge 1/100$, the trivial distance bound~$1\le 100e$ suffices.
Otherwise $10e<1/10<99/100$, so~within each part the retained indices determine every codeword on~that part (by~the minimum distance $99/100$), and hence their evaluation functionals span the dual of~that part's code.
Choose a~subset of~retained indices in~the first part forming a~basis of~evaluation functionals, and extend their associated face words linearly along the first part to~a~global table $g\colon\F_q^m\to\F_q$.
Every face perpendicular to~the first part is~a~linear combination of~codewords on~the remaining two parts, and every axis line inside the first part lies in~$\mathcal{C}_1(D)$ by~construction, so~$g\in\mathcal{C}_m(D)$.
On~every retained face perpendicular to~the second part, $g$ and that face's codeword are both codewords along the first part and agree on~the first-part basis indices by~pairwise compatibility, so~they coincide identically.
Consequently $g$ also agrees with every retained face word perpendicular to~the first part, because their restrictions agree on~all retained second-part indices and therefore coincide by~uniqueness along the second part.
Thus $g$ agrees with all retained face words of~the first family, giving relative distance at~most $e+10e=11e$ from~$f$.
Multiplying by~at~most $100$ per recursion step while reducing dimension by~at~least a~factor $4/5$ yields $m^{O(1)}\Delta(f)$.
\end{proof}

We~now build a~uniform family of~valid accepting tables $\mathcal{W}_p$ such that, at~infinitely many~$p$, $\mathcal{W}_p$ is~nonempty and \emph{every} member of~$\mathcal{W}_p$ is~hard in~$L_4$ against $\mathcal{S}(t,2^d)$.

\begin{lemma}[Nonempty family of~simultaneously hard accepting witnesses]
\label{lem:of-witnesses}
With $t,H,d,s_0$ as~in~\eqref{eq:of-base-params}, there exist an~integer $C\ge 1$ and a~uniform family $\mathcal{W}_p$ of~sign tables on~$p$ bits whose membership is~decidable deterministically in~time $2^{O(p)}$ given the full $2^p$-bit table such that, for infinitely many~$p$,
\[ \mathcal{W}_p\ne\varnothing \qquad\text{and}\qquad \forall w\in\mathcal{W}_p,\quad \dist_4\left(w,\mathcal{S}(t,2^d)\right)>p^{-C}. \]
\end{lemma}

\begin{proof}
We~proceed in~three steps: constructing a~unary nondeterministic hierarchy language with local XOR-translated constraints, arithmetizing those constraints on~a~coordinate-plane grid into $\mathcal{W}_p$, and ruling out $L_4$-approximations via~\Cref{thm:table-sum}.

\emph{Step~1: Unary hierarchy and local XOR-translated constraints.}
We~construct a~fixed unary language $U\subseteq 1^*$ decided by~a~nondeterministic multitape Turing machine in~time $O(2^h)$ on~$1^h$ and outside $\NTIME\left[T(h)\right]$, where
\[ T(h)=2^{h-\lfloor(\lceil\log h\rceil)^{3/2}\rfloor} \]
(setting $T(h)=1$ when the exponent is~negative), following {\v{Z}}{\'a}k's delayed diagonalization~\cite{Zak83}.
Enumerate binary-branching nondeterministic multitape machines $D_1,D_2,\ldots$ so~that every machine appears infinitely often and the description of~$D_j$ is~computable in~time $\poly(j)$.
Partition the positive integers into intervals $[u_j, 2^{2u_j}]$ with $u_1=1$ and $u_{j+1}=2^{2u_j}+1$; given~$h$, its interval index~$j$ and endpoints (capped at~$h+1$) are computable in~time $\poly(h)$.
Set the cutoff $K_{\mathrm{sim}}(m)=m T(m)$.
On~$1^h$ in~interval~$j$: if~$h<2^{2u_j}$, simulate $D_j$ on~$1^{h+1}$ for at~most $K_{\mathrm{sim}}(h+1)$ steps by~guessing a~step-by-step execution record (state, nondeterministic choice, and per-tape head position, read symbol, and written symbol), checking consecutive transitions and initial/accepting states, and verifying tape consistency by~merge-sorting accesses by~(tape, position, time) in~$O(\log(K_{\mathrm{sim}}(h+1)+1))$ passes, which takes nondeterministic time $T(h+1)\poly(h)=O(2^h)$; if~$h=2^{2u_j}$, deterministically enumerate all at~most $2^{K_{\mathrm{sim}}(u_j)}$ binary choice strings of~$D_j$ on~$1^{u_j}$ and accept if~and only if~none accepts, which takes time $2^{O(K_{\mathrm{sim}}(u_j))}=O(2^h)$ since $h=2^{2u_j}$.
Reject non-unary inputs.
If~a~binary-branching decider ran in~time $O(T(h))$, then at~a~sufficiently late occurrence~$j$ it~would agree with $U$ across the entire interval $[u_j,2^{2u_j}]$, making $U(1^{u_j})=U(1^{2^{2u_j}})$ by~the first clause while the second clause forces $U(1^{2^{2u_j}})=1-U(1^{u_j})$, a~contradiction.

For a~fixed constant $c_0\ge 1$, accepting computations of~this fixed machine on~$1^h$ fit in~$2^{h+c_0}$ steps (padding an~accepting halt by~idle steps).
Encode the computation on~$2^{h+c_0}$ rows indexed by~$z\in\bits^{h+c_0}$ using $\poly(h)$ Boolean column types per row: record the state, $O(h)$-bit tape head addresses, read/written symbols, and transition bit at~each step, and for each tape sort the records $(\text{address},\text{time},\text{read},\text{write})$ via Batcher's bitonic sorting network of~$O(h^2)$ stages.
In~Batcher's network, each compare-exchange pairs rows differing by~a~single fixed bit flip with orientation controlled by~row bits (merging oppositely sorted halves of~aligned blocks of~size $2^j$ recursively, which preserves bitonicity at~every key threshold), and the successor/predecessor of~a~row is~one of~$h+c_0$ fixed XOR shifts (flipping trailing ones or~zeros plus the adjacent bit) multiplexed by~row bits.
Expanding every local gate, compare-exchange, initial-symbol check, and sorted-tape consistency check into width-$3$ forbidden patterns yields a~$\poly(h)$-time-constructible polynomial list of~templates, each forbidding a~fixed $3$-bit pattern on~positions $(\text{type}_i, z\oplus v_i)$ ($i\in\{1,2,3\}$) with an~optional condition on~a~single bit of~$z$, such that a~Boolean labeling passing every template on~every row exists if~and only if~$1^h\in U$.

\emph{Step~2: Grid arithmetization and definition of~$\mathcal{W}_p$.}
Set $p=h+\lceil 2h^{2/3}\rceil$; this map is~strictly increasing and recognizable by~search.
Define $\mathcal{W}_p=\varnothing$ when $p$ is~not of~this form or~below a~fixed threshold.
Otherwise put
\[ u_0=\lfloor\sqrt{p}\rfloor,\qquad d_{\mathrm{g}}=\left\lfloor\frac{p-\lceil p^{2/3}\rceil}{u_0}\right\rfloor,\qquad a=d_{\mathrm{g}} u_0,\qquad v_0=u_0+8\lceil\log p\rceil,\qquad r_0=d_{\mathrm{g}} v_0. \]
Then $a=h+h^{2/3}+O(\sqrt{h})\ge h+c_0$ and $p-r_0=\Theta(p^{2/3})$.
Zero-extend all XOR masks of~the Step~1 templates from $h+c_0$ to~$a$ bits while keeping each row-bit condition on~the low $h+c_0$ bits; this duplicates the constraint system into independent copies, so~satisfiability is~unchanged and no~external input column needs to~be~pinned.

Construct $\F_q$ for $q=2^{v_0}$ uniformly by~finding the first monic irreducible binary polynomial of~degree~$v_0$ via trial division in~time $2^{O(v_0)}$, set $G=2^{u_0}$, and let $S\subseteq\F_q$ be~the $\F_2$-span of~the first $u_0$ basis vectors.
Group the $a$ row bits into $d_{\mathrm{g}}$ words of~$u_0$ bits so~that the original row space is~$S^{d_{\mathrm{g}}}\subseteq\F_q^{d_{\mathrm{g}}}$, where XOR translation becomes field addition.
Replace each Boolean column by~a~table on~$\F_q^{d_{\mathrm{g}}}$ of~individual degree at~most $G-1$.
Impose $Y(z)^2-Y(z)=0$ for every original column~$Y$, and for every forbidden pattern impose the product of~its at~most three match indicators $Y(z+c)$ or~$1-Y(z+c)$ multiplied by~the univariate interpolant of~the optional row-bit condition on~$S$ (giving individual degree at~most $4G$).
With $Z_S(T)=\prod_{\alpha\in S}(T-\alpha)$, introduce quotient tables $Q_1,\ldots,Q_{d_{\mathrm{g}}}$ of~individual degree at~most $4G$ for each equation~$P$ and require
\begin{equation}
\label{eq:of-quotient}
P(z)=\sum_{i=1}^{d_{\mathrm{g}}} Z_S(z_i)\,Q_i(z)\qquad\text{for all }z\in\F_q^{d_{\mathrm{g}}}.
\end{equation}
Vanishing on~$S^{d_{\mathrm{g}}}$ yields~\eqref{eq:of-quotient} by~successive monic division in~each variable; conversely, if~all tables have the required individual degrees and some constraint fails, the two sides of~\eqref{eq:of-quotient} differ in~a~nonzero polynomial of~individual degree at~most $5G$, which is~nonzero on~at~least $99/100$ of~$\F_q^{d_{\mathrm{g}}}$ since $5d_{\mathrm{g}} G/q\le 5\sqrt{p}/p^8\le 1/100$ eventually.

Check all equations~\eqref{eq:of-quotient} at~each $z\in\F_q^{d_{\mathrm{g}}}$ by~uniformly constructible $\poly(p)$-size Boolean circuits (using additive chains for $Z_S$ and coordinate interpolants and exponentiation $q-2$ for inversion), expanded into width-$3$ gate clauses on~data and wire types.
To~test individual degrees, for every table~$Y$ (original or~quotient) and every nonempty set of~at~most two coordinate axes, form the membership predicate in~$\mathcal{C}_1(D)$ or~$\mathcal{C}_2(D)$ ($D\in\{G-1,4G\}$) on~the $v_0 q^j$-bit section $w\mapsto Y(z+\iota w)$ ($j\in\{1,2\}$), compile it~with Dinur's polynomial-time assignment tester~\cite[Definition~2.2 and Corollary~9.3]{Dinur07}, and replace each constant-alphabet edge constraint by~a~constant number of~width-$3$ Boolean clauses over private auxiliary bits.
On~each section, every invalid table fails a~fraction of~tester clauses at~least a~constant multiple of~its relative bit distance from the code, hence $\Omega(1/v_0)$ times its relative symbol distance.
To~bound query marginals, allocate one slot per literal occurrence ($3L_{\mathrm{deg}}$ slots per family at~each~$z$, with dummy slots for input occurrences), and within each degree-test family either check a~uniform clause (probability~$1/2$) or~pick a~uniform occurrence and check equality with a~uniform occurrence of~the same auxiliary bit (probability~$1/2$, accepting on~dummies); majority rounding over occurrences preserves the $\Omega(1/v_0)$ distance-to-rejection ratio while keeping each slot's query mass at~most $O(1/L_{\mathrm{deg}})$.
Choose equation checks with probability~$1/2$ and a~uniform degree-test family with probability~$1/2$, then map the $\poly(p)$ classes and their slot indices onto the $p-r_0=\Theta(p^{2/3})$ high bits by~modular reduction, sampling uniform independent representatives among the raw high-bit prefixes at~every proof query.

This yields a~uniform distribution of~$2^{O(p^{2/3})}$ rationally weighted choices followed by~a~uniform $r_0$-bit row $z\in\bits^{r_0}$, producing width-$\le 3$ clauses (or~automatic acceptance) in~which every proof address has fixed high bits and a~translated row $z+c$, and every query position hits any single $p$-bit raw address with unconditional probability at~most $\poly(p)2^{-p}$.
On~a~YES instance ($1^h\in U$), duplicating the interpolated tables, quotients, gate wires, and perfect tester extensions across representatives passes every clause.
On~a~NO instance ($1^h\notin U$), majority rounding across representatives loses at~most a~factor~$8$; if~the rounded proof failed with probability~$\delta$, then by~\Cref{lem:of-planes} each table would lie within $\poly(p)\delta$ relative distance of~its individual-degree code, so~correcting all tables would leave all equations~\eqref{eq:of-quotient} satisfied on~a~$1-\poly(p)\delta>1/2$ fraction of~$\F_q^{d_{\mathrm{g}}}$, forcing a~valid solution to~$1^h\in U$.
Thus on~NO every raw sign table fails with probability at~least $\gamma=p^{-c_1}$ for a~fixed integer $c_1\ge 1$.
Define $\mathcal{W}_p$ to~consist of~\emph{all} $2^p$-bit sign tables passing every positive-probability clause.
Enumerating the $2^{O(p^{2/3})}$ choices, all $2^{r_0}$ rows, and checking each lookup deterministically takes $2^{O(p)}$ time.

\emph{Step~3: Simultaneous $L_4$-hardness of~all valid tables.}
For a~real table $A\colon\bits^p\to\R$, define
\[ B_0(A)=\E\left[(1-A^2)^2\right],\qquad J_0(A)=\frac{1}{8}\E_{\mathrm{tests}}\left[\prod_{i=1}^3(1+u_i A_i)\right], \]
where $u_i\in\{-1,1\}$ is~the sign falsifying literal~$i$, $A_i$ is~the queried value of~$A$ or~the sign of~a~row bit, short clauses repeat a~literal, and automatic acceptances contribute~$0$.
For any sign table~$V$, $J_0(V)$ equals its rejection probability.
If~$\|A-V\|_4\le 1$, then at~each query position the marginal bound $\poly(p)2^{-p}$ gives $\|A_i-V_i\|_3\le \poly(p)\|A-V\|_4$ and $\|A_i\|_3\le 1+\poly(p)$, so~telescoping the three factors and applying H{\"o}lder's inequality yields $|J_0(A)-J_0(V)|\le P(p)\|A-V\|_4$ for a~fixed polynomial~$P$.
Moreover, because $|a-\round(a)|^4\le (1-a^2)^2$ for every $a\in\R$ and $(1-a^2)^2=(a-v)^2(a+v)^2$ for $v\in\{-1,1\}$, Cauchy--Schwarz gives
\[ \|A-\round(A)\|_4\le B_0(A)^{1/4},\qquad B_0(A)^{1/2}\le \|A-V\|_4\left(2+\|A-V\|_4\right). \]
Fix an~integer $c_3\ge 1$ so~that $P(p)p^{-c_3/4}<\gamma/4$ eventually.
Then the test $B_0(A)<p^{-c_3}$ and $J_0(A)<\gamma/2$ rejects every real table~$A$ whenever $1^h\notin U$ (since $\round(A)$ fails with probability at~least~$\gamma$).
Conversely, fix $C\ge 1$ large enough that every table~$A$ within $L_4$-distance $2p^{-C}$ of~a~perfect table $w\in\mathcal{W}_p$ passes both inequalities for all large~$p$.

Suppose for contradiction that for all sufficiently large YES lengths~$h$, some $w\in\mathcal{W}_p$ satisfies $\dist_4(w,\mathcal{S}(t,2^d))\le p^{-C}$.
Write an~approximant $A^*\in\mathcal{S}(t,2^d)$ as~$2^d$ times a~convex combination of~products of~at~most~$t$ local sign tables or~zero.
Set $D_*=2d+s_0$, sample $2^{D_*}$ independent products from this convex combination, and let $A$ be~$2^d$ times their empirical average.
By~\Cref{lem:hoeffding} and a~union bound over all $2^p$ inputs (using $2^{s_0}p^{-2C}\gg p$), some choice of~$2^{D_*}$ explicit products satisfies $|A(x)-A^*(x)|\le p^{-C}$ pointwise and hence $\|A-w\|_4\le 2p^{-C}$.
A~nondeterministic RAM guesses these $2^{D_*}$ products along with each factor's omitted coordinate list and explicit truth table, checking formats; the total guess length is~at~most $\poly(p)2^{p-H+D_*}$.

To~evaluate $B_0(A)$ and $J_0(A)$ quickly, expand the polynomials into fixed patterns over tuples of~at~most four product indices and a~uniform row of~length $r'\in\{p,r_0\}$.
Each term multiplies at~most $k_0=4t$ local factors (padding by~ones).
Fixing the $p-r_0=o(H)$ high bits of~a~proof address removes at~most $o(H)$ omitted coordinates, translations preserve omissions, and a~row bit ignores all but one coordinate; hence every factor omits at~least $H/2$ row coordinates for large~$p$.
Separately for each tuple of~product indices, greedily choose $k_0$ pairwise disjoint words of~length $L_0=\lfloor H/(16k_0)\rfloor$ inside the omitted sets of~the $k_0$ factors (possible since $k_0 L_0\le H/16$), reserve $s_0$ additional coordinates, and loop over the remaining $r'-k_0 L_0-s_0$ outer coordinates.
Combining the tuple index and the $s_0$ reserved bits gives an~inner index length
\[ b'\le 4D_*+s_0\le 8(d+s_0)=O(p^{3/4}). \]
Since $k_0=4t=O(p^{1/32})$ and $L_0=\Theta(H/t)=\Theta(p^{15/16})$, applying~\Cref{thm:table-sum} with fixed exponent $\gamma_{\mathrm{sum}}=4>\log 10$ satisfies
\[ 2^{160}k_0^4 b'=O(p^{7/8})\le L_0 \]
for all sufficiently large~$p$, and each factor reads $0\le L_0/(8k_0)$ bits of~its own word.
Building each factor table by~direct lookup takes polynomial time per entry, so~\Cref{thm:table-sum} computes each inner-sum table in~time $2^{k_0 L_0}\poly(p)$ per outer assignment; summing over all outer assignments yields the exact integer count for each pattern.
Summing the $2^{O(p^{2/3})}$ rationally weighted counts exactly (even over a~common product denominator) takes $2^{O(p^{2/3})}$ extra time, giving total RAM time
\[ 2^{p-s_0+O(p^{2/3})}+\poly(p)2^{p-H+D_*}. \]
Simulating this RAM on~a~nondeterministic multitape machine by~guessing its execution trace and sorting memory accesses by~(address, time) incurs only a~$\poly(p)$ overhead.
Because $p-h=O(p^{2/3})$ and $H\gg s_0=\lceil p^{3/4}\rceil\gg p^{2/3}$, the resulting multitape running time is~$o(T(h))$.
Hardwiring finitely many small lengths would then decide $U\in\NTIME\left[T(h)\right]$, contradicting Step~1.
\end{proof}

\subsection{Amplification on~Independent Copies}
\label{subsec:of-amp}

Next we~amplify $L_q$-distance from $\mathcal{S}(j,W)$ into exponentially small correlation on~independent copies without requiring any algorithm to~construct a~dual witness.

\begin{lemma}[Dual-free $L_q$ amplification on~independent copies]
\label{lem:of-amp}
Let $f$ be~a~$\{-1,1\}$-valued sign table on~a~finite uniform space with a~specified family of~chunks, and suppose $\dist_q(f,\mathcal{S}(j,W))>\eta$ for reals $q>1$, $W\ge 1$, and $0<\eta<1$.
On~$R\ge 1$ independent copies, let $Q\in\mathcal{P}_j$ be~any product of~at~most $j$ local factors for the union of~the chunk families (in~fact, it~suffices that every restriction of~$Q$ fixing all copies except one belongs to~the one-copy class~$\mathcal{P}_j$).
Then, with $\alpha=(\eta/4)^{q-1}$,
\begin{equation}
\label{eq:of-amp}
\left|\E\left[Q(x_1,\ldots,x_R)\prod_{i=1}^R f(x_i)\right]\right|\le\left(1-\frac{\eta\alpha}{2}\right)^R+\frac{R}{W}.
\end{equation}
\end{lemma}

\begin{proof}
Set $q'=q/(q-1)$.
Because $\mathcal{S}(j,W)$ and the closed $L_q$-ball of~radius~$\eta$ are compact convex sets in~a~finite-dimensional space, their Minkowski sum is~compact and convex and does not contain~$f$.
By~the Hahn--Banach separation theorem in~the uniform inner product $\langle u,v\rangle=\E[u(x)v(x)]$, scaling the separating functional yields a~real function~$\psi$ with $\|\psi\|_{q'}=1$ and
\[ \langle\psi,f\rangle>\eta+W\sup_{P\in\mathcal{P}_j}|\langle\psi,P\rangle|. \]
In~particular, $\sup_{P\in\mathcal{P}_j}|\langle\psi,P\rangle|\le 1/W$ because $\langle\psi,f\rangle\le \|\psi\|_{q'}\|f\|_q=1$.
Define $U=f-\alpha\psi$.
For every real~$y$ and $q'>1$, we~have $|1-y|\le 1-y+2|y|^{q'}$ (immediate for $y\le 1$, and for $y>1$ we~have $|1-y|-(1-y)=2(y-1)<2y<2y^{q'}$).
Applying this pointwise to~$y=\alpha f(x)\psi(x)$ and taking expectations gives
\[ \|U\|_1=\E\left[|1-\alpha f\psi|\right]\le 1-\alpha\langle\psi,f\rangle+2\alpha^{q'}\|\psi\|_{q'}^{q'}\le 1-\alpha\eta+2\alpha^{q'}=1-\frac{\alpha\eta}{2}, \]
where the final equality uses $(q-1)(q'-1)=1$ so~that $2\alpha^{q'}=2\alpha(\eta/4)=\alpha\eta/2$.

Now replace the $R$ copies of~$f$ by~$U$ one by~one in~a~telescoping sum:
\[ \prod_{i=1}^R f(x_i)-\prod_{i=1}^R U(x_i)=\sum_{r=1}^R \left(\prod_{i=1}^{r-1} U(x_i)\right)\cdot\alpha\psi(x_r)\cdot\left(\prod_{i=r+1}^R f(x_i)\right). \]
In~the $r$-th summand, condition on~all coordinates outside $x_r$; the restricted function $x_r\mapsto Q(x_1,\ldots,x_R)$ belongs to~the one-copy class $\mathcal{P}_j$, so~its inner product with $\alpha\psi(x_r)$ has magnitude at~most $\alpha/W\le 1/W$, while the remaining factors have product of~$L_1$-norms at~most $\|U\|_1^{r-1}\le 1$ by~independence.
Finally, $\left|\E\left[Q\prod_{i=1}^R U(x_i)\right]\right|\le \|U\|_1^R\le (1-\eta\alpha/2)^R$ since $|Q|\le 1$.
Combining the $R$ hybrid terms and the final term proves~\eqref{eq:of-amp}.
\end{proof}

\subsection{Unbiased Field Challenges, the Target Table, and Univariate Check Lines}
\label{subsec:of-challenges}

From this point forward, for a~parameter~$p$ set
\begin{equation}
\label{eq:of-scale-params}
u=\lceil\log p\rceil,\qquad \ell_p=\lceil\log\log p\rceil,\qquad m=2^{32\ell_p^2},\qquad B=m^2,\qquad \F=\F_{2^B}.
\end{equation}
Notice that $(\log p)^c=o(m)$ and $m^c=p^{o(1)}$ for every fixed $c>0$.
Represent elements of~$\F$ by~binary coordinate vectors in~the polynomial basis of~the lexicographically first monic irreducible polynomial of~degree~$B$ over~$\F_2$, found deterministically by~trial division in~time $2^{O(B)}$ (and similarly for any smaller extension field).

\paragraph{Unbiased field-valued challenges from any valid witness.}
Fix a~good length~$p$ from~\Cref{lem:of-witnesses} and \emph{any} witness $w\in\mathcal{W}_p$.
Take $R_0=p^{4C+3}$ disjoint $p$-bit chunks per output bit and $v=BR_0 p$ bits in~total.
Define $G_w\colon\bits^v\to\F$ by~setting the sign of~its $j$-th bit ($j\in[B]$) to~the product of~$w$ across the $R_0$ chunks assigned to~bit~$j$.
Every nontrivial additive character $\chi\colon\F\to\{-1,1\}$ is~the product of~bit signs over a~nonempty subset of~$[B]$, hence a~product of~$w$ across $R$ disjoint chunks with $R_0\le R\le BR_0$.
Fixing all chunks outside that subset, applying~\Cref{lem:of-amp} with $q=4$, $\eta=p^{-C}$, and $W=2^d$, and averaging yields, for every $Q\in\mathcal{P}_t$ on~the $v$ bits and every nontrivial additive character~$\chi$ of~$\F$,
\begin{equation}
\label{eq:of-gw-bias}
\left|\E_{z\in\bits^v}\left[Q(z)\,\chi\left(G_w(z)\right)\right]\right|\le 2^{-\sqrt{p}/2}=:\beta
\end{equation}
for all sufficiently large~$p$, since $R_0\eta^4=p^3$ and $BR_0/2^d=2^{-\sqrt{p}+O(\log p)}$.

\paragraph{A~small partition-hard target table.}
Let $J_m\colon\bits^m\to\bits$ be~the lexicographically first truth table on~$m$ bits whose sign $(-1)^{J_m}$ has absolute uniform correlation at~most $2^{-\lfloor m^{1/4}\rfloor}$ with the \emph{indicator} of~every intersection of~cylinders, across every partition of~$[m]$ into at~most $\lfloor m^{1/4}\rfloor$ parts each of~size at~least $\lceil m^{2/3}\rceil$ (where a~cylinder for part~$i$ is~a~Boolean function ignoring every bit in~part~$i$); default to~the all-zero table if~no~such table exists.
The number of~partitions is~at~most $m^m$, and for each partition there are at~most $2^{\lfloor m^{1/4}\rfloor 2^{m-\lceil m^{2/3}\rceil}}$ cylinder intersections, so~the logarithm of~the number of~tests is~at~most $O(m\log m)+m^{1/4}2^{m-\lceil m^{2/3}\rceil}$.
For each fixed indicator, a~uniformly random truth table fails with probability at~most $2\exp(-2^{m-2\lfloor m^{1/4}\rfloor}/2)$ by~\Cref{lem:hoeffding} (even when many entries of~the indicator are zero), so~$J_m$ exists for all sufficiently large~$m$.
Brute-force search with counters decides $J_m(x)$ in~space $2^{O(m)}$.

\paragraph{Fixed sequence of~univariate check lines.}
From $x\in\bits^m$, uniformly construct in~time $2^{O(m)}$ a~closed quantified Boolean formula $\Phi_x$ of~size $2^{O(m)}$ expressing $J_m(x)=1$ via the standard space-to-QBF reachability reduction: with configuration length $S=2^{O(m)}$, unique accepting configuration, and idle steps, each halving introduces an~existential midpoint, a~universal half selector, and existential endpoint copies constrained to~match the selected pair, yielding $S$ recursion levels and a~$\poly(S)$-size transition circuit.
Move all quantifiers to~the front, encode the circuit gates and required output as~a~$3$-CNF matrix using innermost existential gate variables, and bound variable occurrences by~giving each literal use of~each variable its own fresh copy linked in~a~chain from the original variable via two clauses per equality (quantifying all copies existentially last).
Then every variable occurs at~most five times in~the matrix.

Arithmetize the matrix over~$\F$ using $1-\prod(1-\text{literal})$ for OR, multiplication for AND, and $1-X$ for negation; individual degrees are at~most~$5$.
Apply the multilinearization operator
\[ (\mathcal{R}_i P)(X)=(1-X_i)P|_{X_i=0}+X_i P|_{X_i=1} \]
to~every variable initially, eliminate quantifiers from inside out via the AND or~OR polynomial on~the two endpoint evaluations, and reapply $\mathcal{R}_i$ to~every remaining variable after each elimination.
Individual degrees never exceed $D=6$, the final scalar is~$J_m(x)\in\{0,1\}\subseteq\F$, and the total number of~operations $T=T(x)$ satisfies $T=2^{O(m)}$.

Reading these $T$ operations backwards defines a~fixed sequence of~univariate checks starting from scalar claim~$1$.
At~step $j\in[T]$, the \emph{true line} $P_j\in\F[X]$ is~the univariate polynomial obtained by~restricting the polynomial just before operation~$j$ to~the current point in~all other variables (hence $P_j$ depends only on~$\Phi_x$, step~$j$, and the preceding challenges $u_1,\ldots,u_{j-1}$, and is~well defined even after false earlier claims).
A~submitted line $Q_j\in\F[X]$ of~degree at~most $D=6$ is~encoded by~$7$ field elements ($7B$ bits).
The verifier checks that combining $Q_j(0)$ and $Q_j(1)$ according to~operation~$j$ (using the existing coordinate at~$i$ for $\mathcal{R}_i$, or~AND/OR for quantifier elimination) reproduces the current claim, updates the claim to~$Q_j(u_j)$, sets or~inserts coordinate~$i$ to~$u_j$, and at~the end checks the final claim against a~direct evaluation of~the matrix polynomial.
Whenever $J_m(x)=0$ and all checks accept, some step $j\in[T]$ must turn a~false claim into a~true one, forcing the pointwise condition
\begin{equation}
\label{eq:of-false-to-true}
Q_j\ne P_j\qquad\text{and}\qquad Q_j(u_j)=P_j(u_j),
\end{equation}
without any independence assumption between $Q_j$ and~$u_j$.

\paragraph{One fixed header-indexed function for all honest line indicators.}
Set $q_0=2^{\lceil\log v\rceil}$.
Take a~master string~$y$ of~$v q_0$ bits and let $S_1,\ldots,S_T\subseteq[v q_0]$ be~the graphs of~the first $T$ distinct polynomials of~degree at~most~$B$ over~$\F_{q_0}$ evaluated on~the same ordered list of~$v$ distinct field elements (well defined once $B<q_0$ and $q_0^{B+1}\ge T$).
Each $S_j$ has size~$v$ and any two distinct sets intersect in~at~most~$B$ positions.
Define the challenges $u_j=G_w(y|_{S_j})$.
At~step~$j$, fixing all bits of~$y$ outside~$S_j$ leaves $z=y|_{S_j}\in\bits^v$ uniform, while every earlier challenge $u_1,\ldots,u_{j-1}$ becomes a~function of~at~most~$B$ specified coordinates of~$z$ and can therefore be~recorded by~its explicit truth table of~at~most $2^B$ field elements (even though $u_1,\ldots,u_{j-1}$ originally used~$w$).

Define a~single Boolean function $E_p(a,z)\in\bits$ on~a~header $a\in\bits^A$ of~length $A=2^{m^3}$ and data $z\in\bits^v$ as~follows.
Using a~fixed binary layout, the header~$a$ specifies $x\in\bits^m$ ($m$ bits), a~step index $j\in[T]$ ($B$ bits), a~candidate degree-$\le 6$ polynomial label $P$ ($7B$ bits), and for each earlier step $r<j$: a~count in~$\lceil\log(B+1)\rceil$ bits, $B$ position slots of~$\lceil\log(v+1)\rceil$ bits, and $2^B$ value slots of~$B$ bits.
Invalid layouts, out-of-range steps, or~missing slots output~$0$; otherwise, $E_p(a,z)$ evaluates the supplied tables on~$z$ to~reconstruct the current point, computes the true line~$P_j$ at~that point, and outputs the indicator $[P_j=P]$.
For large~$p$,
\[ T\cdot 2^B\poly(v,B)+m+8B<A, \]
so~every restriction of~every honest true-line indicator $[P_j=P]$ obtained by~fixing $y$ off~$S_j$ equals $E_p(a,\cdot)$ for some header~$a\in\bits^A$.
Crucially, $E_p(a,z)$ does not depend on~$w$; it~computes the true line deterministically by~evaluating the preceding polynomial at~$D+1=7$ distinct points (recursively expanding at~most two branches per operation down to~direct matrix evaluation) and interpolating, in~total time $O(A)+2^{2^{O(B)}}$.

\subsection{The Short Alternative: Verification Without an~Online Prover}
\label{subsec:of-short}

Set
\begin{equation}
\label{eq:of-short-params}
j_0=\lfloor p^{1/64}\rfloor,\qquad d_0=\lfloor p^{1/4}\rfloor,\qquad \eps_0=2^{-100B},\qquad \mathcal{A}=\mathcal{S}(j_0,2^{d_0})
\end{equation}
on~the designated chunks of~$z\in\bits^v$.
Consider the mathematical condition (the \emph{short alternative}):
\begin{equation}
\label{eq:of-short-cond}
\forall a\in\bits^A,\qquad \dist_2\left(E_p(a,\cdot),\mathcal{A}\right)\le \eps_0.
\end{equation}

\begin{lemma}[Oracle-free short-scale verification of~$J_m$]
\label{lem:of-short}
There is~an~oracle-free nondeterministic procedure on~$(p,x)$ ($|x|=m$) halting in~time $2^{\poly(p)}$ on~every branch such that, at~all sufficiently large good~$p$ from~\Cref{lem:of-witnesses} satisfying~\eqref{eq:of-short-cond}, the procedure decides $J_m(x)$ exactly for every $x\in\bits^m$.
\end{lemma}

\begin{proof}
We~describe the nondeterministic machine and verify both completeness and soundness without assuming an~online prover.

\emph{Machine and completeness.}
On~input $(p,x)$, reject if~any fixed starting bound, dimension, or~encoding layout fails.
Otherwise:
\begin{enumerate}[label=(\arabic*)]
\item Guess a~$2^p$-bit sign table $w$ and deterministically verify $w\in\mathcal{W}_p$.
\item Construct the formula $\Phi_x$ and the design $S_1,\ldots,S_T$.
For every master seed $y\in\bits^{v q_0}$ and every step $j\in[T]$, guess a~degree-$\le 6$ polynomial label $Q_j(y)$ and store the entire array.
Compute $u_j=G_w(y|_{S_j})$ from~$w$ and check that the line verification of~\Cref{subsec:of-challenges} accepts on~at~least half of~all seeds~$y$.
\item Against the \emph{same} stored array, for every step $j\in[T]$, every fixing of~$y$ outside~$S_j$, and every possible label $Q\in\F^7$, verify a~finite $L_2$-approximation certificate within $2\eps_0$ for the slice indicator
\[ z\longmapsto \left[Q_j(y)=Q\right]. \]
Specifically, set $M_0=2^{2d_0+200B+2}$, guess $M_0$ explicit products of~at~most $j_0$ local sign factors or~zero (with omitted coordinate sets and explicit tables), form their average scaled by~$2^{d_0}$ (an~element of~$\mathcal{A}$), verify all formats and omissions, and compute the exact dyadic squared $L_2$-error summed over all $z\in\bits^v$, accepting the certificate if~the $L_2$-error is~at~most $2\eps_0$.
\end{enumerate}
Since $v q_0=O(v^2)=\poly(p)$, $\log T=O(m)$, and $B=m^2=p^{o(1)}$, the numbers of~seeds, slices, labels ($2^{7B}$), sampled products~$M_0$, table entries, and all $z\in\bits^v$ are each $2^{\poly(p)}$, and the machine never evaluates true lines recursively (only checking the terminal matrix directly).
Thus every branch halts within $2^{\poly(p)}$ steps, including tape simulation overhead.

If~$J_m(x)=1$ at~a~good~$p$ satisfying~\eqref{eq:of-short-cond}, pick any $w\in\mathcal{W}_p$ and set $Q_j(y)$ to~the honest true line $P_j(y)$ on~every seed~$y$; all seeds accept.
For each slice and label~$Q$, the indicator $z\mapsto [P_j(y)=Q]$ equals $E_p(a,\cdot)$ for some header $a\in\bits^A$, so~\eqref{eq:of-short-cond} supplies an~approximant $A^*\in\mathcal{A}$ within $\eps_0$ in~$L_2$.
Writing $A^*$ as~$2^{d_0}$ times a~convex combination of~products of~local sign factors or~zero and drawing $M_0$ independent samples yields expected squared $L_2$-distance from $A^*$ at~most $2^{2d_0}/M_0\le \eps_0^2/4$.
Hence some sample lies within $\eps_0/2$ of~$A^*$ and therefore within $2\eps_0$ of~$E_p(a,\cdot)$, passing every certificate check.

\emph{Soundness without an~online prover.}
Suppose $J_m(x)=0$ and some valid $w\in\mathcal{W}_p$ and guessed array $\{Q_j(y)\}$ pass all certificate checks.
Fix one step $j\in[T]$ and one assignment to~$y$ outside~$S_j$, leaving $z=y|_{S_j}$ uniform.
For each pair of~polynomial labels $(P,Q)$, let $F_P(z)=[P_j(y)=P]$ be~the indicator of~the true line~$P$ and $D_Q(z)=[Q_j(y)=Q]$ the indicator of~the stored line~$Q$.
By~\eqref{eq:of-short-cond} and the passed certificate, there exist $F'_P,D'_Q\in\mathcal{A}$ with $\|F_P-F'_P\|_2\le\eps_0$ and $\|D_Q-D'_Q\|_2\le 2\eps_0$.
Because $\|F_P\|_2,\|D_Q\|_2\le 1$, Cauchy--Schwarz gives
\[ \|F_P D_Q-F'_P D'_Q\|_1\le \|F_P-F'_P\|_2\|D_Q\|_2+\|F'_P\|_2\|D_Q-D'_Q\|_2\le \eps_0+(1+\eps_0)2\eps_0\le 4\eps_0. \]
Moreover, $F'_P D'_Q\in\mathcal{S}(2j_0,2^{2d_0})$, where $2j_0\le t$ for large~$p$.
Expanding $F'_P D'_Q$ and applying~\eqref{eq:of-gw-bias} to~each term shows that for every nontrivial additive character $\chi$ of~$\F$,
\[ \left|\E_z\left[F_P(z)D_Q(z)\,\chi\left(G_w(z)\right)\right]\right|\le 4\eps_0+2^{2d_0}\beta=:\Delta. \]

Now fix any pair $P\ne Q$ and let $R_{PQ}=\{\alpha\in\F : P(\alpha)=Q(\alpha)\}$; since $\deg(P-Q)\le 6$, we~have $|R_{PQ}|\le 6$.
Expanding the indicator $[u\in R_{PQ}]=\sum_{\chi} \widehat{1}_{R_{PQ}}(\chi)\chi(u)$ on~the additive group of~$\F$, the constant Fourier coefficient is~$|R_{PQ}|/2^B\le 6\cdot 2^{-B}$ and every nontrivial Fourier coefficient has magnitude at~most $|R_{PQ}|/2^B$, so~the sum of~magnitudes of~all nontrivial coefficients is~at~most~$6$.
Hence
\[ \E_z\left[F_P(z)D_Q(z)\left[G_w(z)\in R_{PQ}\right]\right]\le 6\cdot 2^{-B}\,\E_z\left[F_P(z)D_Q(z)\right]+6\Delta. \]
Because the indicators $\{F_P(z)D_Q(z)\}_{P,Q}$ partition the slice ($\sum_{P,Q} F_P D_Q=1$) and there are at~most $2^{14B}$ ordered pairs $(P,Q)$, summing over all $P\ne Q$ and averaging over all fixings off~$S_j$ bounds the probability that~\eqref{eq:of-false-to-true} occurs at~step~$j$ by
\[ 6\cdot 2^{-B}+6\cdot 2^{14B}\left(4\eps_0+2^{2d_0-\sqrt{p}/2}\right). \]
Summing over all $T=2^{O(m)}$ steps gives $o(1)<1/2$ for all sufficiently large~$p$ (as~$\eps_0=2^{-100B}$, $B=m^2=p^{o(1)}$, and $2d_0=2\lfloor p^{1/4}\rfloor\ll\sqrt{p}/2$).
Yet every accepting seed must trigger~\eqref{eq:of-false-to-true} at~some step~$j$, contradicting acceptance on~at~least half the seeds.
Crucially, this argument never conditions on~acceptance and never treats $Q_j(y)$ as~independent of~$u_j$.
\end{proof}

\subsection{The Long Alternative: Three-Query Local Encoding and Header Transfer}
\label{subsec:of-long}

When~\eqref{eq:of-short-cond} fails, some header $a_*\in\bits^A$ has $\dist_2(E_p(a_*,\cdot),\mathcal{A})>\eps_0$.
Because an~advice-free machine cannot know~$a_*$, it~encodes the entire database $a\mapsto E_p(a,z)$ using a~three-query locally decodable code.

\paragraph{The three-query coding interface.}
We~invoke Ball, Podolskii, and Prior~\cite[Section~5.5, Theorems~28--29 and the displayed decoder between them]{BallPodolskiiPrior26} in~the following exact scope: for any $2^A$-bit database~$f$, there is~a~uniform encoding into three blocks indexed by~strings of~common length $b_{\mathrm{code}}\le 2^{O(\log^3(A+2))}$ such that:
\begin{enumerate}[label=(\arabic*)]
\item each requested address $a\in\bits^A$ determines a~distribution on~triples of~queries (one per block), independent of~$f$, whose marginal in~each block is~uniform;
\item the XOR of~the three queried codeword bits equals $f(a)$ for every draw (only the exact uncorrupted identity is~needed; pairwise independence between the three queries is~not required);
\item given~$f$, any specified codeword bit is~computable uniformly in~time $2^{O(A)}$.
\end{enumerate}

For each $z\in\bits^v$, apply this encoding to~the database $a\mapsto E_p(a,z)$.
Define a~sign table $C_p(z,r)\in\{-1,1\}$ with an~address string $r$ of~length
\[ |r|=2+2^{m^{10}}. \]
The first two bits of~$r$ select one of~the three codeword blocks (or~a~dummy fourth block of~zeros), the next $b_{\mathrm{code}}$ bits index the selected block (possible eventually since $\log^3(A+2)=O(m^9)$), any remaining bits of~$r$ are ignored, and $C_p(z,r)$ outputs the sign $(-1)^{\text{bit}}$ of~the queried codeword bit (defaulting to~$1$ if~lengths do~not fit).
Extending each decoder query with independent uniform unused bits makes each query marginally uniform conditioned on~its $2$-bit block tag.
Building the database $a\mapsto E_p(a,z)$ and computing the requested codeword bit takes deterministic time at~most
\begin{equation}
\label{eq:of-cp-time}
2^A\left(O(A)+2^{2^{O(B)}}\right)+2^{O(A)}+O(|r|),
\end{equation}
up~to~polynomial simulation overhead, with no~dependence on~$w$.

\begin{lemma}[Transfer of~a~hard header to~$C_p$]
\label{lem:of-long}
Set $d_1=\lfloor p^{1/5}\rfloor$, $j_1=\lfloor j_0/3\rfloor$, and $\eta_1=2^{-110B}$.
For all sufficiently large~$p$ at~which~\eqref{eq:of-short-cond} fails,
\[ \dist_{12}\left(C_p,\mathcal{S}(j_1,2^{d_1})\right)>\eta_1, \]
where the chunks of~$z$ are designated and all bits of~$r$ are free.
\end{lemma}

\begin{proof}
Suppose for contradiction that some $V\in\mathcal{S}(j_1,2^{d_1})$ satisfies $\|C_p-V\|_{12}\le\eta_1$.
Let $a_*\in\bits^A$ witness the failure of~\eqref{eq:of-short-cond}, so~$\dist_2(E_p(a_*,\cdot),\mathcal{A})>\eps_0$.
Sample a~decoder query triple $(r_1,r_2,r_3)$ for~$a_*$ (using the same triple for all~$z$).
Because each $r_i$ has density at~most~$4$ relative to~uniform $r$ (exact conditional uniformity on~its $2$-bit block tag), we~have $\E_{r_1,r_2,r_3}\left[\sum_{i=1}^3 \|C_p(\cdot,r_i)-V(\cdot,r_i)\|_{12}^{12}\right]\le 12\eta_1^{12}$.
Fix one triple $(r_1,r_2,r_3)$ achieving this bound, and write $C_i(z)=C_p(z,r_i)$ and $V_i(z)=V(z,r_i)$.
Then $\|C_i-V_i\|_{12}\le 12^{1/12}\eta_1\le 2\eta_1$ and $\|V_i\|_{12}\le 1+2\eta_1$ for each $i\in\{1,2,3\}$.
Because the exact decoding identity gives $(-1)^{E_p(a_*,z)}=C_1(z)C_2(z)C_3(z)$ pointwise in~$z$, telescoping and H{\"o}lder's inequality yield
\[ \left\|(-1)^{E_p(a_*,\cdot)}-V_1 V_2 V_3\right\|_4\le \sum_{i=1}^3 \|C_i-V_i\|_{12}\prod_{r\ne i}\max(\|C_r\|_{12},\|V_r\|_{12})\le 6\eta_1(1+2\eta_1)^2. \]
Consequently, $W_*(z)=(1-V_1(z)V_2(z)V_3(z))/2$ satisfies
\[ \left\|E_p(a_*,\cdot)-W_*\right\|_2\le \left\|E_p(a_*,\cdot)-W_*\right\|_4\le 3\eta_1(1+2\eta_1)^2<\eps_0 \]
for large~$p$ (as~$\eta_1=2^{-110B}\ll 2^{-100B}=\eps_0$).
Moreover, $W_*$ uses at~most $3j_1\le j_0$ local factors per term and has total absolute coefficient sum at~most $(1+2^{3d_1})/2\le 2^{d_0}$, so~$W_*\in\mathcal{A}$, contradicting the choice of~$a_*$.
Compactness of~$\mathcal{S}(j_1,2^{d_1})$ gives the strict inequality.
\end{proof}

Define the \emph{long target} sign $C_p^{\otimes R_1}$ as~the product of~$R_1=2^{m^5}$ copies of~$C_p$ on~disjoint inputs.
Applying~\Cref{lem:of-amp} with $q=12$, $W=2^{d_1}$, and $\eta=\eta_1$ shows that, whenever~\eqref{eq:of-short-cond} fails at~a~sufficiently large~$p$, every product $Q\in\mathcal{P}_{j_1}$ on~all designated chunks across all $R_1$ copies satisfies
\begin{equation}
\label{eq:of-long-bias}
\left|\E\left[Q\cdot C_p^{\otimes R_1}\right]\right|\le \exp\left(-\frac{R_1\eta_1^{12}}{2\cdot 4^{11}}\right)+2^{m^5-d_1}\le 2^{-\Omega(p^{1/5})},
\end{equation}
since $m^5=o(p^{1/5})$ while $R_1\eta_1^{12}=2^{m^5-1320B}\gg p^{1/5}$.
Notably, each factor of~$Q$ may read all address strings~$r$ freely and choose different omitted sets in~every copy.

\subsection{One Language Across Arbitrary Balanced Partitions}
\label{subsec:of-final}

We~now combine both alternatives onto a~single total language $L'$ that resists every balanced partition simultaneously.

\begin{proof}[Proof of~\Cref{thm:oracle-free-nof}]
For each integer $p\ge 4$, define two input lengths together with their active data sizes:
\[ N_0(p)=2^{u^2}+2p+1,\quad n_0=m;\qquad\qquad N_1(p)=2^{m^{20}}+2p,\quad n_1=R_1\left(v+2+2^{m^{10}}\right), \]
where $u,m,v,R_1$ are as~above.
Both sequences are strictly increasing for $p\ge 4$ and pairwise disjoint by~parity ($N_0(p)$ is~odd while $N_1(p)$ is~even).
Set $K_i=K(N_i(p))$.
Since $\log\log N_0=2\log\log p+o(1)$ and $\log\log N_1=20\log m+o(1)$, we~have
\[ K_0=m^{1/8+o(1)},\qquad K_1=2^{O((\log m)^2)}=p^{o(1)}, \]
so~$K_0\le\lfloor m^{1/4}\rfloor$ and $K_1\le j_1$ for all sufficiently large~$p$.

\emph{Selecting active data positions.}
At~length $N=N_i(p)$ with $n=n_i$ and $K=K_i$, reserve the first $b_{\mathrm{sel}}=2n\lceil\log N\rceil$ input bits as~a~selector prefix, divided into $n$ words of~$2\lceil\log N\rceil$ bits each.
Maintain the ordered list of~unselected positions in~$[N]\setminus[b_{\mathrm{sel}}]$; at~step $s\in[n]$, interpret the $s$-th selector word as~a~nonnegative integer, reduce it~modulo the current number $M_s$ of~remaining positions, select the position of~that $0$-based rank, and remove it~from the list.
The $n$ selected positions in~order supply the active input string.
At~both lengths, $n=o(\sqrt{N})$ and $b_{\mathrm{sel}}=o(N/K)$ hold for large~$p$.

Under uniform input bits, at~a~step with $M$ remaining positions, every rank is~chosen with probability at~most
\[ \frac{1}{M}+2^{-2\lceil\log N\rceil}\le\frac{1+1/N}{M}. \]
Hence every event depending on~the ordered selection has probability at~most $(1+1/N)^n\le 2$ times its probability under ideal uniform sampling without replacement, while conditioned on~any selector prefix the $n$ active data bits are independent and uniform.
Moreover, every block of~size at~least $\lfloor N/k\rfloor$ ($k\le K$) retains at~least $\lfloor N/k\rfloor-b_{\mathrm{sel}}\ge N/(2K)$ unselected data positions for large~$p$.

Fix any balanced $k$-block partition ($2\le k\le K$).
Under ideal sampling without replacement, the number~$X$ of~hits from a~fixed block among any specified subset of~$l$ active positions is~hypergeometric with mean at~least $l/(2K)$.
For any $\lambda>0$, $\E[e^{-\lambda X}]$ equals the normalized $l$-th elementary symmetric polynomial of~the population weights ($e^{-\lambda}$ on~hits and~$1$ on~non-hits), which by~Maclaurin's inequality is~at~most the $l$-th power of~their arithmetic mean, yielding the standard binomial lower-tail bound $\Pr[X<l/(4K)]\le \exp(-l/(16K))$.
Multiplying by~the quasi-uniformity factor~$2$:
\begin{itemize}
\item On~short inputs ($N=N_0(p)$), take $l=m$.
Eventually $m/(4K_0)\ge\lceil m^{2/3}\rceil$, so~every block hits the active $m$-bit string in~at~least $\lceil m^{2/3}\rceil$ positions except with probability at~most $2K_0\exp(-m/(16K_0))$.
\item On~long inputs ($N=N_1(p)$), take $l=p$ separately for each of~the $R_1 v/p$ designated chunks.
Eventually $p/(4K_1)\ge H$ (as~$K_1=p^{o(1)}$ and $t=\lfloor p^{1/32}\rfloor$), so~every block hits every designated chunk in~at~least $H$ positions except with probability at~most $2K_1(R_1 v/p)\exp(-p/(16K_1))$, where $\log(R_1 v/p)=m^5+O(\log p)=p^{o(1)}$.
\end{itemize}
In~both regimes, the exceptional selection probability is~at~most $2^{-2K_i-3}$ for all sufficiently large~$p$.

\emph{The uniform total machine.}
Define $L'$ as~follows on~an~input $x\in\bits^N$.
Scan integers $4\le p\le N$ using integer arithmetic capped at~$N+1$ in~length comparisons (computing integer roots and iterated logs by~integer comparisons, e.g., $\ell_p$ is~the least integer with $p\le 2^{2^{\ell_p}}$) to~test whether $N=N_0(p)$ or~$N=N_1(p)$; if~neither holds, or~if~any starting threshold or~layout bound fails, reject.
Otherwise decode the active $n_i$-bit string via the selector prefix.
If~$N=N_0(p)$, run the nondeterministic procedure of~\Cref{lem:of-short} on~$(p,\text{active string})$; if~$N=N_1(p)$, deterministically evaluate the bit corresponding to~the long target sign $C_p^{\otimes R_1}$ on~the active string.
No~step tests whether $p$ is~good or~whether~\eqref{eq:of-short-cond} holds.

Length decoding and selection take $\poly(N)$ time.
At~$N=N_0(p)$, \Cref{lem:of-short} runs in~time $2^{\poly(p)}\le 2^{2^{O(\sqrt{\log N_0})}}$ because $\log p\le u\le\sqrt{\log N_0}$.
At~$N=N_1(p)$, evaluating $R_1$ copies via~\eqref{eq:of-cp-time} takes time $2^{2^{O(m^{10})}}\le 2^{2^{O(\sqrt{\log N_1})}}$ because $m^{10}\le\sqrt{\log N_1}$.
Thus $L'$ is~total, advice-free, oracle-free, and lies in~$\NTIME[2^{2^{O(\sqrt{\log N})}}]$.

\emph{Protocol correlation bound.}
For every sufficiently large good~$p$ from~\Cref{lem:of-witnesses}, include $N_0(p)$ in~$I$ if~\eqref{eq:of-short-cond} holds (so~that \Cref{lem:of-short} identifies the active function with $J_m$) and include $N_1(p)$ in~$I$ otherwise (so~that~\eqref{eq:of-long-bias} applies).
This yields an~infinite set~$I$.
Fix any $N=N_i(p)\in I$, any $2\le k\le K_i$, any partition of~$[N]$ into $k$ blocks of~size at~least $\lfloor N/k\rfloor$, and any randomized $k$-party NOF protocol~$\Pi$ of~worst-case cost at~most~$K_i$.

Fix all public and private coins~$\rho$, a~good selector setting for this partition, and all unselected data bits.
If~$\Pi$ produces its output via a~designated player rather than the transcript alone, append that player's $1$-bit output to~the transcript; the resulting deterministic binary protocol tree has depth at~most $K_i+1$ and hence at~most $2^{K_i+1}$ leaves.
Each leaf indicator is~a~product of~$k$ zero-one factors (one per player, grouping all messages sent by~player~$r$ along that root-to-leaf path).
Even if~player~$r$ missed some selector bits originally, conditioned on~the fixed selectors and unused bits, player~$r$'s factor depends only on~the active bits outside block~$r$.
On~short inputs ($i=0$), each leaf indicator is~therefore an~intersection of~cylinders for a~partition into $k\le\lfloor m^{1/4}\rfloor$ parts of~size at~least $\lceil m^{2/3}\rceil$, so~each leaf correlates with $J_m$ by~at~most $2^{-\lfloor m^{1/4}\rfloor}$.
On~long inputs ($i=1$), each player misses at~least $H$ coordinates of~every designated chunk and $k\le K_1\le j_1$, so~each leaf indicator belongs to~$\mathcal{P}_{j_1}$ and correlates with $C_p^{\otimes R_1}$ by~at~most $2^{-\Omega(p^{1/5})}$ by~\eqref{eq:of-long-bias}.
Summing over all at~most $2^{K_i+1}$ leaves bounds the conditional correlation on~every good selector setting by
\[ 2^{K_i+1}\cdot\begin{cases} 2^{-\lfloor m^{1/4}\rfloor} & \text{if }i=0,\\ 2^{-\Omega(p^{1/5})} & \text{if }i=1, \end{cases} \]
which is~at~most $2^{-K_i-1}$ for all sufficiently large~$p$.
Averaging over unused bits and selectors (charging at~most~$1$ on~the exceptional event of~probability at~most $2^{-2K_i-3}$) and then over the input-independent coins~$\rho$ gives total absolute correlation at~most $2^{-K_i-1}+2^{-2K_i-3}\le 2^{-K_i}$.
Because this bound holds simultaneously for every $k\le K_i$, every balanced partition, and every protocol~$\Pi$ at~$N$, the theorem follows.
\end{proof}

\section{Discussion and Open Problems}
\label{sec:discussion}

We~close by~summarizing the progression behind~\Cref{thm:headline-informal} and noting the natural barriers that remain open.

\paragraph{Progression of~player exponents and unification.}
Earlier constructions along this line reached $k=N^{o(1)}$ NOF players at~cost $N^{1-o(1)}$ on~a~base language, and then reached polynomial player counts $k=\lfloor N^\delta\rfloor$ for fixed $\delta<1/14\approx 0.0714$ using a~separate language per profile, inverse-polynomial average error $n^{-4C}/16$, and an~$O(\log N)$ randomized cost loss (due to~majority repetition from inverse-polynomial $L_4$ distance).
The combination of~single rectangular matrix products below inner exponent~$1/2$ (\Cref{thm:single-rectangular}), square-selector table summation (\Cref{thm:table-sum}), universal program enumeration inside the clocked interpreter (\Cref{sec:joint-sums}), adaptive coordinate sampling (\Cref{sec:sampling-trace}), and fourth-moment XOR amplification improves the player threshold more than threefold to~$1/\log_2 20\approx 0.2314$, collapses all player scales and slacks onto a~single language in~$\ENP$, removes the logarithmic loss for bounded-error randomized protocols, improves average-case hardness to~exponentially small correlation, and retains exponential decay $2^{-\Omega(N/2^r)}$ for constant~$r$.

\paragraph{The threshold $1/\log_2 20$ and lowering the table-summation exponent.}
The exponent $\gamma>\log_2 10$ in~\Cref{thm:table-sum} comes directly from two factors in~the arity-halving recursion: at~each level, a~square selector of~side $u\approx 2h$ adds $d=2u\approx 4h$ bits to~the inner index ($h_{i+1}=h_i+d_i\approx 5h_i$), while halving the arity multiplies the omission requirement by~$2$ ($s_{i+1}\approx s_i/2$), yielding a~per-level growth factor of~$2\cdot 5=10$.
Any deterministic RAM algorithm computing $k$-factor table sums in~time $2^{kL}\poly(kL,w)$ under $L\ge O(k^\gamma b)$ immediately lifts the NOF player threshold in~\Cref{thm:nof-main} to~$\delta<1/(1+\gamma)$ and the polynomial-width oblivious branching-program threshold in~\Cref{thm:bp-sym} (as~well as~the unrestricted-view threshold in~\Cref{thm:unrestricted-views}) to~$\delta<1/(2+\gamma)$.
In~particular, removing the need for a~square selector of~size $2^u\times 2^u$---or~achieving a~strictly sub-$5$ index-growth multiplier per arity halving---would push the player exponent past $1/\log_2 20$.
Both endpoint questions---achieving polynomial bit-complexity overhead at~$\theta=1/2$ in~\Cref{thm:single-rectangular} and achieving the exact exponent $\gamma=\log_2 10$ in~\Cref{thm:table-sum}---remain open.

\paragraph{Lowering uniform complexity beyond the logarithmic barrier.}
Although \Cref{thm:nof-main} breaks far past $\log_2 N$ players, its language~$L$ lies in~$\ENP$ rather than in~$\cc{P}$ or~$\cc{NP}$, and therefore does not resolve the classical $\log N$ barrier for explicit functions~\cite{BabaiNisanSzegedy92,Hamoudi18}.
In~\Cref{sec:oracle-free-nof}, \Cref{thm:oracle-free-nof} removes the $\cc{NP}$ oracle completely and lowers the uniform complexity well inside $\cc{NSUBEXP}$---to~$\NTIME[2^{2^{O(\sqrt{\log N})}}]$, analogous to~the oracle-free $\cc{NC}^1$ separation in~\cite{acn2026ntime}---while still surpassing $\log_2 N$ players at~$K(N)=2^{(\lceil\log_2\log_2 N\rceil)^2}$.
However, obtaining deterministic~$\cc{E}$ without an~oracle, reaching polynomially many players without an~oracle, upgrading~\Cref{thm:oracle-free-nof} from infinitely many lengths to~all sufficiently large lengths, and breaking the $\log N$ barrier in~$\cc{P}$ or~$\cc{NP}$ all remain open.

\paragraph{Unrestricted binary circuit depth and non-oblivious branching programs.}
While \Cref{thm:master-correlation} rules out adaptive protocols querying simultaneous modular sums of~products across polynomially many views, and \Cref{thm:bp-sym} rules out oblivious branching programs of~length $N^{1+\delta}$ ($\delta<1/\log_2 40$) and $\SYM\circ\FUN_{N^\delta-1}$ circuits, neither consequence immediately yields $\Omega(\log N\log\log N)$ unrestricted binary circuit depth lower bounds or~non-oblivious branching-program lower bounds.
Applying \Cref{thm:master-correlation} above a~circuit cut would require compiling the upper portion of~an~unrestricted circuit into adaptive queries of~simultaneous modular sums of~products within the parameter regime~\eqref{eq:master-params}, which remains open.

\bibliographystyle{alpha}
\bibliography{refs}

\end{document}